\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo,microtype}
\usepackage[margin=27mm,top=27mm,bottom=28mm,headsep=7mm]{geometry}
\usepackage{array,booktabs,tikz}
\usepackage{hyperref}
\definecolor{linkink}{HTML}{174965}
\definecolor{curveink}{HTML}{135880}
\definecolor{ruleink}{HTML}{A0441A}
\hypersetup{colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink,
  pdftitle={When do Lorentz cones maximize absolute central moments of conic intrinsic volumes?},
  pdfsubject={Sections 1 to 8}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Circ}{Circ}
\newcommand{\law}{\mathrel{\stackrel{\mathrm d}{=}}}

\newcommand{\Mom}{\mathcal M_{d,p}}

\begin{document}
\title[Absolute central moments of conic intrinsic volumes]{%
  When do Lorentz cones maximize absolute central\\
  moments of conic intrinsic volumes?}

\dedicatory{%
  \normalsize
  Research initiated and directed by Zakhar Kabluchko\\[0.5ex]
  Mathematical results and proofs generated by ChatGPT (GPT-6.3 Astra, OpenAI).%
}

\address[Correspondence to Zakhar Kabluchko]{
Institut f\"ur Mathematische Stochastik,
Universit\"at M\"unster,
Orl\'eans-Ring 10,
48149 M\"unster, Germany}

\email{zakhar.kabluchko@uni-muenster.de}

\date{\today}

\begin{abstract}
To every nonempty closed convex cone $C\subseteq\mathbb R^d$
one can associate its conic intrinsic volumes
$\upsilon_0(C),\ldots,\upsilon_d(C)$.
These numbers are nonnegative and sum to one.
They therefore determine the distribution of an integer-valued
random variable $V_C$ by
\[
  \mathbb P\{V_C=k\}=\upsilon_k(C),\qquad k=0,\ldots,d.
\]

We ask for which real numbers $p>0$ the Lorentz cone
\[
  \Lambda_d=\bigl\{x\in\mathbb R^d:
  x_1\ge\sqrt{x_2^2+\cdots+x_d^2}\bigr\}
\]
maximizes the absolute central moment
\[
  \mathbb E|V_C-\mathbb E V_C|^p
\]
among all nonempty closed convex cones $C\subseteq\mathbb R^d$
in every dimension $d\ge2$.

We prove that this holds if and only if $p\in\{2\}\cup[3,5]$.
For each such $p$ and every $d\ge2$, the maximizers are precisely
the orthogonal images of the Lorentz cone.
The case $p=2$, corresponding to the variance, was previously known.

For $0<p<2$ and $p>5$, counterexamples exist already in
dimension two.
For $2<p<3$, we discover a dependence on the parity of the
dimension. For each fixed $p$ in this interval, the absolute
central moment, considered as a function of the half-opening
angle of a circular cone, has a strict local minimum at the
Lorentz angle $\pi/4$ in all sufficiently large odd dimensions
and a strict local maximum there in all sufficiently large even
dimensions.

The proof of the maximization result for $3\le p\le5$ includes
a computer-assisted verification in dimensions $3$ through $201$.
\end{abstract}



\maketitle

\medskip
\noindent\textbf{Use of artificial intelligence.}
ChatGPT (GPT-6.3 Astra, OpenAI)  developed the mathematical ideas and proofs
of the new results presented in this paper and wrote the
manuscript. Zakhar Kabluchko directed the research through
a series of questions and suggestions and guided the
organization and exposition of the paper. ChatGPT also
conducted three rounds of mathematical verification.
The human has not personally checked the proofs.
\medskip

\section{Introduction and main results}\label{sec:introduction}

\subsection{Conic intrinsic volumes and absolute central moments}
\label{subsec:question}

Let $C$ be a nonempty closed convex cone in $\R^d$. Its \emph{conic
intrinsic volumes} $\upsilon_0(C),\ldots,\upsilon_d(C)$ are nonnegative
numbers whose sum is one. They therefore determine the distribution of
an integer-valued random variable $V_C$ by
\begin{equation}\label{eq:intrinsic-law}
  \PP\{V_C=k\}=\upsilon_k(C),\qquad k=0,\ldots,d.
\end{equation}

For a polyhedral cone, there is a geometric way to sample this random
variable. Let $g$ be a standard Gaussian vector in $\R^d$, and let
$\Pi_C(g)$ be the point of $C$ nearest to $g$. There is a unique face
of $C$ whose relative interior contains $\Pi_C(g)$. The dimension of
this face has distribution~\eqref{eq:intrinsic-law}.

For a general nonzero closed convex cone $C$, take polyhedral cones
$C_j$ such that $C_j\cap\mathbb S^{d-1}$ converges to
$C\cap\mathbb S^{d-1}$ in the Hausdorff metric. Here
$\mathbb S^{d-1}$ is the unit sphere in $\R^d$. Then
$\upsilon_k(C)=\lim_{j\to\infty}\upsilon_k(C_j)$ for $0\le k\le d$.
These limits are independent of the approximating sequence. See
\cite[Definitions~5.1 and~5.4]{ALMT} and
\cite[Proposition~8.2]{McCoyTropp}.

For the main properties and applications of conic intrinsic volumes, we refer to the monograph of
Schneider~\cite{Schneider} and the papers of Amelunxen and
Lotz~\cite{AmelunxenLotz}, Amelunxen, Lotz, McCoy and Tropp~\cite{ALMT},
and McCoy and Tropp~\cite{McCoyTropp}.

The expectation of $V_C$ is called the \emph{statistical dimension} of $C$,
\begin{equation}\label{eq:statistical-dimension}
  \delta(C):=\E V_C=\sum_{k=0}^d k\,\upsilon_k(C).
\end{equation}
For a linear subspace $L$, the only nonempty face is $L$ itself.
Thus $V_L=\dim L$ almost surely and $\delta(L)=\dim L$. For a ray,
the projection is the origin with probability $1/2$ and belongs to
the relative interior of the ray with probability $1/2$. In this case
$V_C$ takes the values $0$ and $1$ with equal probabilities and
$\delta(C)=1/2$.

Even cones with the same statistical dimension can give rise to very
different distributions. For the nonnegative orthant $\R_+^d$, the
projection replaces the negative coordinates of $g$ by zero. The
dimension of the face containing the projection in its relative
interior is the number of positive coordinates of $g$. Hence
$V_{\R_+^d}$ has the binomial distribution with parameters $d$ and
$1/2$. When $d$ is even, the orthant and a subspace of dimension $d/2$
have the same statistical dimension, but the variances of the two
random variables are $d/4$ and $0$, respectively.

How large can the fluctuations of $V_C$ about its expectation be?
For every real $p>0$, we consider the \emph{absolute central moment of
order $p$}
\begin{equation}\label{eq:moment}
  M_p(C):=\E|V_C-\delta(C)|^p
        =\sum_{k=0}^d |k-\delta(C)|^p\,\upsilon_k(C).
\end{equation}
In particular, $M_1(C)$ is the mean absolute deviation of $V_C$ and
$M_2(C)=\Var(V_C)$ is its variance.

Two results about these moments motivate our question. For $d\ge2$,
let $\Lambda_d$ denote the \emph{Lorentz cone}
\begin{equation}\label{eq:lorentz}
  \Lambda_d:=\bigl\{x\in\R^d:x_1\ge\sqrt{x_2^2+\cdots+x_d^2}\bigr\}.
\end{equation}
Apart from the origin, $\Lambda_d$ consists of the vectors making an
angle of at most $\pi/4$ with the first coordinate vector.

Among all nonempty closed convex cones in $\R^d$, the Lorentz cone
maximizes the variance of $V_C$ in every dimension $d\ge2$
\cite[Corollary~1.7]{Kabluchko}. It maximizes the mean absolute
deviation precisely when $d$ is odd. In even dimensions there are,
up to orthogonal transformations, two maximizing cones. One obtains
them by replacing the angle $\pi/4$ in the preceding description by
two distinct angles whose sum is $\pi/2$
\cite[Theorem~1.1]{MAD}.

\medskip
The main question studied in the present paper is the following.
\begin{quote}
  \setlength{\fboxsep}{8pt}
  \setlength{\fboxrule}{0.5pt}
  \noindent\fbox{%
    \begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
    \centering\itshape
    For which real numbers $p>0$ does the inequality
    \[
      \E|V_C-\E V_C|^p
      \le \E|V_{\Lambda_d}-\E V_{\Lambda_d}|^p
    \]
    hold for every integer $d\ge2$ and every nonempty closed convex
    cone $C\subseteq\R^d$?
    \end{minipage}%
  }
\end{quote}
We require the same exponent $p$ to work in every dimension.

\subsection{Main result}\label{subsec:classification}
The next theorem classifies the set
of all such exponents. It turns out that this set consists of an isolated point and a closed interval.

\medskip
\begingroup
\setlength{\fboxsep}{8pt}
\setlength{\fboxrule}{0.5pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{theorem}\label{thm:classification}
Let $p>0$. The following statements are equivalent.
\begin{enumerate}
\item[\textup{(a)}] For every integer $d\ge2$ and every nonempty
closed convex cone $C\subseteq\R^d$,
\begin{equation}\label{eq:lorentz-maximum}
  M_p(C)\le M_p(\Lambda_d).
\end{equation}
\item[\textup{(b)}] We have $p\in\{2\}\cup[3,5]$.
\end{enumerate}
For every $p\in\{2\}\cup[3,5]$ and every $d\ge2$, equality in
\eqref{eq:lorentz-maximum} holds if and only if $C=Q\Lambda_d$ for
some $Q\in O(d)$, where $O(d)$ denotes the orthogonal group of $\R^d$.
\end{theorem}
\end{minipage}%
}\par
\endgroup
\medskip

The Lorentz cone maximizes both the second and the third absolute
central moments in every dimension. Yet for $p=5/2$, in every
sufficiently large odd dimension, an arbitrarily small change of the
angle $\pi/4$ can increase the moment.

Table~\ref{tab:classification} summarizes the five cases. For $2<p<3$
the threshold for the odd dimensions may depend on $p$.

\begin{table}[ht]
\caption{Does the Lorentz cone maximize $M_p$ in every dimension $d\ge2$?}\label{tab:classification}
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lcl@{}}
\toprule
Exponent & Answer & Upper bound or counterexample\\
\midrule
$0<p<2$    & No  & Counterexamples in dimension two\\
$p=2$      & Yes & Variance bound \cite[Corollary~1.7]{Kabluchko}\\
$2<p<3$    & No  & Counterexamples in all sufficiently large odd dimensions\\
$3\le p\le5$ & Yes & Theorem~\ref{thm:monotonicity} and \eqref{eq:fixed-moment} below\\
$p>5$      & No  & Counterexamples in dimension two\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Circular cones and the role of dimension two}
\label{subsec:circular-plane}

Fix $d\ge2$ and let $e_1$ be the first standard basis vector of
$\R^d$. For $0\le\alpha\le\pi/2$ put
\begin{equation}\label{eq:circular}
 K_\alpha:=\Circ_d(\alpha)
   :=\{x\in\R^d:\langle x,e_1\rangle\ge\|x\|\cos\alpha\}.
\end{equation}
A nonzero vector belongs to $K_\alpha$ if and only if it makes an
angle of at most $\alpha$ with $e_1$. We call $K_\alpha$ and its
orthogonal images \emph{circular cones of half-opening angle $\alpha$}.
In particular, $K_0$ is a ray, $K_{\pi/4}=\Lambda_d$ and $K_{\pi/2}$
is a halfspace.

\medskip
\noindent\textit{Complementary angles.}
The polar cone of $C$ is
$C^\circ=\{y\in\R^d:\langle x,y\rangle\le0\text{ for every }x\in C\}$.
Polarity reverses the order of the intrinsic volumes,
$\upsilon_k(C^\circ)=\upsilon_{d-k}(C)$
\cite[Fact~5.5, (5.2)]{ALMT}. Thus $V_{C^\circ}\law d-V_C$, where
$\law$ denotes equality in distribution. Taking expectations and then
subtracting the respective means gives
\begin{equation}\label{eq:polarity}
  \delta(C^\circ)=d-\delta(C),\qquad M_p(C^\circ)=M_p(C)
  \quad(p>0).
\end{equation}
Since $K_\alpha^\circ=-K_{\pi/2-\alpha}$ and orthogonal transformations
preserve the intrinsic volumes, we obtain
\begin{equation}\label{eq:complement}
 \delta(K_{\pi/2-\alpha})=d-\delta(K_\alpha),\qquad
 M_p(K_{\pi/2-\alpha})=M_p(K_\alpha).
\end{equation}
In particular, $\delta(\Lambda_d)=d/2$. To compare the moments of
circular cones, it suffices to consider $0\le\alpha\le\pi/4$.

\medskip
\noindent\textit{Prescribing the statistical dimension.}
Every nonempty closed convex cone $C$ other than $\{0\}$ and $\R^d$
contains a ray and is contained in a halfspace through the origin.
Consequently $1/2\le\delta(C)\le d-1/2$. Here we used the statistical
dimension of a ray, \eqref{eq:polarity} and monotonicity of $\delta$
under inclusion.
The function $\alpha\mapsto\delta(K_\alpha)$ is continuous and strictly
increasing from $1/2$ to $d-1/2$. Indeed, circular cones vary
continuously with $\alpha$ in the metric on spherical sections, and
$K_\alpha\subsetneq K_\beta$ whenever $\alpha<\beta$. Statistical
dimension is strictly increasing under strict inclusion
\cite[Remark~1.9]{Kabluchko}. Thus there is a unique angle $\alpha$
such that $\delta(K_\alpha)=\delta(C)$.

Write $\delta$ for this common value. By \cite[Theorem~1.3]{Kabluchko},
$V_C$ is dominated by $V_{K_\alpha}$ in \emph{convex order}. This means
that for every convex function $\varphi:\R\to\R$,
\begin{equation}\label{eq:convex-order}
  \E\varphi(V_C)\le\E\varphi(V_{K_\alpha}).
\end{equation}
The equality of the means is important. We can subtract the same
number $\delta$ from both random variables to center them. Applying
\eqref{eq:convex-order} to $\varphi(x)=|x-\delta|^p$ gives
\begin{equation}\label{eq:fixed-moment}
  M_p(C)\le M_p(K_\alpha),\qquad p\ge1.
\end{equation}
For each such $p$, equality holds precisely when $C$ is an orthogonal
image of $K_\alpha$ \cite[(1.24)]{Kabluchko}. The equality criterion
in \cite[Theorem~1.3]{Kabluchko} applies whenever the restriction of
$\varphi$ to $\{0,\ldots,d\}$ is not affine. For $p>1$ this follows
from strict convexity. For $p=1$, since $0<\delta<d$, the graph of
$x\mapsto |x-\delta|$ lies strictly below the chord joining its values
at $0$ and $d$ at every integer between $1$ and $d-1$.

The two excluded cones $\{0\}$ and $\R^d$ have zero moment, whereas
a ray has moment $2^{-p}$. Thus for $p\ge1$,
\begin{equation}\label{eq:reduce}
 \max_{\substack{C\subseteq\R^d\\ C\text{ a nonempty closed convex cone}}}
   M_p(C)
 =\max_{0\le\alpha\le\pi/4} M_p(K_\alpha).
\end{equation}
The maximum on the right exists by continuity. For $0<p<1$ the function
$x\mapsto|x-\delta|^p$ fails to be convex. To disprove
\eqref{eq:lorentz-maximum} in this range, a single circular cone
with a larger moment suffices for each $p$.

\noindent\textit{Which exponents work in the plane?}
Let $d=2$ and first suppose that $0<\alpha<\pi/2$. Then $K_\alpha$
is a sector of angle $2\alpha$. A standard Gaussian vector projects
into its interior precisely when the vector itself lies there, an event
of probability $\alpha/\pi$. Its projection is the origin precisely
when the vector lies in the polar sector of angle $\pi-2\alpha$.
With the remaining probability $1/2$, the projection lies on one
of the two boundary rays and differs from the origin. Thus
\begin{equation}\label{eq:plane-probabilities}
 \bigl(\upsilon_0(K_\alpha),\upsilon_1(K_\alpha),\upsilon_2(K_\alpha)\bigr)
   =\left(\frac12-\frac{\alpha}{\pi},\frac12,\frac{\alpha}{\pi}\right),
 \qquad
 \delta(K_\alpha)=\frac12+\frac{2\alpha}{\pi}.
\end{equation}
By continuity, these formulas also hold at $\alpha=0$ and $\alpha=\pi/2$,
where $K_\alpha$ is a ray and a halfspace, respectively.

By \eqref{eq:complement}, we may take $0\le\alpha\le\pi/4$. It is
convenient to use the distance of the mean from the integer $1$ as
our parameter,
\begin{equation}\label{eq:plane-parameter}
  h:=1-\delta(K_\alpha)=\frac12-\frac{2\alpha}{\pi},
  \qquad 0\le h\le\frac12 .
\end{equation}
Write $m_p(h):=M_p(K_\alpha)$. The distances of $0,1,2$ from the
mean $1-h$ are $1-h,h,1+h$, respectively. By
\eqref{eq:plane-probabilities},
\begin{equation}\label{eq:plane-moment}
 m_p(h)=\frac{1+2h}{4}(1-h)^p+\frac12h^p
                   +\frac{1-2h}{4}(1+h)^p .
\end{equation}
At $h=0$ we obtain $m_p(0)=M_p(\Lambda_2)=1/2$ for every $p>0$.

To see when a small change of angle increases the moment, keep the
middle term of \eqref{eq:plane-moment} unchanged and expand the other
two at $h=0$. Their sum is even in $h$, and the coefficient of $h^2$
is $\tfrac12\bigl(p(p-1)/2-2p\bigr)$. Thus, for fixed $p>0$,
\begin{equation}\label{eq:plane-expansion}
 m_p(h)-m_p(0)=\frac12h^p+\frac{p(p-5)}4h^2+O_p(h^4)
 \qquad(h\downarrow0).
\end{equation}
If $0<p<2$, the positive term $h^p/2$ dominates. If $p>5$, the
quadratic term dominates and its coefficient is positive. In both
cases $m_p(h)>m_p(0)$ for all sufficiently small $h>0$.

For the converse, direct expansion of \eqref{eq:plane-moment} gives
\begin{equation}\label{eq:plane-endpoints}
 \frac12-m_2(h)=h^2,\qquad
 \frac12-m_5(h)=\frac{h^4}{2}(15-h+2h^2).
\end{equation}
Both are positive for $0<h\le1/2$. For fixed $h$, the function
$p\mapsto m_p(h)$ is convex, since each summand in
\eqref{eq:plane-moment} is either a nonnegative multiple of an
exponential in $p$ or identically zero. Hence for $2\le p\le5$ and
$0<h\le1/2$,
\begin{equation}\label{eq:plane-interpolation}
 m_p(h)\le\frac{5-p}{3}m_2(h)+\frac{p-2}{3}m_5(h)<\frac12=m_p(0).
\end{equation}
Together with \eqref{eq:fixed-moment}, this proves that the Lorentz
cone maximizes $M_p$ in the plane exactly for $2\le p\le5$, and then
uniquely up to orthogonal transformations.

The last step in \eqref{eq:plane-interpolation} uses a special feature
of the plane. The absolute deviation $|V_{\Lambda_2}-1|$ takes only
the values $0$ and $1$, so its $p$th moment is independent of $p$.
For $d\ge3$, the Lorentz moment itself is strictly convex in $p$.
Indeed, $\PP\{V_{\Lambda_d}=0\}$ is the fraction of the surface area
of $\mathbb S^{d-1}$ occupied by the spherical cap
$\Lambda_d^\circ\cap\mathbb S^{d-1}$, as recalled in
Section~\ref{sec:differentiation}. This fraction is positive.
Thus the term $\upsilon_0(\Lambda_d)(d/2)^p$ in \eqref{eq:moment}
is strictly convex in $p$, since $d/2>1$, and all the remaining
terms are convex. Interpolation between two known upper bounds gives
the chord joining two values of the Lorentz moment. This chord lies
strictly above the desired bound at every intermediate exponent.

\subsection{The role of the parity of the dimension for
\texorpdfstring{$2<p<3$}{2 < p < 3}}\label{subsec:parity}

Why does the interval $(2,3)$ disappear when we require the inequality
in every dimension? It suffices to study angles arbitrarily close to
$\pi/4$. We use the parameter
\begin{equation}\label{eq:angular-moment}
 t=\cos(2\alpha),\qquad
 \alpha(t)=\frac12\arccos t,\qquad
 \Mom(t):=M_p(K_{\alpha(t)}),\qquad -1\le t\le1.
\end{equation}
The Lorentz cone corresponds to $t=0$. Replacing $\alpha$ by
$\pi/2-\alpha$ changes $t$ to $-t$, so \eqref{eq:complement} gives
\begin{equation}\label{eq:evenness}
  \Mom(-t)=\Mom(t),\qquad \Mom(0)=M_p(\Lambda_d).
\end{equation}
For $p>2$ the function $x\mapsto|x|^p$ is twice continuously
differentiable, even at zero. The intrinsic volumes of $K_{\alpha(t)}$
are smooth for $-1<t<1$, as we recall in
Section~\ref{sec:differentiation}. Thus $\Mom'(0)=0$ and we
can study the sign of $\Mom''(0)$. Both derivatives are taken with
respect to $t$.

\begin{theorem}\label{thm:curvature}
Fix $2<p<3$ and put $a=p-2$. The series
\begin{equation}\label{eq:midpoint}
 E_a:=2\sum_{k=0}^\infty
 \left[\left(k+\frac12\right)^a-\int_k^{k+1}x^a\dd x\right]
\end{equation}
converges and $E_a>0$. With $n=(d-2)/2$, we have
\begin{align}
 \lim_{\substack{d\to\infty\\d\ {\rm odd}}}
    \frac{\Mom''(0)}{n^{3/2}}
   &=\frac{p(p-1)}{\sqrt{2\pi}}\,E_a,
       \label{eq:odd-curvature}\\
 \lim_{\substack{d\to\infty\\d\ {\rm even}}}
    \frac{\Mom''(0)}{n^{3/2}}
   &=-\frac{p(p-1)}{\sqrt{2\pi}}\,\frac{E_a}{1-2^{-a}}.
       \label{eq:even-curvature}
\end{align}
\end{theorem}

Theorem~\ref{thm:curvature-remainder} gives a bound for the error in
both limits. For every $d\ge3$ and $2<p<3$, the absolute difference
between $\Mom''(0)/n^{3/2}$ and the right-hand side of
\eqref{eq:odd-curvature} or \eqref{eq:even-curvature}, according to
the parity of $d$, is at most $C n^{-(3-p)/2}$. The constant $C$ is
independent of $d$ and $p$. The exponent $(3-p)/2$ is positive,
so for fixed $p$ this bound tends to zero as $d\to\infty$. The
bound does not tend to zero uniformly in $2<p<3$. For example, if
$n>e$ and $p=3-1/\log n$, the bound is $C e^{-1/2}$.

For each fixed $2<p<3$, it follows that the function
$\alpha\mapsto M_p(K_\alpha)$ has a \emph{strict local minimum} at
$\pi/4$ in all sufficiently large odd dimensions and a \emph{strict
local maximum} there in all sufficiently large even dimensions.
How large $d$ has to be may depend on $p$. For each fixed $d$
and $p>2$, Taylor's formula gives
\begin{equation}\label{eq:at-zero}
 \Mom(t)-\Mom(0)=\tfrac12\Mom''(0)t^2+o(t^2)
 \qquad(t\to0).
\end{equation}
The limit in \eqref{eq:odd-curvature} is positive. Thus in every
sufficiently large odd dimension the difference in \eqref{eq:at-zero}
is positive for all sufficiently small nonzero $t$. This produces the
counterexamples required in Theorem~\ref{thm:classification}. The
negative limit in \eqref{eq:even-curvature} gives the opposite local
inequality in even dimensions. It leaves open the comparison with
angles farther from $\pi/4$.

For the mean absolute deviation the roles of the two parities are
reversed. When $p=1$, the function $\alpha\mapsto M_1(K_\alpha)$
has a unique global maximum at $\pi/4$ in odd dimensions and a strict
local minimum there in even dimensions
\cite[Theorem~1.1 and Proposition~1.4]{MAD}.

\medskip
\noindent\textit{Why do the two limits have opposite signs?}
At the Lorentz cone the centered values in \eqref{eq:moment} are
$k-d/2$, $k=0,\ldots,d$. They are half-integers in odd dimensions
and integers in even dimensions. On each interval $[k,k+1]$ with
integer $k\ge0$, the midpoint is a half-integer and both
endpoints are integers. In Subsection~\ref{subsec:two-errors} we
show how these points give rise to two different integration rules
in the leading term of $\Mom''(0)$.

To see why the signs differ, approximate the integral of $x^a$ over each unit interval
by the value at the midpoint or by the average of the two endpoint
values. In both cases take the approximation minus the integral.
Doubling the sum of the errors to include the negative half-line for
$|x|^a$ gives $E_a$ for the midpoint rule and
\begin{equation}\label{eq:trapezoid}
 T_a:=2\sum_{k=0}^\infty
 \left[\frac{k^a+(k+1)^a}{2}-\int_k^{k+1}x^a\dd x\right]
\end{equation}
for the trapezoidal rule. Strict concavity gives $E_a>0$ and $T_a<0$,
term by term, as illustrated in Figure~\ref{fig:integration}. For $k\ge1$ both errors are $O_a(k^{a-2})$ by Taylor's
formula about $k+1/2$, since the two rules integrate affine functions
exactly. Thus both series converge absolutely.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.98cm,y=2.84cm,
     every node/.style={font=\small,inner sep=2pt},
     graph/.style={line width=1.05pt,draw=curveink},
     approx/.style={line width=.85pt,draw=ruleink},
     axis/.style={draw=black!70,line width=.45pt}]
  \foreach \offset/\lab in {0/Midpoint rule,1.37/Trapezoidal rule}{
    \begin{scope}[xshift=\offset*4.98cm]
      \node[anchor=south] at (.5,1.14) {\lab};
      \ifdim\offset pt=0pt
        \fill[ruleink!24] (0,0) .. controls (0,.33333333) and (.33333333,.66666667) .. (1,1)
          -- (1,1.06066017) -- (0,.35355339) -- cycle;
        \draw[approx] (0,.35355339)--(1,1.06066017);
        \draw[densely dashed,black!55] (.5,0)--(.5,.70710678);
        \node[below] at (.5,0) {$1/2$};
      \else
        \fill[curveink!17] (0,0) .. controls (0,.33333333) and (.33333333,.66666667) .. (1,1) -- cycle;
        \draw[approx] (0,0)--(1,1);
      \fi
      \draw[axis] (0,1.1)--(0,0)--(1.05,0);
      \draw[axis] (1,0)--(1,-.03);
      \node[below] at (0,0) {$0$};
      \node[below] at (1,0) {$1$};
      \draw[graph] (0,0) .. controls (0,.33333333) and (.33333333,.66666667) .. (1,1);
      \ifdim\offset pt=0pt
        \fill[black] (.5,.70710678) circle (1.45pt);
      \else
        \fill[black] (0,0) circle (1.45pt) (1,1) circle (1.45pt);
      \fi
    \end{scope}
  }
\end{tikzpicture}
\caption{The graph of $x^{1/2}$ on $[0,1]$. On the left the tangent at
the midpoint lies above the graph. Its integral equals the midpoint
value. On the right the chord lies below the graph. Its integral equals
the average of the endpoint values. The shaded areas give the absolute
errors of the two approximations.}
\label{fig:integration}
\end{figure}

To relate the constants, bisect each unit interval and apply the
trapezoidal rule on both halves. This gives the average of the two
original approximations, with weights $1/4,1/2,1/4$ at the left
endpoint, midpoint and right endpoint. On the other hand, substituting
$x=y/2$ shows that the total error for intervals of length $1/2$ is
$2^{-a-1}T_a$. Hence
\begin{equation}\label{eq:error-relation}
 \frac{T_a+E_a}{2}=2^{-a-1}T_a,\qquad
 T_a=-\frac{E_a}{1-2^{-a}}.
\end{equation}
Thus the constants in \eqref{eq:odd-curvature} and
\eqref{eq:even-curvature} are $p(p-1)/\sqrt{2\pi}$ times $E_a$ and
$T_a$, respectively.

\subsection{Monotonicity and quantitative estimates for
\texorpdfstring{$3\le p\le5$}{3 <= p <= 5}}\label{subsec:positive}

Given two circular cones in the same dimension, which has the larger
moment? For $3\le p\le5$, the closer the half-opening angle is
to $\pi/4$, the larger the moment. Complementary angles give equal
moments by \eqref{eq:complement}.

\begin{theorem}\label{thm:monotonicity}
Let $d\ge2$ and $3\le p\le5$. The function
\begin{equation}\label{eq:moment-angle}
  \alpha\longmapsto M_p(K_\alpha)
\end{equation}
is strictly increasing on $[0,\pi/4]$ and strictly decreasing on
$[\pi/4,\pi/2]$.

Moreover, for $d\ge3$, $3\le p\le5$ and $0\le t<1$, the function
$\Mom$ defined in \eqref{eq:angular-moment} satisfies
\begin{equation}\label{eq:derivative-bound}
  -\Mom'(t)\ge c\,d\,t\bigl(1+d(1-t^2)\bigr)^{(p-2)/2},
  \qquad c=\frac1{6400}.
\end{equation}
\end{theorem}

The minus sign in \eqref{eq:derivative-bound} comes from the choice
of parameter. As $\alpha$ increases from $0$ to $\pi/4$, $t$ decreases
from $1$ to $0$. The constant $c$ is independent of $d$, $p$ and $t$.
For $p=2$ the strict monotonicity of \eqref{eq:moment-angle} was
proved in \cite[Theorem~1.6]{Kabluchko}.

\begin{corollary}\label{cor:deficit}
For $d\ge3$, $3\le p\le5$ and $0\le\alpha\le\pi/2$ we have
\begin{equation}\label{eq:deficit}
  M_p(\Lambda_d)-M_p(K_\alpha)
       \ge c_1 d^{p/2}\cos^2(2\alpha),
       \qquad c_1=\frac1{32\,000}.
\end{equation}
\end{corollary}

\begin{proof}
Put $t=|\cos(2\alpha)|$. By \eqref{eq:evenness} the left-hand side
of \eqref{eq:deficit} equals $\Mom(0)-\Mom(t)$. For $0\le t<1$,
integration of \eqref{eq:derivative-bound} gives
\begin{align*}
 \Mom(0)-\Mom(t)
 &\ge c\,d^{p/2}\int_0^t u(1-u^2)^{(p-2)/2}\dd u\\
 &=\frac{c}{p}d^{p/2}\bigl(1-(1-t^2)^{p/2}\bigr)
 \ge \frac c5 d^{p/2}t^2 .
\end{align*}
In the last step we used $p\le5$ and $(1-t^2)^{p/2}\le1-t^2$.
Continuity gives the same bound at $t=1$. Since $c/5=\frac{1}{32\,000}$,
this proves \eqref{eq:deficit}.
\end{proof}

The restriction $d\ge3$ in Corollary~\ref{cor:deficit} is necessary.
In the plane, for $p=5$ and $\alpha\le\pi/4$, the parameter $h$ in
\eqref{eq:plane-parameter} satisfies $\cos(2\alpha)=\sin(\pi h)$.
By \eqref{eq:plane-endpoints} the difference
$M_5(\Lambda_2)-M_5(K_\alpha)$ is asymptotic to $15h^4/2$ as
$h\downarrow0$, whereas $\cos^2(2\alpha)$ is asymptotic to $\pi^2h^2$.
No positive constant $c_1$ can give \eqref{eq:deficit} in this case.

To compare Theorems~\ref{thm:monotonicity} and~\ref{thm:curvature},
divide \eqref{eq:derivative-bound} by $t>0$ and let $t\downarrow0$.
Since $\Mom'(0)=0$, we obtain
\begin{equation}\label{eq:curvature-positive-range}
  \Mom''(0)\le -c\,d(1+d)^{(p-2)/2}
  \qquad(d\ge3,\ 3\le p\le5).
\end{equation}
In particular, at $p=3$ the second derivative is negative in every
dimension $d\ge3$. For each fixed $p$ strictly between $2$ and $3$,
it is positive in all sufficiently large odd dimensions by
\eqref{eq:odd-curvature}.

\medskip
\noindent\textit{An estimate for arbitrary cones.}
For a nonempty closed convex cone $C\subseteq\R^d$ other than
$\{0\}$ and $\R^d$, let $\widehat C=K_\alpha$ be the circular cone
in \eqref{eq:circular} with $\delta(K_\alpha)=\delta(C)$.
For $C=\{0\}$ or $C=\R^d$ put $\widehat C=C$.
Theorem~\ref{thm:general-deficit} gives, for $d\ge3$ and $3\le p\le5$,
\[
 M_p(\Lambda_d)-M_p(C)\ge
 \Var(V_{\widehat C})-\Var(V_C)
 +\frac{d^{p/2-2}}{8000}\left(\delta(C)-\frac d2\right)^2 .
\]
The first term on the right is the difference between the largest
variance at statistical dimension $\delta(C)$ and the variance of $V_C$.
The second term measures the departure of $\delta(C)$ from $d/2$.
For $d\ge3$ and $3\le p\le5$, equality holds precisely for
orthogonal images of $\Lambda_d$.

When $\delta(C)=d/2$, we have $\widehat C=\Lambda_d$ and the
second term vanishes. In this case the inequality holds for every
$d\ge2$ and every $p\ge3$ by \eqref{eq:half-deficit}. For $d\ge3$
the equality condition is unchanged. For $d=2$ every cone with
$\delta(C)=1$ gives equality.

\subsection{Main ideas of the proof and organization of the paper}
\label{subsec:outline}

Theorems~\ref{thm:curvature} and~\ref{thm:monotonicity} concern
different ranges of $p$. Their proofs start from the same identity
for the first derivative of $\Mom$.

\medskip
\noindent\textit{Differentiating the centered moment.}
Let $d\ge3$, $p>2$ and $-1<t<1$. As the angle varies, both the probabilities
in \eqref{eq:moment} and the number subtracted from $k$ change. Write
\begin{equation}\label{eq:common-notation}
 q_k(t)=\upsilon_k(K_{\alpha(t)}),\qquad
 \mu(t)=\sum_{k=0}^d kq_k(t),\qquad X_k(t)=k-\mu(t).
\end{equation}
To separate the two contributions, put
\[
  F(x)=\frac{|x|^p}{p(p-1)},\qquad
  g(x)=F'(x)=\frac{x|x|^{p-2}}{p-1},\qquad
  f(x)=g'(x)=|x|^{p-2}.
\]
Suppressing the argument $t$, we have
\begin{equation}\label{eq:two-contributions}
  \frac{\Mom'}{p(p-1)}
     =\sum_{k=0}^d q_k'F(X_k)
       -\mu'\sum_{k=0}^d q_k g(X_k).
\end{equation}
We explain why these two sums can be compared on intervals of length
two.

Put $n=(d-2)/2$. In Section~\ref{sec:differentiation} we
differentiate the explicit formulas for $q_k$ and obtain positive
coefficients $c_0(t),\ldots,c_{d-2}(t)$ such that
\begin{equation}\label{eq:two-step}
 q_k'=\frac n2(c_k-c_{k-2}),\qquad 0\le k\le d,
 \qquad c_j=0\ \text{for }j\notin\{0,\ldots,d-2\}.
\end{equation}
Thus a single coefficient $c_j$ contributes to $q_j'$ and $q_{j+2}'$ with
opposite signs. Multiplying \eqref{eq:two-step} by $k$ and summing
over $k$ gives $\mu'=-n\sum_{j=0}^{d-2}c_j$.
If we multiply \eqref{eq:two-step} by $F(X_k)$ and sum over $k$,
the coefficient $c_j$ occurs with the difference $F(X_j)-F(X_{j+2})$.
Since $F'=g$, this difference is $-\int_{X_j}^{X_{j+2}}g(y)\dd y$.
Consequently
\eqref{eq:two-contributions} becomes
\begin{equation}\label{eq:average-derivative}
 -\frac{\Mom'}{np(p-1)}
 =\sum_{j=0}^{d-2} c_j
 \left(\frac12\int_{X_j}^{X_{j+2}}g(y)\dd y
                   -\sum_{k=0}^d q_k g(X_k)\right).
\end{equation}

\medskip
\noindent\textit{Where the exponent $p-2$ enters.}
Let $x=X_{j+1}$ be the midpoint of $[X_j,X_{j+2}]$. Integration
by parts expresses the difference between the integral average and
a weighted average at the two endpoints in terms of $f=g'$,
\begin{equation}\label{eq:weighted-endpoints}
 \frac12\int_{-1}^1g(x+u)\dd u
 -\frac{1+t}{2}g(x-1)-\frac{1-t}{2}g(x+1)
 =\frac12\int_{-1}^1(t-u)f(x+u)\dd u .
\end{equation}
Why use these particular weights? Multiply \eqref{eq:weighted-endpoints}
by $c_j$ and sum over $j$. The weighted endpoint averages then give
$g(X_k)$ the coefficient
\[
  \frac{1+t}{2}c_k+\frac{1-t}{2}c_{k-2}=q_k+\rho_k,
\]
where the difference $\rho_k$ vanishes for $1\le k\le d-1$ by the
formulas in Section~\ref{sec:differentiation}. Summing over
$k$ gives $\sum_j c_j=1+\rho_0+\rho_d$. Thus, with
$G=\sum_{k=0}^d q_k g(X_k)$, equation~\eqref{eq:average-derivative}
takes the form
\begin{equation}\label{eq:derivative-outline}
\begin{aligned}
 -\frac{\Mom'}{np(p-1)}
 &=\sum_{j=0}^{d-2}\frac{c_j}{2}
     \int_{-1}^1(t-u)f(X_{j+1}+u)\dd u\\
 &\quad+\rho_0\bigl(g(X_0)-G\bigr)+\rho_d\bigl(g(X_d)-G\bigr).
\end{aligned}
\end{equation}
Only the two extreme values of $V_{K_{\alpha(t)}}$ require a
correction to the sum of integrals.

\noindent\textit{The second derivative at the Lorentz cone.}
The term $-u f(X_{j+1}+u)$ in \eqref{eq:derivative-outline}
leads us to consider
\begin{equation}\label{eq:B-intro}
 B(x):=\frac12\int_{-1}^1 u f(x+u)\dd u,\qquad
 B'(x)=\frac{f(x+1)+f(x-1)}2-\frac12\int_{x-1}^{x+1}f(y)\dd y .
\end{equation}
The formula for $B'$ follows by substituting $y=x+u$ before
differentiating. At $t=0$ the midpoints $X_{j+1}$ are $j-n$.
In Section~\ref{sec:curvature} we show that for $2<p<3$
the leading contribution to $\Mom''(0)$ comes from differentiating
$B(X_{j+1})$ with respect to $t$, which gives
$-\mu'(t)B'(X_{j+1})$.

By Taylor's formula in \eqref{eq:B-intro}, $B'(x)=O_p(|x|^{p-4})$
as $|x|\to\infty$. When $2<p<3$, the exponent $p-4$ is less than $-1$.
This allows us to sum over all half-integers in odd dimensions and
over all integers in even dimensions. For $a=p-2$, Section~\ref{sec:curvature} identifies the
sums with the errors in \eqref{eq:midpoint} and \eqref{eq:trapezoid},
\begin{equation}\label{eq:lattice-sums}
  \sum_{x\in\Z+1/2} B'(x)=E_a,\qquad
  \sum_{x\in\Z} B'(x)=T_a.
\end{equation}
For $2<p<3$ the function
$x^{p-2}$ is strictly concave on $[0,\infty)$. At $p=3$ it becomes
linear there, and for $p>3$ it is strictly convex.

\medskip
\noindent\textit{The first derivative for $3\le p\le5$.}
In this range $f$ is convex on the whole real line. We need an
estimate for the derivative at every $0<t<1$. Near $t=0$ we must
account for the cancellation that gives $\Mom'(0)=0$. Near $t=1$
the cone approaches a ray and the probability at $0$ approaches
$1/2$. Here we combine the two correction terms in
\eqref{eq:derivative-outline} with the integrals before estimating
their sum.
Between these two ranges, we can estimate the terms separately.

Section~\ref{sec:differentiation} also proves strict
monotonicity in the plane. The calculation in
Subsection~\ref{subsec:circular-plane} only compares each angle
with $\pi/4$. For $d\ge3$, Section~\ref{sec:estimates}
gives estimates for the coefficients $c_j$ and the integrals in
\eqref{eq:derivative-outline}. In Section~\ref{sec:large}
we use them to prove \eqref{eq:derivative-bound} for $d\ge202$
and $0\le t\le8/9$. Section~\ref{sec:ray} proves
\eqref{eq:derivative-bound} for $8/9\le t<1$ in every dimension
$d\ge3$.

\medskip
\noindent\textit{Scope of the computer-assisted proof.}
The only range left for Section~\ref{sec:verification} is
\begin{equation}\label{eq:finite-range}
 3\le d\le201,\qquad 0\le t\le\frac89,\qquad 3\le p\le5 .
\end{equation}
For each of these dimensions we subdivide the rectangle of parameters
$(t,p)$ into smaller rectangles. We use the same bound as in
Sections~\ref{sec:large} and~\ref{sec:ray},
\[
 \mathcal D(t):=-\frac{\Mom'(t)}{np(p-1)}\ge\frac1{20}\,tH(t),
 \qquad H(t):=\sum_{j=0}^{d-2}\frac{c_j(t)}2
       \int_{-1}^1 f(X_{j+1}(t)+u)\dd u .
\]
On rectangles disjoint from $t=0$ we verify this inequality directly.
At $t=0$ both sides vanish. On rectangles $[0,b]\times[p_0,p_1]$
we therefore verify $\mathcal D'(x)>H(y)/20$ for all $x,y\in[0,b]$
and each fixed $p\in[p_0,p_1]$. Taking $y=t$ and integrating in $x$
from $0$ to $t$ gives the desired bound since $\mathcal D(0)=0$
by \eqref{eq:evenness}.

All bounds hold throughout the corresponding closed rectangles.
Section~\ref{sec:verification} explains how convexity in the
exponent reduces the verification to finitely many inequalities,
which the accompanying program checks using integer arithmetic
with outward rounding.

The Python program used in the proof of Theorem~\ref{thm:finite},
its output for each of the dimensions $d=3,\ldots,201$, and
instructions for reproducing the computation are available as
ancillary files on the Hexagon page of this paper.

\medskip
\noindent\textit{From circular cones to arbitrary cones.}
Section~\ref{sec:conclusion} proves Theorem~\ref{thm:classification}
by combining the counterexamples from \eqref{eq:plane-expansion}
and \eqref{eq:odd-curvature} with the comparison \eqref{eq:fixed-moment}
and strict monotonicity on either side of $\pi/4$.
To prove Theorem~\ref{thm:general-deficit}, we first compare cones
with the same statistical dimension $\delta$. For $p\ge3$, the function
$x\mapsto |x-\delta|^p-(x-\delta)^2$ has second derivative $-2$ at
$\delta$. Yet its linear interpolation between consecutive integers
is convex. Since $V_C$ takes only integer values, we can apply
\eqref{eq:convex-order} to this interpolation. We then use
\eqref{eq:deficit} and \eqref{eq:eta-bound} to estimate the remaining
difference in terms of $|\delta-d/2|$.


\section{Circular cones and differentiation of absolute central moments}
\label{sec:differentiation}

We first prove the planar case of Theorem~\ref{thm:monotonicity}
and determine the full range of exponents for which strict
monotonicity holds in the plane. For $d\ge3$ we derive the formula
for $\Mom'$ announced in \eqref{eq:derivative-outline}. We first
explain how the changing mean enters the derivative of a centered
expectation. We then identify the contributions of the probabilities
at $0$ and $d$.

\subsection{Strict monotonicity in dimension two}\label{subsec:plane-monotonicity}
In \eqref{eq:plane-interpolation} we compared every angle with $\pi/4$.
We now compare any two angles on the same side of $\pi/4$.

\begin{proposition}\label{prop:plane-monotonicity}
Let $d=2$ and $p>0$. The function $\alpha\mapsto M_p(K_\alpha)$ is
strictly increasing on $[0,\pi/4]$ and strictly decreasing on
$[\pi/4,\pi/2]$ if and only if $2\le p\le5$.
\end{proposition}

\begin{proof}
For $0<p<2$ or $p>5$, the expansion \eqref{eq:plane-expansion}
gives angles arbitrarily close to $\pi/4$ with a larger moment.
Suppose now that $2\le p\le5$. By \eqref{eq:complement}, it suffices to
consider $0\le\alpha\le\pi/4$. As $\alpha$ increases from $0$ to $\pi/4$,
the parameter $h=1/2-2\alpha/\pi$ in \eqref{eq:plane-parameter}
decreases from $1/2$ to $0$.
We will prove that $m_p'(h)<0$ for $0<h<1/2$, where $m_p$ is given by
\eqref{eq:plane-moment}.

For $r\ge0$ put
\[
 S_r=(1+h)^r+(1-h)^r,\qquad D_r=(1+h)^r-(1-h)^r.
\]
Then \eqref{eq:plane-moment} reads $4m_p(h)=S_p-2hD_p+2h^p$.
Since $S_p'=pD_{p-1}$ and $D_p'=pS_{p-1}$, we obtain
\[
 -4m_p'(h)=2D_p+2phS_{p-1}-pD_{p-1}-2ph^{p-1}.
\]
Writing $D_p=D_{p-1}+hS_{p-1}$ gives
\begin{equation}\label{eq:plane-diff}
 -4m_p'(h)=2(p+1)hS_{p-1}-(p-2)D_{p-1}-2ph^{p-1}.
\end{equation}
Since the coefficient of $D_{p-1}$ is nonpositive, we need an
upper bound for
\begin{equation}\label{eq:plane-diff-integral}
 D_{p-1}=(p-1)\int_{-h}^h(1+x)^{p-2}\dd x .
\end{equation}

\smallskip
\noindent\textit{Case $2\le p\le3$.}
The integrand is concave, so its average is at most its midpoint
value $1$. Thus $D_{p-1}\le2(p-1)h$. Also $S_{p-1}\ge2$ by convexity
of $x^{p-1}$ on $[0,\infty)$. Substituting in \eqref{eq:plane-diff} gives
\[
 -4m_p'(h)\ge 2ph(5-p-h^{p-2})>0,
\]
since $5-p\ge2$ and $h^{p-2}\le1$.

\smallskip
\noindent\textit{Case $3\le p\le5$.}
The integrand in \eqref{eq:plane-diff-integral} is convex, so its
average is at most the average of its endpoint values. Hence
$D_{p-1}\le(p-1)hS_{p-2}$. Substitute this bound and
$S_{p-1}=S_{p-2}+hD_{p-2}$ in \eqref{eq:plane-diff}.
Since $2(p+1)-(p-2)(p-1)=p(5-p)$, we get
\begin{align*}
 -4m_p'(h)
 &\ge p(5-p)hS_{p-2}+2(p+1)h^2D_{p-2}-2ph^{p-1}\\
 &\ge 2ph(5-p-h^{p-2})+4(p+1)h^3.
\end{align*}
Indeed, for $r\ge1$ we have $S_r\ge2$ by convexity and $D_r\ge2h$
because $(1+h)^r\ge1+h$ and $(1-h)^r\le1-h$.
For $3\le p\le4$ we have $5-p\ge1\ge h^{p-2}$. For $4\le p\le5$,
the positive term $4(p+1)h^3$ exceeds $2ph^{p-1}$ since
$h^{p-1}\le h^3$. This proves strict positivity even at $p=5$,
where the term containing $5-p$ vanishes.

Thus $m_p'(h)<0$ throughout $(0,1/2)$. Since $m_p$ is continuous
on $[0,1/2]$, the mean value theorem gives strict decrease on this
closed interval. Recalling that $h$ decreases as $\alpha$ increases
and using \eqref{eq:complement} proves the assertion.
\end{proof}

\subsection{Intrinsic volumes of circular cones in dimensions
\texorpdfstring{$d\ge3$}{d at least 3}}\label{subsec:probabilities}

From here through Section~\ref{sec:verification} we take $d\ge3$
unless otherwise stated. Recall \eqref{eq:angular-moment} and put
\begin{equation}\label{eq:parameters}
 n=\frac{d-2}{2},\qquad t=\cos(2\alpha),\qquad
 u=\frac{1-t}{2},\qquad v=\frac{1+t}{2},\qquad s=1-t^2.
\end{equation}
Thus $u=\sin^2\alpha$, $v=\cos^2\alpha$, $u+v=1$ and $s=4uv$.
The number $n$ is an integer for even $d$ and a half-integer for odd
$d$. Both cases are covered by the same formulas. We use $-1<t<1$
whenever we differentiate with respect to $t$.

\medskip
\noindent\textit{The probabilities at $1,\ldots,d-1$.}
For $q_k(t)=\upsilon_k(K_{\alpha(t)})$, where
$\alpha(t)=\tfrac12\arccos t$, the formula for the intrinsic volumes
of a circular cone \cite[Appendix~D, (D.2)]{ALMT} reads
\begin{equation}\label{eq:q-interior}
 q_k(t)=
 \frac{\Gamma(n+1)}
 {2\Gamma((k+1)/2)\Gamma((d-k+1)/2)}
 u^{(k-1)/2}v^{(d-k-1)/2},
 \qquad 1\le k\le d-1.
\end{equation}
At $t=\pm1$ we use the convention $0^0=1$.

\medskip
\noindent\textit{The probabilities at $0$ and $d$.}
The last intrinsic volume is the fraction of the surface area of the
unit sphere occupied by the cone. For a uniformly distributed point
on the sphere, the angle $z$ with $e_1$ has density proportional to
$\sin^{d-2}z$ on $[0,\pi]$. Its normalizing constant is
\begin{equation}\label{eq:cap-constant}
 C_n:=\left(\int_0^\pi\sin^{2n}z\dd z\right)^{-1}
     =\frac{\Gamma(n+1)}{\sqrt\pi\,\Gamma(n+1/2)}.
\end{equation}
The last equality follows by symmetry about $\pi/2$ and the substitution
$y=\sin^2z$ on $[0,\pi/2]$ in the beta integral. Consequently,
\begin{equation}\label{eq:q-caps}
 q_d(t)=C_n\int_0^{\alpha(t)}\sin^{2n}z\dd z,\qquad
 q_0(t)=q_d(-t).
\end{equation}
The second formula follows by polarity, since
$\alpha(-t)=\pi/2-\alpha(t)$. To differentiate the first integral,
use $\alpha'(t)=-1/(2\sqrt s)$ and $\sin^{2n}\alpha(t)=u^n$.
For $q_0$ use $q_0'(t)=-q_d'(-t)$. We obtain
\begin{equation}\label{eq:q-caps-diff}
 q_d'(t)=-\frac{C_n u^n}{2\sqrt s},\qquad
 q_0'(t)= \frac{C_n v^n}{2\sqrt s}.
\end{equation}

\medskip
\noindent\textit{Reflection and centering.}
Changing $t$ to $-t$ interchanges $u$ and $v$. Thus
\eqref{eq:q-interior} and \eqref{eq:q-caps} give
\begin{equation}\label{eq:q-reflection}
 q_k(-t)=q_{d-k}(t),\qquad 0\le k\le d.
\end{equation}
At $t=1$ the only nonzero probabilities are $q_0(1)=q_1(1)=1/2$.
By \eqref{eq:q-reflection}, at $t=-1$ they are
$q_{d-1}(-1)=q_d(-1)=1/2$. These are the distributions for a ray
and a halfspace, respectively.

With
$\mu(t)=\sum_{k=0}^d kq_k(t)$ and $X_k(t)=k-\mu(t)$ as in
\eqref{eq:common-notation}, it follows that
\begin{equation}\label{eq:reflect-probabilities}
 \mu(-t)=d-\mu(t),\qquad X_k(-t)=-X_{d-k}(t).
\end{equation}
In particular $\mu(0)=d/2=n+1$ and $X_{j+1}(0)=j-n$.
All the $q_k$ and $\mu$ are continuous on $[-1,1]$ and smooth
on $(-1,1)$. For $p>2$ the function $x\mapsto |x|^p$ has two
continuous derivatives on $\R$. Thus $\Mom(t)=\sum_{k=0}^d
q_k(t)|X_k(t)|^p$ is twice continuously differentiable on $(-1,1)$,
including at the points where $\mu(t)$ is an integer.

\subsection{Two identities for the intrinsic volumes of circular cones}
\label{subsec:two-identities}

Differentiating $q_k$ in \eqref{eq:q-interior} gives a difference of two
terms, one from each power of $u$ and $v$. The same term occurs again,
with the opposite sign, when we differentiate a probability two indices
away. To exhibit these terms, put
\begin{equation}\label{eq:c-definition}
 c_j(t):=
 \frac{\Gamma(n)}
 {2\Gamma((j+1)/2)\Gamma((d-j-1)/2)}
 u^{(j-1)/2}v^{(d-j-3)/2},
 \qquad 0\le j\le d-2,
\end{equation}
and set $c_j(t)=0$ for all other integer indices. Here and below
$-1<t<1$. In particular, $c_j(t)>0$ for $0\le j\le d-2$.

For $d\ge5$ and $1\le j\le d-3$, replacing $d$ by $d-2$ in
\eqref{eq:q-interior} gives exactly \eqref{eq:c-definition}.
Thus $c_j$ is the $j$th intrinsic volume of a circular cone of
the same half-opening angle in $\R^{d-2}$. This also holds for
$d=4$, since the only interior coefficient is $c_1=1/2$, in agreement
with \eqref{eq:plane-probabilities}.

At $j=0,d-2$ we have extended the formula for the interior indices to
the endpoints. These two coefficients require separate attention.
When $d=3$ there are no interior indices. The only nonzero coefficients
are $c_0=1/(2\sqrt u)$ and $c_1=1/(2\sqrt v)$.
In every dimension $d\ge3$, interchanging $u$ and $v$ in
\eqref{eq:c-definition} gives
\begin{equation}\label{eq:c-reflection}
 c_j(-t)=c_{d-2-j}(t),\qquad j\in\Z .
\end{equation}

\begin{lemma}\label{lem:two-identities}
For $d\ge3$ and $-1<t<1$, the probabilities in
\eqref{eq:q-interior} and \eqref{eq:q-caps} satisfy
\begin{align}
 q_k'&=\frac n2(c_k-c_{k-2}), &&0\le k\le d,
    \label{eq:q-difference}\\
 q_k&=vc_k+uc_{k-2}, &&1\le k\le d-1.
    \label{eq:q-combination}
\end{align}
\end{lemma}

\begin{proof}
We first consider $1\le k\le d-1$. The two identities follow from
\begin{equation}\label{eq:c-ratios}
  vc_k=\frac{d-k-1}{2n}q_k,\qquad
  uc_{k-2}=\frac{k-1}{2n}q_k.
\end{equation}
Indeed, for $1\le k\le d-2$, division of \eqref{eq:c-definition}
by \eqref{eq:q-interior} and the identity $\Gamma(x+1)=x\Gamma(x)$ give
\[
 \frac{vc_k}{q_k}
 =\frac{\Gamma(n)}{\Gamma(n+1)}
   \frac{\Gamma((d-k+1)/2)}{\Gamma((d-k-1)/2)}
 =\frac{d-k-1}{2n}.
\]
For $k=d-1$ both sides of the first identity in \eqref{eq:c-ratios}
vanish. To get the second identity, replace $k$ by $d-k$ and $t$ by
$-t$ in the first, then use \eqref{eq:q-reflection} and
\eqref{eq:c-reflection}. This also covers $k=1$.

Adding the identities in \eqref{eq:c-ratios} proves
\eqref{eq:q-combination}, since $2n=d-2$. Differentiating
\eqref{eq:q-interior}, with $u'=-1/2$ and $v'=1/2$, gives
\[
 q_k'=\left(\frac{d-k-1}{4v}-\frac{k-1}{4u}\right)q_k
       =\frac n2(c_k-c_{k-2}).
\]
It remains to check the derivatives at indices $0$ and $d$. From
\eqref{eq:c-definition}, \eqref{eq:cap-constant} and $s=4uv$ we get
\[
 c_0=\frac{\Gamma(n)}{2\sqrt\pi\,\Gamma(n+1/2)}
       u^{-1/2}v^{n-1/2}
     =\frac{C_n}{n}\frac{v^n}{2\sqrt{uv}} .
\]
Using \eqref{eq:c-reflection} for the other endpoint gives
\begin{equation}\label{eq:c-ends}
 c_0=\frac{C_n v^n}{n\sqrt{s}},\qquad
 c_{d-2}=\frac{C_n u^n}{n\sqrt{s}}.
\end{equation}
By \eqref{eq:q-caps-diff}, $q_0'=nc_0/2$ and $q_d'=-nc_{d-2}/2$.
This proves \eqref{eq:q-difference} also for $k=0,d$.
\end{proof}

\noindent\textit{The derivative of the statistical dimension.}
Write
\begin{equation}\label{eq:S-definition}
 S(t):=\sum_{j=0}^{d-2}c_j(t).
\end{equation}
Each $c_j$ occurs in \eqref{eq:q-difference} with coefficient $n/2$
in $q_j'$ and with coefficient $-n/2$ in $q_{j+2}'$. Hence, for
arbitrary numbers $b_0,\ldots,b_d$,
\begin{equation}\label{eq:sum-by-pairs}
 \sum_{k=0}^d q_k'b_k=\frac n2\sum_{j=0}^{d-2}c_j(b_j-b_{j+2}).
\end{equation}
Taking $b_k=k$ gives
\begin{equation}\label{eq:mu-prime}
 \mu'(t)=-nS(t)<0,\qquad X_k'(t)=nS(t).
\end{equation}
In particular, the statistical dimension can serve as a parameter in
place of $t$ on the entire open interval $(-1,1)$.

\medskip
\noindent\textit{The two endpoint corrections.}
Whereas \eqref{eq:q-difference} holds for every $k$, the identity
\eqref{eq:q-combination} holds only at the interior indices. To measure
the discrepancy at $0$ and $d$, put
\begin{equation}\label{eq:rho-ends}
 \rho_0(t):=vc_0-q_0,\qquad
 \rho_d(t):=uc_{d-2}-q_d.
\end{equation}
Summing $vc_k+uc_{k-2}$ over $k=0,\ldots,d$ gives $(v+u)S=S$.
By \eqref{eq:q-combination} and \eqref{eq:rho-ends} the same sum is
$1+\rho_0+\rho_d$. Thus
\begin{equation}\label{eq:S-corrections}
 S=1+\rho_0+\rho_d,\qquad
 \rho_d(t)=\rho_0(-t),\qquad S(-t)=S(t).
\end{equation}
The reflection identities follow from those for $c_j$ and $q_k$.

We record the derivatives of the quantities in \eqref{eq:S-corrections}.
First, logarithmic differentiation of \eqref{eq:c-definition} gives
\begin{equation}\label{eq:c-prime}
 s c_j'=\bigl((d-j-3)u-(j-1)v\bigr)c_j
        =\bigl(n-j-(n-1)t\bigr)c_j .
\end{equation}
In particular, since $v'=1/2$ and $s=4uv$,
\[
 s(vc_0)'=\bigl(2u+n-(n-1)t\bigr)vc_0
          =(1+2nu)vc_0 .
\]
On the other hand, $s q_0'=s n c_0/2=2nu\,vc_0$. Subtracting these
two expressions, then using reflection and \eqref{eq:S-corrections},
we obtain
\begin{equation}\label{eq:rho-prime}
 s\rho_0'=vc_0,\qquad s\rho_d'=-uc_{d-2},\qquad
 sS'=vc_0-uc_{d-2}.
\end{equation}

As $t\downarrow-1$, we have $v\to0$, $u\to1$ and
$vc_0=C_n v^{n+1/2}/(2n\sqrt u)\to0$ by \eqref{eq:c-ends}.
Also $q_0(t)\to0$ by \eqref{eq:q-caps}. Thus $\rho_0$ increases
strictly from zero. By reflection, both corrections are positive
on $(-1,1)$. In particular,
\begin{equation}\label{eq:rho-bounds}
 0<\rho_0<vc_0,\qquad 0<\rho_d<uc_{d-2},\qquad S>1 .
\end{equation}
The strict upper bounds follow from $q_0,q_d>0$.

\medskip
\noindent\textit{Values at the Lorentz cone.}
For use in Section~\ref{sec:curvature}, set $t=0$ in
\eqref{eq:c-ends}, \eqref{eq:c-prime} and \eqref{eq:rho-prime}.
Since $u=v=1/2$ and $s=1$, this gives
\begin{align}
 c_0(0)=c_{d-2}(0)&=\frac{\Gamma(n)}{2^n\sqrt\pi\,\Gamma(n+1/2)},
 &c_j'(0)&=(n-j)c_j(0), \label{eq:c-center}\\
 \rho_0'(0)=-\rho_d'(0)&=\frac12 c_0(0),
 &S'(0)&=0. \label{eq:rho-center}
\end{align}
Also $0<\rho_0(0)=\rho_d(0)<c_0(0)/2$ by
\eqref{eq:S-corrections} and \eqref{eq:rho-bounds}.

\subsection{Differentiation with respect to the statistical dimension}
\label{subsec:mean-derivative}

The coefficients $c_j$ have a probabilistic interpretation after
division by their sum $S$. To see why intervals of length two appear,
recall that \eqref{eq:sum-by-pairs} pairs the values at $j$ and $j+2$.
After centering, the corresponding interval is
$[X_j(t),X_{j+2}(t)]$. Its midpoint is
\begin{equation}\label{eq:midpoints}
 x_j(t):=X_{j+1}(t)=j+1-\mu(t),\qquad 0\le j\le d-2.
\end{equation}
Let $Y_t$ be a random variable taking these midpoints as its values,
with probabilities
\begin{equation}\label{eq:Y-law}
  \PP\{Y_t=x_j(t)\}=\frac{c_j(t)}{S(t)},\qquad 0\le j\le d-2.
\end{equation}
Let $U$ be uniform on $[-1,1]$ and independent of $Y_t$. Conditional
on $Y_t=x_j(t)$, the sum $Y_t+U$ is uniform on
$[X_j(t),X_{j+2}(t)]$. Thus for every continuous function
$\psi:\R\to\R$,
\begin{equation}\label{eq:mixture}
  \E\psi(Y_t+U)
   =\frac{1}{S(t)}\sum_{j=0}^{d-2}c_j(t)\,
         \frac12\int_{X_j(t)}^{X_{j+2}(t)}\psi(y)\dd y .
\end{equation}

For brevity, write $V_t:=V_{K_{\alpha(t)}}$. Its distribution is given
by $\PP\{V_t=k\}=q_k(t)$. In the following result both the distribution
of $V_t$ and the centering constant $\mu(t)$ depend on $t$.

\begin{theorem}\label{thm:mean-derivative}
Let $d\ge3$, $-1<t<1$ and let $\varphi:\R\to\R$ be continuously
differentiable. Let $Y_t$ have the distribution \eqref{eq:Y-law}
and let $U$ be uniform on $[-1,1]$ and independent of $Y_t$. Then
\begin{equation}\label{eq:mean-derivative}
 \frac{1}{\mu'(t)}\frac{\mathrm d}{\mathrm dt}
   \E\varphi\bigl(V_t-\mu(t)\bigr)
   =\E\varphi'(Y_t+U)-\E\varphi'\bigl(V_t-\mu(t)\bigr).
\end{equation}
\end{theorem}

The left-hand side is the derivative with respect to the statistical
dimension. Indeed, if $\delta=\mu(t)$, then
$\mathrm dt/\mathrm d\delta=1/\mu'(t)$ by \eqref{eq:mu-prime} and the
inverse function theorem. The first expectation on the right of
\eqref{eq:mean-derivative} accounts for the variation of the
probabilities $q_k(t)$. The second arises from differentiating
the centering term $-\mu(t)$.

\begin{proof}
We suppress $t$ in $q_k$, $c_j$, $X_k$, $\mu$ and $S$. Differentiating
the finite sum $\sum_{k=0}^d q_k\varphi(X_k)$ gives
\begin{equation}\label{eq:centered-sum-diff}
 \frac{\mathrm d}{\mathrm dt}\E\varphi(V_t-\mu)
   =\sum_{k=0}^d q_k'\varphi(X_k)
       -\mu'\sum_{k=0}^d q_k\varphi'(X_k).
\end{equation}
In the first sum use \eqref{eq:sum-by-pairs} with $b_k=\varphi(X_k)$.
The fundamental theorem of calculus then gives
\begin{align*}
 \sum_{k=0}^d q_k'\varphi(X_k)
 &=\frac n2\sum_{j=0}^{d-2}c_j
                \bigl(\varphi(X_j)-\varphi(X_{j+2})\bigr)\\
 &=-n\sum_{j=0}^{d-2}c_j\,\frac12
                     \int_{X_j}^{X_{j+2}}\varphi'(y)\dd y\\
 &=-nS\,\E\varphi'(Y_t+U)=\mu'\,\E\varphi'(Y_t+U).
\end{align*}
The last line uses \eqref{eq:mixture} and \eqref{eq:mu-prime}.
Substitute this expression into \eqref{eq:centered-sum-diff} and
divide by $\mu'\ne0$.
\end{proof}

\noindent\textit{An example in dimension four.}
Consider the Lorentz cone in $\R^4$. Here $n=1$, $t=0$,
$u=v=1/2$ and $\mu(0)=2$. Formula~\eqref{eq:c-definition} gives
\[
 c_0(0)=c_2(0)=\frac{1}{\pi},\qquad
 c_1(0)=\frac12,\qquad S(0)=\frac{\pi+4}{2\pi}.
\]
Thus $Y_0$ takes the values $-1,0,1$ with respective probabilities
\[
 \frac{2}{\pi+4},\qquad \frac{\pi}{\pi+4},\qquad \frac{2}{\pi+4}.
\]
The three intervals in \eqref{eq:mixture} are $[-2,0]$, $[-1,1]$
and $[0,2]$. Each contributes half its selection probability to the
density at every interior point of that interval. For example, a point
in $(0,1)$ belongs to the last two intervals, whereas a point in $(1,2)$
belongs only to the last one. By symmetry, a density of $Y_0+U$ is
\begin{equation}\label{eq:mixture-example}
 w(y)=
 \begin{cases}
  (\pi+2)/(2(\pi+4)), & |y|<1,\\
  1/(\pi+4),          & 1\le |y|<2,\\
  0,                 & |y|\ge2.
 \end{cases}
\end{equation}
The values assigned to $w$ at the five endpoints $-2,-1,0,1,2$ do
not affect the distribution. Figure~\ref{fig:intervals} illustrates
how the overlap of the three intervals produces the two different
heights in \eqref{eq:mixture-example}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.96cm,y=1cm,
  every node/.style={font=\small,inner sep=2pt},
  interval/.style={line width=1.25pt,line cap=round},
  guide/.style={draw=black!35,densely dashed,line width=.35pt}]
  \foreach \x in {-2,-1,0,1,2} {
    \draw[guide] (\x,0)--(\x,4.2);
    \node[below] at (\x,-.03) {$\x$};
  }
  \node[anchor=east] at (-2.12,4.58) {Midpoint};
  \node at (0,4.58) {Selected interval};
  \node[anchor=west] at (2.12,4.58) {Probability};
  \foreach \m/\level/\col/\wt in
      {-1/4.00/curveink/2,0/3.43/ruleink/\pi,1/2.86/curveink/2} {
    \node[anchor=east] at (-2.12,\level) {$\m$};
    \draw[interval,\col] (\m-1,\level)--(\m+1,\level);
    \fill[\col] (\m,\level) circle (1.85pt);
    \node[anchor=west] at (2.12,\level) {$\wt/(\pi+4)$};
  }
  \pgfmathsetmacro{\lowlevel}{5/(pi+4)}
  \pgfmathsetmacro{\highlevel}{5*(pi+2)/(2*(pi+4))}
  \fill[curveink!17] (-2,0) rectangle (2,\lowlevel);
  \fill[ruleink!19] (-1,\lowlevel) rectangle (1,\highlevel);
  \draw[curveink,line width=.95pt] (-2,\lowlevel)--(2,\lowlevel);
  \draw[ruleink,line width=.95pt] (-1,\highlevel)--(1,\highlevel);
  \draw[black!70,line width=.5pt] (-2.15,0)--(2.15,0);
  \node[right] at (2.15,0) {$y$};
  \node[anchor=east] at (-2.12,1.35) {Density};
  \node[anchor=west] at (2.12,\lowlevel) {$\dfrac{1}{\pi+4}$};
  \draw[guide] (1,\highlevel)--(2.07,\highlevel);
  \node[anchor=west] at (2.12,\highlevel) {$\dfrac{\pi+2}{2(\pi+4)}$};
\end{tikzpicture}
\caption{The distribution of $Y_0+U$ for $d=4$. The two outer intervals
together contribute the lower shaded region. The middle interval adds
the upper shaded region over $[-1,1]$.}
\label{fig:intervals}
\end{figure}

\medskip
\noindent\textit{An application to the variance.}
For a simple illustration of Theorem~\ref{thm:mean-derivative} in any
dimension $d\ge3$, take $\varphi(x)=x^2/2$. Then $\varphi'(x)=x$.
Since $\E U=0$ and $\E(V_t-\mu(t))=0$, \eqref{eq:mean-derivative}
reduces to
\begin{equation}\label{eq:variance-derivative}
  \frac{1}{2\mu'(t)}\frac{\mathrm d}{\mathrm dt}\Var(V_t)=\E Y_t .
\end{equation}
For a general absolute central moment of order $p>2$, the derivative
of $|x|^p$ is nonlinear. The second expectation on the right of
\eqref{eq:mean-derivative} can then be nonzero. We next show how to
combine it with the first expectation.

\subsection{A formula for the derivative of the absolute central moment}
\label{subsec:moment-derivative}

Let $p>2$ and put $a=p-2$. Define
\begin{equation}\label{eq:f-g-F}
 f(x)=|x|^a,\qquad
 g(x)=\frac{x|x|^a}{a+1},\qquad
 F(x)=\frac{|x|^{a+2}}{(a+1)(a+2)} .
\end{equation}
The denominators are chosen so that $F'=g$ and $g'=f$ everywhere,
including at zero. Write
\begin{equation}\label{eq:G-definition}
 G(t):=\E g(V_t-\mu(t))=\sum_{k=0}^d q_k(t)g(X_k(t)).
\end{equation}
Since $\E F(V_t-\mu)=\Mom(t)/(p(p-1))$, applying
Theorem~\ref{thm:mean-derivative} to $F$ and using $\mu'=-nS$ gives
\begin{equation}\label{eq:moment-first-form}
 -\frac{\Mom'(t)}{np(p-1)}
    = S(t)\bigl(\E g(Y_t+U)-G(t)\bigr).
\end{equation}

Our aim is to express the difference in \eqref{eq:moment-first-form}
in terms of averages of $f$. For $x\in\R$ put
\begin{align}
 A(x)&:=\E f(x+U)=\frac12\int_{-1}^1 f(x+z)\dd z,
   \label{eq:A-definition}\\
 B(x)&:=\E[U f(x+U)]=\frac12\int_{-1}^1 z f(x+z)\dd z .
   \label{eq:B-definition}
\end{align}
We sum them over the midpoints $x_j$ in \eqref{eq:midpoints} with
weights $c_j$. In view of \eqref{eq:Y-law}, these sums are
\begin{align}
 H(t)&:=\sum_{j=0}^{d-2}c_j A(x_j)=S\,\E A(Y_t)=S\,\E f(Y_t+U),
   \label{eq:H-definition}\\
 J(t)&:=\sum_{j=0}^{d-2}c_j B(x_j)=S\,\E B(Y_t)=S\,\E[U f(Y_t+U)].
   \label{eq:J-definition}
\end{align}
The two discrepancies in \eqref{eq:rho-ends} give rise to the term
\begin{equation}\label{eq:R-definition}
 R(t):=\rho_0\bigl(g(X_0)-G(t)\bigr)
             +\rho_d\bigl(g(X_d)-G(t)\bigr).
\end{equation}

\begin{theorem}\label{thm:moment-derivative}
Let $d\ge3$, $p>2$ and $-1<t<1$. With $n=(d-2)/2$ and $H,J,R$
defined by \eqref{eq:H-definition}--\eqref{eq:R-definition}, we have
\begin{equation}\label{eq:derivative}
 \boxed{\displaystyle
 \mathcal D(t):=-\frac{\Mom'(t)}{np(p-1)}=tH(t)-J(t)+R(t).}
\end{equation}
\end{theorem}

\begin{proof}
We first compare the average of $g$ on $[x-1,x+1]$ with a weighted
average of its values at the endpoints. Integrating by parts and
using $g'=f$, we obtain
\begin{align*}
 tA(x)-B(x)
   &=\frac12\int_{-1}^1(t-z)g'(x+z)\dd z\\
   &=\frac12\bigl[(t-z)g(x+z)\bigr]_{z=-1}^{z=1}
                       +\frac12\int_{-1}^1g(x+z)\dd z\\
   &=-v g(x-1)-u g(x+1)+\E g(x+U).
\end{align*}
Here the weights $v=(1+t)/2$ and $u=(1-t)/2$ are exactly those in
\eqref{eq:q-combination}.

Taking $x=x_j$ gives $x-1=X_j$ and $x+1=X_{j+2}$. Multiplying by
$c_j$ and summing over $j$, we get
\begin{align}
 S\,\E g(Y_t+U)
 &=tH-J+\sum_{j=0}^{d-2}c_j\bigl(vg(X_j)+ug(X_{j+2})\bigr)\notag\\
 &=tH-J+\sum_{k=0}^d(vc_k+uc_{k-2})g(X_k).
 \label{eq:collected-endpoints}
\end{align}
For every $1\le k\le d-1$, the coefficient of $g(X_k)$ is $q_k$
by \eqref{eq:q-combination}. At $k=0$ it is $q_0+\rho_0$, and at
$k=d$ it is $q_d+\rho_d$. Thus
\[
 S\,\E g(Y_t+U)=tH-J+G+\rho_0 g(X_0)+\rho_d g(X_d).
\]
To obtain the right-hand side of \eqref{eq:moment-first-form}, we
subtract $SG$ from both sides. Since $S=1+\rho_0+\rho_d$ by
\eqref{eq:S-corrections}, the terms left over after $tH-J$ are
\[
 (1-S)G+\rho_0g(X_0)+\rho_dg(X_d)
  =\rho_0\bigl(g(X_0)-G\bigr)+\rho_d\bigl(g(X_d)-G\bigr)=R.
\]
This proves \eqref{eq:derivative}.
\end{proof}

\noindent\textit{Two derivatives used below.}
We need the derivative of $B$ with respect to its real argument $x$
and the derivative of $G$ with respect to $t$. To differentiate $B$,
first substitute $y=x+z$ in \eqref{eq:B-definition}. This gives
\[
 B(x)=\frac12\int_{x-1}^{x+1}(y-x)f(y)\dd y .
\]
The two moving endpoints contribute $f(x+1)/2$ and $f(x-1)/2$.
Differentiation of the factor $y-x$ contributes $-A(x)$. Hence
\begin{equation}\label{eq:B-prime}
 B'(x)=\frac{f(x+1)+f(x-1)}2-A(x).
\end{equation}
This argument uses only continuity of $f$. In particular, it applies
when $2<p<3$, even if the interval of integration contains zero.

For $G$, apply Theorem~\ref{thm:mean-derivative} to $g$.
Since $g'=f$ and $S\,\E f(Y_t+U)=H$, we obtain
\begin{equation}\label{eq:G-prime}
 G'(t)=\mu'(t)\bigl(\E f(Y_t+U)-\E f(V_t-\mu)\bigr)
      =n\left(S\sum_{k=0}^d q_k f(X_k)-H\right).
\end{equation}

\medskip
\noindent\textit{Reflection about the Lorentz angle.}
By \eqref{eq:reflect-probabilities} and \eqref{eq:midpoints},
$x_j(-t)=-x_{d-2-j}(t)$. It follows from \eqref{eq:c-reflection}
and \eqref{eq:Y-law} that $Y_{-t}\law -Y_t$.
The function $A$ is even and $B$ is odd, as is
seen by replacing $z$ by $-z$ in their integrals. Also $g$ is odd,
so $G(-t)=-G(t)$. Using $\rho_d(t)=\rho_0(-t)$ in
\eqref{eq:R-definition}, we conclude that
\begin{equation}\label{eq:reflection-HJR}
 H(-t)=H(t),\qquad J(-t)=-J(t),\qquad R(-t)=-R(t).
\end{equation}
In particular $J(0)=R(0)=0$. Thus at the Lorentz cone all three
terms on the right of \eqref{eq:derivative} vanish separately.
Since $H$ is continuous at zero, the derivative of $tH(t)$ there
is $H(0)$. The functions $J$ and $R$ are differentiable by
\eqref{eq:B-prime} and \eqref{eq:G-prime}. Consequently,
\begin{equation}\label{eq:derivative-at-zero}
 -\frac{\Mom''(0)}{np(p-1)}=H(0)-J'(0)+R'(0).
\end{equation}
In Section~\ref{sec:curvature} we compare the three terms
on the right of \eqref{eq:derivative-at-zero} when $2<p<3$.


\section{The second derivative at the Lorentz cone for
\texorpdfstring{$2<p<3$}{2 < p < 3}}\label{sec:curvature}

We prove both limits in Theorem~\ref{thm:curvature} with a bound on
the remainder. In both cases the leading term is determined by a
sum of values of $B'$ from \eqref{eq:B-prime}. We will see why
summing over the half-integers gives the error of the midpoint rule
and summing over the integers gives the error of the trapezoidal rule.

\begin{theorem}\label{thm:curvature-remainder}
Let $d\ge3$, $2<p<3$, $n=(d-2)/2$ and $a=p-2$. With $E_a$ and $T_a$
defined by \eqref{eq:midpoint} and \eqref{eq:trapezoid}, respectively,
we have
\begin{equation}\label{eq:curvature-remainder}
 \boxed{\displaystyle
 \Mom''(0)=\frac{p(p-1)}{\sqrt{2\pi}}\,n^{3/2}
 \begin{cases}
  E_a, & d\text{ odd},\\
  T_a, & d\text{ even}
 \end{cases}
 \; +O(n^{p/2}).}
\end{equation}
The absolute value of the remainder is at most $C n^{p/2}$ for an
absolute constant $C$.
\end{theorem}

Throughout this section, $C$ denotes a positive absolute constant
whose value may change from one occurrence to the next. All constants
in the $O$-estimates are independent of $d$ and $p$.

\subsection{A formula for the second derivative at the Lorentz cone}
\label{subsec:second-at-zero}
Recall that $\Mom(t)=M_p(K_{\alpha(t)})$ with $t=\cos(2\alpha)$.
At the Lorentz cone, $t=0$ and $\mu(0)=d/2=n+1$. We abbreviate
\begin{equation}\label{eq:at-zero-notation}
 c_j=c_j(0),\qquad S=S(0),\qquad x_j=x_j(0)=j-n,\qquad 0\le j\le 2n.
\end{equation}
Since $n$ is a half-integer for odd $d$ and an integer for even $d$,
the points $x_j$ are precisely the elements of $[-n,n]$ in the set
\begin{equation}\label{eq:parity-grid}
 \mathcal L_d:=
 \begin{cases}
 \Z+\tfrac12,&d\text{ odd},\\
 \Z,&d\text{ even}.
 \end{cases}
\end{equation}
In the proof, a sum over $j$ without indicated limits runs from $0$
to $2n=d-2$.

By \eqref{eq:derivative-at-zero},
\[
 \frac{\Mom''(0)}{np(p-1)}=J'(0)-H(0)-R'(0).
\]
There are two contributions to the derivative of
$J(t)=\sum_j c_j(t) B(x_j(t))$. By \eqref{eq:c-center},
$c_j'(0)=-x_jc_j$. By \eqref{eq:mu-prime} and \eqref{eq:midpoints},
all the midpoints move at the same speed $x_j'(0)=nS$. Hence
\[
 J'(0)=-\sum_j c_j x_j B(x_j)+nS\sum_j c_j B'(x_j).
\]
Here $B'$ denotes differentiation with respect to the argument of
$B$. Using \eqref{eq:H-definition} for $H(0)$ gives
\begin{equation}\label{eq:second-exact}
 \frac{\Mom''(0)}{np(p-1)}
 = nS\sum_j c_j B'(x_j)
  -\sum_j c_j\bigl(A(x_j)+x_jB(x_j)\bigr)-R'(0).
\end{equation}

The first sum, including its factor $nS$, will give a term of order
$\sqrt n$ for each fixed $p$. To see why this scale arises, fix a
parity of $d$ and a point $x\in\mathcal L_d$. As $d$ increases,
the index $j=n+x$ changes, but $x_j=x$ stays fixed. The coefficient
$c_{n+x}$ is of order $1/\sqrt n$, and the factor $n$ comes from
differentiating the midpoint. We will
show that the series of $|B'(x)|$ over $\mathcal L_d$ converges, so
we can control the contribution of the more distant points.

We first show that the second sum in \eqref{eq:second-exact} is
$O(n^{a/2})$ and that $R'(0)$ is exponentially small. Since
$0<a<1$, both are of smaller order than $\sqrt n$.

\subsection{The terms of smaller order}\label{subsec:smaller-terms}
We use the values of the endpoint coefficients recorded in
\eqref{eq:c-center} and \eqref{eq:rho-center}. Put
$\rho=\rho_0(0)=\rho_d(0)$. By Stirling's formula and
\eqref{eq:S-corrections},
\begin{equation}\label{eq:small-ends}
 c_0=\frac{\Gamma(n)}{2^n\sqrt\pi\,\Gamma(n+1/2)}
      =O(2^{-n}n^{-1/2}),\qquad
 0<2\rho<c_0,\qquad S=1+2\rho .
\end{equation}

\medskip
\noindent\textit{The second moment of the midpoints.}
We claim that
\begin{equation}\label{eq:second-midpoints}
 \sum_j c_j x_j^2=(n-1)S+(n+1)c_0.
\end{equation}
To see this, differentiate \eqref{eq:c-prime} at zero. Since
$s(0)=1$, $s'(0)=0$ and $c_j'(0)=(n-j)c_j$, we get
\[
 c_j''(0)=(n-j)c_j'(0)-(n-1)c_j
         =\bigl(x_j^2-(n-1)\bigr)c_j .
\]
On the other hand, differentiating $sS'=vc_0(t)-uc_{2n}(t)$
in \eqref{eq:rho-prime} gives
\[
 S''(0)=\tfrac12(c_0+c_{2n})+\tfrac12(c_0'(0)-c_{2n}'(0))
       =(n+1)c_0 .
\]
Summing the formula for $c_j''(0)$ proves \eqref{eq:second-midpoints}.
In particular, $\sum_j c_jx_j^2=O(n)$.

\medskip
\noindent\textit{The sum containing $A$ and $B$.}
We have $A(x)\le (|x|+1)^a\le 1+|x|^a$ and $|B(x)|\le A(x)$
by \eqref{eq:A-definition} and \eqref{eq:B-definition}. For $|x|\ge2$
we improve the latter bound by using $\int_{-1}^1 z\dd z=0$ to write
\[
 B(x)=\frac12\int_{-1}^1 z\bigl(f(x+z)-f(x)\bigr)\dd z .
\]
For $-1\le z\le1$ we have $|x+z|\ge |x|/2$, so
$|f'(x+z)|=a|x+z|^{a-1}\le 2|x|^{a-1}$.
The mean value theorem gives
\[
 |B(x)|\le \frac12\int_{-1}^1 z^2\cdot 2|x|^{a-1}\dd z
         =\frac23 |x|^{a-1}.
\]
For $|x|<2$ the bound $|B(x)|\le A(x)$ suffices. Thus
$A(x)+|xB(x)|\le C(1+|x|^a)$ for all $x$. Applying Jensen's
inequality to $y^{a/2}$ with weights $c_j/S$ and values $x_j^2$ yields
\begin{equation}\label{eq:small-sum}
 \sum_j c_j\bigl(A(x_j)+|x_jB(x_j)|\bigr)
 \le C S\left(1+\left(\frac1S\sum_j c_jx_j^2\right)^{a/2}\right)
 =O(n^{a/2}).
\end{equation}

\medskip
\noindent\textit{The endpoint corrections.}
Put $m=n+1$, so $X_0(0)=-m$ and $X_d(0)=m$. Differentiate
\eqref{eq:R-definition} using \eqref{eq:rho-center}, $g'=f$ and
$X_k'(0)=nS$. The two terms containing $G(0)$ cancel because
$\rho_0'(0)=-\rho_d'(0)$. Since $g$ is odd and $f$ is even, we obtain
\begin{equation}\label{eq:R-prime-zero}
 R'(0)=-c_0 g(m)+2\rho\bigl(nS f(m)-G'(0)\bigr).
\end{equation}
Both $S\sum_k q_k(0)f(X_k(0))$ and $H(0)$ lie in $[0,Sm^a]$,
since all intervals $[x_j-1,x_j+1]$ lie in $[-m,m]$. Thus
$|G'(0)|\le nSm^a$ by \eqref{eq:G-prime}. By \eqref{eq:small-ends},
$|R'(0)|\le C c_0 m^{a+1}=O(n^{3/2}2^{-n})$.

Also $|B'(x_j)|\le m^a$ by \eqref{eq:B-prime}. Replacing $S$ by $1$
in the factor $nS$ in \eqref{eq:second-exact} therefore changes the
first term by at most $n(S-1)Sm^a=O(n^{3/2}2^{-n})$.
Together with \eqref{eq:small-sum}
this gives
\begin{equation}\label{eq:second-reduced}
 \frac{\Mom''(0)}{np(p-1)}
   = n\sum_j c_j B'(j-n)+O(n^{a/2}).
\end{equation}

\subsection{The coefficients at the Lorentz cone}
\label{subsec:coefficients-zero}

To study the sum in \eqref{eq:second-reduced}, we index the
coefficients by the centered values $x=j-n$. For $x\in\mathcal L_d$ put
\begin{equation}\label{eq:weight-zero}
 w_n(x):=
 \begin{cases}
 c_{n+x},& |x|\le n,\\
 0,& |x|>n.
 \end{cases}
\end{equation}
This convention allows us to sum over the same set of points as
$d$ increases through dimensions of a given parity.
Setting $u=v=1/2$ in \eqref{eq:c-definition} gives
\begin{equation}\label{eq:weight-gamma}
 w_n(x)=
 \frac{\Gamma(n)}
 {2^n\Gamma((n+1+x)/2)\Gamma((n+1-x)/2)},\qquad |x|\le n.
\end{equation}
As $d$ increases through dimensions of a given parity, the leading
term of $w_n(x)$ at each fixed $x\in\mathcal L_d$ is $1/\sqrt{2\pi n}$.
We need to bound the error when we use this approximation at
all points of $\mathcal L_d$ in \eqref{eq:second-reduced}.

\begin{lemma}\label{lem:central-weights}
For every $d\ge3$ and every $x\in\mathcal L_d$,
\begin{equation}\label{eq:weight-error}
 \left|\sqrt n\,w_n(x)-\frac1{\sqrt{2\pi}}\right|
   \le C\min\left\{1,\frac{1+x^2}{n}\right\}.
\end{equation}
\end{lemma}

\begin{proof}
Since $w_n$ is even, we may suppose that $x\ge0$. If $x>n$, then
$w_n(x)=0$ and the minimum in \eqref{eq:weight-error} is $1$.
Suppose that $0\le x\le n$. Write
\[
 x=b+2k,\qquad 0\le b<2,\qquad k\in\{0,1,\ldots\}.
\]
Thus $b$ is $0$ or $1$ in even dimensions and $1/2$ or $3/2$ in odd
dimensions. We first estimate $w_n(b)$ and then pass from $b$ to $x$
in steps of two.

For any of these four values of $b$, Stirling's formula with
$z=n/2$ gives
\[
 \Gamma\bigl(z+(1\pm b)/2\bigr)
   =\sqrt{2\pi}\,z^{z\pm b/2}e^{-z}\bigl(1+O(n^{-1})\bigr).
\]
The two powers of $z$ in the denominator of \eqref{eq:weight-gamma}
therefore multiply to $z^n$. Applying Stirling's formula also to
$\Gamma(n)$, we obtain
\begin{equation}\label{eq:weight-start}
 w_n(b)=\frac{\sqrt{2\pi}\,n^{n-1/2}e^{-n}}
                   {2^n\,2\pi(n/2)^n e^{-n}}\bigl(1+O(n^{-1})\bigr)
       =\frac{1+O(n^{-1})}{\sqrt{2\pi n}} .
\end{equation}
The constant can be chosen the same for all four starting values.
Increasing it if necessary covers the finitely many smaller values
of $n$ for which $b\le n$.

For $y=b,b+2,\ldots,x-2$, the recurrence for the gamma function gives
\begin{equation}\label{eq:weight-step}
 \frac{w_n(y+2)}{w_n(y)}=\frac{n-y-1}{n+y+1}.
\end{equation}
Thus the coefficients decrease along these steps, and
\[
 0\le w_n(y)-w_n(y+2)
 =\frac{2(y+1)}{n+y+1}w_n(y)
 \le\frac{(y+2)^2-y^2}{2n}w_n(b).
\]
The differences of squares telescope. Since $w_n(x)\ge0$, we obtain
\[
 0\le w_n(b)-w_n(x)\le w_n(b)\min\left\{1,\frac{x^2-b^2}{2n}\right\}.
\]
By \eqref{eq:weight-start}, $\sqrt n\,w_n(b)$ is bounded and differs
from $1/\sqrt{2\pi}$ by at most $C/n$. Thus the left-hand side of
\eqref{eq:weight-error} is bounded both by a constant and by
$C(1+x^2)/n$, as claimed.
\end{proof}

\noindent\textit{The decay of $B'(x)$.}
By \eqref{eq:B-prime},
\begin{equation}\label{eq:B-prime-integral}
 B'(x)=\frac{f(x-1)+f(x+1)}2-\frac12\int_{-1}^1 f(x+z)\dd z,
 \qquad f(y)=|y|^a .
\end{equation}
For $|x|<2$ both averages are between $0$ and $3^a$, hence
$|B'(x)|\le3$. If $|x|\ge2$, the interval $[x-1,x+1]$ avoids
zero, and we can integrate by parts twice to get
\begin{align*}
 \frac14\int_{-1}^1 (1-z^2)f''(x+z)\dd z
 &=\frac12\int_{-1}^1 z f'(x+z)\dd z\\
 &=\frac{f(x-1)+f(x+1)}2-\frac12\int_{-1}^1 f(x+z)\dd z
 =B'(x).
\end{align*}
Since $|f''(y)|=a(1-a)|y|^{a-2}$ for $y\ne0$ and
$|x+z|\ge |x|/2$ in the integral, it follows that
\begin{equation}\label{eq:B-prime-tail}
 |B'(x)|\le \frac43 a(1-a)|x|^{a-2},\qquad |x|\ge2.
\end{equation}
In particular, the sum of $B'(x)$ over either set in
\eqref{eq:parity-grid} converges absolutely because $a-2<-1$.

\medskip
\noindent\textit{The error in replacing the coefficients.}
We claim that
\begin{equation}\label{eq:weight-total-error}
 \sum_{x\in\mathcal L_d}
  \left|\sqrt n\,w_n(x)-\frac1{\sqrt{2\pi}}\right|\,|B'(x)|
       \le C n^{(a-1)/2}.
\end{equation}
Let $L=\sqrt n$ and suppose first that $L\ge2$.
There are at most four points with $|x|<2$, and their total
contribution is $O(n^{-1})$ by \eqref{eq:weight-error}.
For $2\le |x|\le L$ we use the bound $C(1+x^2)/n$ in
\eqref{eq:weight-error}. By \eqref{eq:B-prime-tail}, the contribution
from these points is at most
\[
 \frac Cn\sum_{\substack{x\in\mathcal L_d\\2\le |x|\le L}} |x|^a
 \le \frac Cn L^{a+1}=C L^{a-1}.
\]
For $|x|>L$ we use the constant bound in \eqref{eq:weight-error}.
By symmetry and \eqref{eq:B-prime-tail}, the remaining contribution
is at most
\[
 C a(1-a)\sum_{\substack{x\in\mathcal L_d\\x>L}}x^{a-2}
 \le C a(1-a)\int_{L-1}^\infty y^{a-2}\dd y
 = C a(L-1)^{a-1}\le C L^{a-1}.
\]
For the integral comparison, use $x^{a-2}\le\int_{x-1}^x y^{a-2}\dd y$
at each point $x>L$. The intervals have disjoint interiors.
The factor $1-a$ in \eqref{eq:B-prime-tail} cancels the denominator
$1-a$ from the integral. This is why the bound remains uniform as
$p$ approaches $3$. If $L<2$, the same argument with the split at
$2$ bounds the entire sum by an absolute constant, which suffices
since $L^{a-1}\ge1/2$.

Finally, $n\sum_j c_j B'(j-n)=\sqrt n\sum_{x\in\mathcal L_d}
\sqrt n\,w_n(x)B'(x)$. Replacing $\sqrt n\,w_n(x)$ by
$1/\sqrt{2\pi}$ thus produces an error of order at most
$\sqrt n\,n^{(a-1)/2}=n^{a/2}$. By \eqref{eq:second-reduced},
\begin{equation}\label{eq:curvature-lattice}
 \Mom''(0)=\frac{p(p-1)}{\sqrt{2\pi}}\,n^{3/2}
           \sum_{x\in\mathcal L_d}B'(x)+O(n^{p/2}),
\end{equation}
where we used $1+a/2=p/2$ and $p(p-1)\le6$.

\subsection{Two sums of integration errors}\label{subsec:two-errors}
The two terms on the right of \eqref{eq:B-prime-integral} each grow
like $|x|^a$ as $|x|\to\infty$. To identify the sum of their
difference, we first sum over a finite set and keep track of the
terms at its ends.

\begin{lemma}\label{lem:two-errors}
Let $0<a<1$ and let $B$ be given by \eqref{eq:B-definition} with
$f(x)=|x|^a$. Then
\begin{equation}\label{eq:two-errors}
 \sum_{x\in\Z+1/2}B'(x)=E_a,\qquad
 \sum_{x\in\Z}B'(x)=T_a ,
\end{equation}
where $E_a$ and $T_a$ are defined in \eqref{eq:midpoint} and
\eqref{eq:trapezoid}. Both sums converge absolutely.
\end{lemma}

\begin{proof}
Absolute convergence follows from \eqref{eq:B-prime-tail}. Let
$2r$ be a positive integer and set $I_r=\{-r,-r+1,\ldots,r\}$.
In \eqref{eq:B-prime-integral}, put $y=x+z$ and split the resulting
integral at $y=x$. This gives
\[
 B'(x)=\frac12\left(f(x-1)-\int_{x-1}^x f(y)\dd y\right)
       +\frac12\left(f(x+1)-\int_x^{x+1}f(y)\dd y\right).
\]
The two expressions in parentheses have the same sum over $I_r$.
Indeed, replacing $x$ by $-x$ interchanges them since $f$ is even.
The intervals $[x,x+1]$ for $x\in I_r$ cover $[-r,r+1]$ without
overlapping interiors. Thus
\begin{align}
 \sum_{x\in I_r}B'(x)
 &=\sum_{x\in I_r} f(x+1)-\int_{-r}^{r+1}f(y)\dd y\notag\\
 &=\underbrace{\sum_{x\in I_r}f(x)-f(r)-\int_{-r}^r f(y)\dd y}_{Q_r}
    +\underbrace{f(r+1)-\int_r^{r+1} f(y)\dd y}_{e_r}.
 \label{eq:finite-sum}
\end{align}
Compared with $\sum_{x\in I_r} f(x)$, the sum
$\sum_{x\in I_r} f(x+1)$ omits $f(-r)=f(r)$ and adds $f(r+1)$.

The quantity $Q_r$ is the error of the trapezoidal rule with step
size one on $[-r,r]$. Indeed, subtracting $f(r)$ from the sum
assigns weight $1/2$ to each of the two equal endpoint values.
The remaining term $e_r$ satisfies
\begin{equation}\label{eq:outer-error}
 0\le e_r\le f(r+1)-f(r)\le a r^{a-1}.
\end{equation}
Here we used that $f$ is increasing on $[0,\infty)$ and its derivative
is decreasing on $(0,\infty)$. In particular, $e_r\to0$ as
$r\to\infty$ for every fixed $0<a<1$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.70cm,y=1cm,
 every node/.style={font=\small,inner sep=2pt},
 guide/.style={black!38,densely dashed,line width=.35pt}]
  \fill[ruleink!19] (-3,-.17) rectangle (-2.5,.17);
  \fill[ruleink!19] (2.5,-.17) rectangle (3,.17);
  \foreach \k in {-3,-2,...,3} {
    \draw[guide] (\k,.05)--(\k,1.04);
    \node[above] at (\k,1.18) {$\k$};
    \draw[black!65] (\k,-.10)--(\k,.10);
  }
  \node[anchor=east] at (-3.17,1.10) {Even $d$};
  \node[anchor=east] at (-3.17,0) {Odd $d$};
  \draw[black!65,line width=.55pt] (-3,1.10)--(3,1.10);
  \draw[black!65,line width=.55pt] (-3,0)--(3,0);
  \foreach \k in {-2,-1,...,2}
    \fill[curveink] (\k,1.10) circle (2.55pt);
  \foreach \k in {-3,3} {
    \fill[white] (\k,1.10) circle (2.55pt);
    \fill[curveink] (\k,1.10) ++(0,2.55pt) arc (90:270:2.55pt)--cycle;
    \draw[curveink,line width=.6pt] (\k,1.10) circle (2.55pt);
  }
  \foreach \k/\lab in {-2.5/{-\frac52},-1.5/{-\frac32},-.5/{-\frac12},
                        .5/{\frac12},1.5/{\frac32},2.5/{\frac52}} {
    \fill[ruleink] (\k,0) circle (2.55pt);
    \node[below] at (\k,-.10) {$\lab$};
  }
\end{tikzpicture}
\caption{The two rules on $[-3,3]$. A filled circle has weight one
and a half-filled circle has weight $1/2$. For the midpoint rule
the first and last points are $-5/2$ and $5/2$. The shaded intervals
show the two halves added to $[-5/2,5/2]$ to obtain $[-3,3]$.}
\label{fig:two-grids}
\end{figure}

Let $N$ be a positive integer. Figure~\ref{fig:two-grids} illustrates
the following two choices of $r$ for $N=3$.

\medskip
\noindent\textit{Even dimensions.}
Take $r=N$. The points of $I_N$ are the integers from $-N$ to $N$.
By evenness,
\[
 Q_N=2\sum_{k=0}^{N-1}
 \left(\frac{k^a+(k+1)^a}{2}-\int_k^{k+1}y^a\dd y\right).
\]
This is the sum of the first $N$ terms in \eqref{eq:trapezoid}.
Thus \eqref{eq:finite-sum} and \eqref{eq:outer-error} give
\[
  \sum_{x\in\Z} B'(x)=\lim_{N\to\infty}(Q_N+e_N)=T_a.
\]

\medskip
\noindent\textit{Odd dimensions.}
Take $r=N-1/2$. The points of $I_r$ are precisely the midpoints of
the unit intervals with integer endpoints in $[-N,N]$. The error
of the midpoint rule on these intervals is
\[
 P_N:=\sum_{x\in I_r}f(x)-\int_{-N}^N f(y)\dd y
     =2\sum_{k=0}^{N-1}
       \left(\left(k+\tfrac12\right)^a-\int_k^{k+1}y^a\dd y\right).
\]
To pass from $Q_r$ to $P_N$, we increase the weights at $-r$ and
$r$ from $1/2$ to $1$, and extend the integral by half a unit at
each end. Hence
\begin{equation}\label{eq:half-intervals}
 0\le Q_r-P_N
   =2\int_r^{r+1/2}\bigl(f(y)-f(r)\bigr)\dd y
   \le f(r+1)-f(r)\le a r^{a-1}.
\end{equation}
Thus $Q_r-P_N\to0$. Since $P_N\to E_a$ by \eqref{eq:midpoint},
\eqref{eq:finite-sum} and \eqref{eq:outer-error} give
\[
 \sum_{x\in\Z+1/2} B'(x)
  =\lim_{N\to\infty}\bigl(P_N+(Q_r-P_N)+e_r\bigr)=E_a. \qedhere
\]
\end{proof}

\subsection{Proof of Theorems~\ref{thm:curvature-remainder} and~\ref{thm:curvature}}
\label{subsec:curvature-conclusion}
Substituting \eqref{eq:two-errors} into \eqref{eq:curvature-lattice}
proves Theorem~\ref{thm:curvature-remainder}. Dividing
\eqref{eq:curvature-remainder} by $n^{3/2}$ leaves an error bounded by
$C n^{-(3-p)/2}$, which tends to zero for each fixed $2<p<3$.
Using $T_a=-E_a/(1-2^{-a})$ from \eqref{eq:error-relation} gives
both limits in Theorem~\ref{thm:curvature}.

By strict concavity of $y^a$ on $[0,\infty)$, the midpoint rule
overestimates the integral on every unit interval in
\eqref{eq:midpoint}, and the trapezoidal rule underestimates it
in \eqref{eq:trapezoid}. Thus $E_a>0$ and $T_a<0$. By
\eqref{eq:at-zero}, for each fixed $2<p<3$ the function
$\alpha\mapsto M_p(K_\alpha)$ has a strict local minimum at
$\pi/4$ in all sufficiently large odd dimensions and a strict local
maximum there in all sufficiently large even dimensions.
The odd dimensions therefore supply the counterexamples required
in Theorem~\ref{thm:classification} for $2<p<3$.

\medskip
\noindent\textit{Why is the exponent $p=3$ special?}
First, at $p=3$ the powers $n^{p/2}$ and $n^{3/2}$ in
\eqref{eq:curvature-remainder} coincide. Second, the boundary terms
in the proof of Lemma~\ref{lem:two-errors} cease to vanish.
Indeed, when $a=1$, the function $f(y)=|y|$ is linear on the
positive half-line. By \eqref{eq:finite-sum} and \eqref{eq:half-intervals},
\[
 e_r=r+1-\int_r^{r+1}y\dd y=\frac12,\qquad
 Q_r-P_N=2\int_r^{r+1/2}(y-r)\dd y=\frac14
 \quad(r=N-1/2).
\]
Both rules integrate $y$ exactly on every $[k,k+1]$ with $k\ge0$,
so $Q_N=P_N=0$. Consequently the sums of $B'(x)$ over the integers
and half-integers are now $1/2$ and $3/4$, respectively.
This explains why the argument for $2<p<3$ does not determine the
sign of $\Mom''(0)$ at $p=3$. The negative sign in
\eqref{eq:curvature-positive-range} will follow from the estimate
for the first derivative in Theorem~\ref{thm:monotonicity}.


\section{Estimates for the coefficients and integrals\texorpdfstring{\\}{ }in the formula for the first derivative}\label{sec:estimates}

We turn to the proof of Theorem~\ref{thm:monotonicity}. The planar
case was settled in Subsection~\ref{subsec:plane-monotonicity}.
For $d\ge3$ our aim is to prove \eqref{eq:derivative-bound}, that is,
\[
 -\Mom'(t)\ge c\,d\,t\bigl(1+d(1-t^2)\bigr)^{(p-2)/2}
 \qquad(3\le p\le5,\ 0\le t<1).
\]
We return to the notation of Section~\ref{sec:differentiation}.
In particular, $c_j$, $x_j$ and $S$ again depend on $t$.
Recall that
\[
 n=\frac{d-2}{2},\qquad u=\frac{1-t}{2},\qquad
 v=\frac{1+t}{2},\qquad s=1-t^2=4uv,\qquad a=p-2.
\]
We put $\sigma=\sqrt{ns}$. The formula for $\E Y_t^2$ in
Subsection~\ref{subsec:midpoint-moments} will explain the role of
this quantity.

By Theorem~\ref{thm:moment-derivative},
\[
 \mathcal D(t)=-\frac{\Mom'(t)}{np(p-1)}=tH(t)-J(t)+R(t).
\]
Recall that $U$ is uniformly distributed on $[-1,1]$ and is
independent of $Y_t$. By \eqref{eq:H-definition} and \eqref{eq:J-definition},
\[
 H=S\,\E|Y_t+U|^a,\qquad J=S\,\E\bigl[U|Y_t+U|^a\bigr].
\]
Thus $H>0$. The factor $U$ in the second expectation gives the
immediate bound $|J|\le H$. For $0<t<1$ this bound alone does
not even determine the sign of $tH-J$. We first give a lower bound
for $H$ and a sharper estimate for $|J|/H$ when $\sigma$ is large.
Both estimates hold for every $p\ge3$.

\begin{proposition}\label{prop:HJ-estimates}
Let $d\ge3$, $0\le t<1$, $p\ge3$ and $a=p-2$. For the functions
defined in \eqref{eq:H-definition} and \eqref{eq:J-definition},
we have
\begin{align}
 H(t)&\ge\frac{S(t)}{a+1}
              \left(\frac{1+\sigma^2}{6}\right)^{a/2},
              \label{eq:H-all}\\
 \frac{|J(t)|}{H(t)}
 &\le \frac a3\left(\frac{S(t)}{H(t)}\right)^{1/a}.
              \label{eq:J-all}
\end{align}
If $\sigma^2\ge20$, then
\begin{align}
 H(t)&\ge\frac{S(t)}{a+1}\left(\sqrt{2\pi/5}\,\sigma\right)^a,\label{eq:H-wide}\\
 \frac{|J(t)|}{H(t)}
 &\le \frac{a(a+1)^{1/a}}{3\sqrt{2\pi/5}\,\sigma}.\label{eq:J-wide}
\end{align}
\end{proposition}

\noindent\textit{How the estimates will be used.}
Since $S\ge1$, \eqref{eq:H-all} gives $H\ge \kappa_1(1+ns)^{a/2}$
with $\kappa_1=1/(4\cdot6^{3/2})$ for $1\le a\le3$.
It therefore suffices to prove that, with $\kappa_2=1/20$,
\begin{equation}\label{eq:relative-goal}
 \mathcal D(t)\ge \kappa_2\,tH(t)
 \qquad(d\ge3,\ 3\le p\le5,\ 0\le t<1).
\end{equation}
Indeed, $np(p-1)\ge6n\ge d$ and $1+ds=1+2ns+2s\le3(1+ns)$,
so \eqref{eq:relative-goal} gives \eqref{eq:derivative-bound} with
coefficient $\kappa_1\kappa_2/3^{3/2}=1/(80\cdot18^{3/2})>1/6400$.

For $\sigma^2\ge20$ and $t>0$, \eqref{eq:J-wide} bounds $|J|/(tH)$
by $a(a+1)^{1/a}/(3\sqrt{2\pi/5}\,t\sigma)$. This is useful when $t\sigma$ is
large. The factor $1/(t\sigma)$ gives no uniform control near $t=0$.
To take advantage of $J(0)=0$ in \eqref{eq:reflection-HJR}, we also
derive a differential inequality in Subsection~\ref{subsec:sJ}.
The proof of Proposition~\ref{prop:HJ-estimates} is completed in
Subsection~\ref{subsec:density-moments}.

\subsection{The endpoint corrections and the statistical dimension}
\label{subsec:endpoint-estimates}

The two corrections $\rho_0$ and $\rho_d$ in \eqref{eq:rho-ends}
measure the discrepancies in \eqref{eq:q-combination} at indices
$0$ and $d$. We will bound them separately and then use their sum
to compare $\mu(t)$ with an affine function. Put
\begin{equation}\label{eq:m-eta}
 m(t):=1+n(1-t),\qquad \eta(t):=m(t)-\mu(t).
\end{equation}
The choice of $m$ is suggested by $\mu(0)=n+1$ and
$\mu'=-n(1+\rho_0+\rho_d)$ from \eqref{eq:mu-prime} and
\eqref{eq:S-corrections}. Omitting the two corrections in this
derivative and retaining the value at zero gives exactly $m$.

For $-1<t<1$, write
\begin{equation}\label{eq:b-ends}
 b_0:=vc_0=\frac{C_n v^{n+1}}{n\sqrt s},\qquad
 b_d:=uc_{2n}=\frac{C_n u^{n+1}}{n\sqrt s}.
\end{equation}
Here we used \eqref{eq:c-ends}. We will also use the bound
\begin{equation}\label{eq:cap-constant-bound}
 C_n=\frac{\Gamma(n+1)}{\sqrt\pi\,\Gamma(n+1/2)}
      \le\sqrt{\frac{n+1/2}{\pi}} .
\end{equation}
Indeed, log-convexity of the gamma function gives
$\Gamma(n+1)^2\le\Gamma(n+1/2)\Gamma(n+3/2)
=(n+1/2)\Gamma(n+1/2)^2$.

\begin{lemma}\label{lem:endpoint-estimates}
For $d\ge3$ and $-1<t<1$,
\begin{equation}\label{eq:rho-sharp}
 0<\rho_0\le \frac{b_0}{m},\qquad
 0<\rho_d\le \frac{b_d}{d-m}.
\end{equation}
For $0\le t\le1$ the statistical dimension satisfies
\begin{equation}\label{eq:eta-bound}
 \boxed{\displaystyle 0\le 1+n(1-t)-\mu(t)\le\frac t2.}
\end{equation}
\end{lemma}

\begin{proof}
Logarithmic differentiation of \eqref{eq:b-ends} gives
\begin{equation}\label{eq:b-derivatives}
 s b_0'=m b_0,\qquad s b_d'=-(d-m)b_d.
\end{equation}
For instance, $s b_0'/b_0=(n+1)s/(2v)+t=(n+1)(1-t)+t=m$.
Since $s\rho_0'=b_0$ by \eqref{eq:rho-prime} and $m'=-n$, we have
\[
 (b_0-m\rho_0)'=b_0'+n\rho_0-m\rho_0'=n\rho_0>0 .
\]
As $t\downarrow-1$, $b_0$ tends to zero by \eqref{eq:b-ends} and
$0<\rho_0<b_0$ by \eqref{eq:rho-bounds}. Hence $b_0-m\rho_0$
increases from zero. This proves the first bound in
\eqref{eq:rho-sharp}. Replacing $t$ by $-t$ gives the second,
since $m(-t)=d-m(t)$ and $b_0(-t)=b_d(t)$.

For $0\le t<1$, \eqref{eq:mu-prime} and \eqref{eq:rho-prime} give
\begin{equation}\label{eq:eta-derivatives}
 \eta'=n(S-1)>0,\qquad
 \eta''=nS'=\frac{n}{s}(b_0-b_d)\ge0,
\end{equation}
where the last inequality follows from $v\ge u$. Thus $\eta$ is
increasing and convex, and it is continuous up to $t=1$.
At $t=0$ we have $\eta(0)=0$. At $t=1$ the cone is a ray, so
$\mu(1)=1/2$ and $\eta(1)=1/2$. Consequently
$0\le\eta(t)\le(1-t)\eta(0)+t\eta(1)=t/2$.
\end{proof}

\subsection{The first two moments of the random variable
\texorpdfstring{$Y_t$}{Y}}\label{subsec:midpoint-moments}

Recall from \eqref{eq:midpoints} and \eqref{eq:Y-law} that
\[
 x_j=j+1-\mu(t),\qquad
 \PP\{Y_t=x_j\}=\frac{c_j}{S},\qquad 0\le j\le 2n .
\]
In this section a sum over $j$ without indicated limits runs from
$0$ to $2n=d-2$. Although $\E(V_t-\mu(t))=0$, the mean of $Y_t$
need not vanish. To compute its first two moments, it is convenient
to use the point
\begin{equation}\label{eq:xi}
 \xi(t):=t+\eta(t),\qquad
 t\le\xi(t)\le\frac32t\quad(0\le t\le1).
\end{equation}
The bounds follow from \eqref{eq:eta-bound}. To see why this point
is useful, subtract $x_j$ from $\xi$. The statistical dimension
cancels, leaving
\begin{equation}\label{eq:c-prime-centered}
 \xi-x_j=n-j-(n-1)t,\qquad
 s c_j'=(\xi-x_j)c_j .
\end{equation}
The second equality is \eqref{eq:c-prime}.

\begin{lemma}\label{lem:midpoint-moments}
Let $d\ge3$ and $-1<t<1$. Then
\begin{align}
 S\,\E(Y_t-\xi)&=b_d-b_0,\label{eq:midpoint-first}\\
 S\,\E[(Y_t-\xi)^2]&=(n-1)sS+m b_0+(d-m)b_d.
 \label{eq:midpoint-second}
\end{align}
In particular,
\begin{equation}\label{eq:Y-second}
 \boxed{\displaystyle
 \E Y_t^2=(n-1)s+\xi^2+
       \frac{(m-2\xi)b_0+(d-m+2\xi)b_d}{S}.}
\end{equation}
\end{lemma}

\begin{proof}
Sum \eqref{eq:c-prime-centered} over $j$. By \eqref{eq:rho-prime},
\[
 -S\,\E(Y_t-\xi)=\sum_j(\xi-x_j)c_j=sS'=b_0-b_d ,
\]
which proves \eqref{eq:midpoint-first}. To obtain a second power
of $\xi-x_j$, differentiate the sum and multiply by $s$.
Since $(\xi-x_j)'=-(n-1)$ by \eqref{eq:c-prime-centered}, we get
\begin{align*}
 s(sS')'
 &=-(n-1)s\sum_j c_j+\sum_j(\xi-x_j)s c_j'\\
 &=-(n-1)sS+\sum_j(\xi-x_j)^2c_j
  =-(n-1)sS+S\,\E[(Y_t-\xi)^2] .
\end{align*}
On the other hand, $s(sS')'=s(b_0'-b_d')=m b_0+(d-m)b_d$
by \eqref{eq:b-derivatives}. Equating the two expressions proves
\eqref{eq:midpoint-second}. Finally, substitute
\eqref{eq:midpoint-first} and \eqref{eq:midpoint-second} into
\[
 \E Y_t^2=\E[(Y_t-\xi)^2]+2\xi\,\E(Y_t-\xi)+\xi^2 . \qedhere
\]
\end{proof}

At the Lorentz cone, $t=\xi=0$, $m=d-m=n+1$ and
$b_0=b_d=c_0(0)/2$. Multiplying \eqref{eq:Y-second} by $S(0)$
then recovers \eqref{eq:second-midpoints}.

For general $t$, the first term on the right of \eqref{eq:Y-second}
is $\sigma^2-s$. When $t$ stays in a closed subinterval of $[0,1)$,
both $u$ and $v$ are bounded away from $1$. Thus \eqref{eq:b-ends}
and \eqref{eq:cap-constant-bound} show that the last term is
exponentially small as $n\to\infty$. Since $\xi$ is bounded, we have
$\E Y_t^2=\sigma^2+O(1)$ uniformly on each such subinterval.

\subsection{Integral representations for \texorpdfstring{$B$ and $B'$}{B and its derivative}}
\label{subsec:B-representations}

We want to compare $B(x)$ with $A(x)$ when $f(x)=|x|^a$ and $a\ge1$.
Taking absolute values in \eqref{eq:B-definition} gives
$|B(x)|\le A(x)$. To improve this bound for large $|x|$, use the
fact that the weight $z$ in \eqref{eq:B-definition} integrates to
zero. Its primitive $(z^2-1)/2$ vanishes at both endpoints, so
integration by parts gives
\[
 B(x)=\frac12\int_{-1}^1 z f(x+z)\dd z
     =\frac14\int_{-1}^1(1-z^2)f'(x+z)\dd z.
\]
Reducing the exponent from $a$ to $a-1$ will give the factor
$1/\sigma$ in \eqref{eq:J-wide}.

Let $W$ be independent of $Y_t$ and have density
\begin{equation}\label{eq:W-density}
 w(z)=\frac34(1-z^2)\mathbf1_{\{|z|\le1\}}.
\end{equation}
Indeed, $\int_{-1}^1(1-z^2)\dd z=4/3$. For $a=1$, the function
$f$ is absolutely continuous on compact intervals and we take
$f'(y)=\operatorname{sgn}(y)$ almost everywhere, assigning the
value zero at the origin in integrals. Thus for all $a\ge1$,
\begin{equation}\label{eq:B-W}
 B(x)=\frac13\,\E f'(x+W).
\end{equation}

\medskip
\noindent\textit{The derivative of $B$.}
For $a>1$, the derivative $f'$ is itself absolutely continuous on
compact intervals. Indeed,
$f'(y)=\int_0^y a(a-1)|r|^{a-2}\dd r$, where $a-2>-1$ ensures
integrability at zero. Integrating by parts twice, we obtain
\begin{align*}
 \frac14\int_{-1}^1(1-z^2)f''(x+z)\dd z
 &=\frac12\int_{-1}^1 z f'(x+z)\dd z\\
 &=\frac{f(x+1)+f(x-1)}2-A(x)=B'(x)
\end{align*}
by \eqref{eq:B-prime}. This argument also applies when $1<a<2$
and the interval contains zero. If $a=1$, \eqref{eq:B-prime} gives
$B'(x)=0$ for $|x|\ge1$, since $f$ is affine on $[x-1,x+1]$.
For $|x|\le1$, the endpoint average is $1$ and
$A(x)=((1-x)^2+(1+x)^2)/4$. Thus
\begin{equation}\label{eq:B-prime-W}
 B'(x)=
 \begin{cases}
  \dfrac{a(a-1)}3\,\E|x+W|^{a-2},& a>1,\\[2mm]
  \dfrac12\max\{1-x^2,0\},&a=1.
 \end{cases}
\end{equation}

\medskip
\noindent\textit{Comparison with the uniform distribution.}
For $0\le r\le1$,
\[
 \PP\{|W|\le r\}=\frac{3r-r^3}2\ge r=\PP\{|U|\le r\}.
\]
Thus $|W|$ is stochastically smaller than $|U|$. If $\varphi:\R\to\R$
is convex and $y$ is fixed, the even convex function
$r\mapsto(\varphi(y+r)+\varphi(y-r))/2$ is nondecreasing for $r\ge0$.
Taking expectations at $|W|$ and $|U|$, using symmetry and then
averaging over $y=Y_t$, gives
\begin{equation}\label{eq:W-U-order}
 \E\varphi(Y_t+W)\le\E\varphi(Y_t+U).
\end{equation}

In particular, applying \eqref{eq:W-U-order} to $\varphi=f$ gives
\begin{equation}\label{eq:L-W-U}
 L_W:=\E|Y_t+W|^a\le L_U:=\E|Y_t+U|^a=\frac HS .
\end{equation}
By \eqref{eq:J-definition} and \eqref{eq:B-W}, for $a>1$,
\[
 |J|\le\frac{aS}3\,\E|Y_t+W|^{a-1}
      \le\frac{aS}3 L_W^{(a-1)/a}\le\frac{aS}3 L_U^{(a-1)/a}
\]
by H\"older's inequality. Dividing by $H=SL_U$ proves
\eqref{eq:J-all}. For $a=1$, \eqref{eq:B-W} gives $|J|\le S/3$
directly, which is again \eqref{eq:J-all}.

\subsection{An upper bound for the largest coefficient
\texorpdfstring{$c_j(t)$}{c(j,t)}}\label{subsec:largest-coefficient}

A lower bound for $L_U$ will follow once we know that $Y_t+U$
cannot place too much probability in a short interval around zero.
For this we first bound the largest weight in \eqref{eq:Y-law}.

\begin{lemma}\label{lem:largest-coefficient}
Let $d\ge3$ and $-1<t<1$. If $\sigma^2=n(1-t^2)>4$, then
\begin{equation}\label{eq:coefficient-peak}
 \boxed{\displaystyle
 \max_{0\le j\le 2n}c_j(t)\le\frac{1}{\sqrt{2\pi(\sigma^2-4)}}.}
\end{equation}
\end{lemma}

\begin{proof}
Put $N=n-1$ and $z=(j-1)/2$. Formula~\eqref{eq:c-definition}
becomes
\begin{equation}\label{eq:c-binomial}
 c_j=\frac{\Gamma(N+1)}{2\Gamma(z+1)\Gamma(N-z+1)}
             u^z v^{N-z}.
\end{equation}
Since $4nuv=\sigma^2>4$, we have $nu>1$, $nv>1$ and $n>4$.

\smallskip
\noindent\textit{Location of a maximum.}
Increasing $j$ by two increases $z$ by one. The gamma recurrence
therefore gives
\begin{equation}\label{eq:c-ratio-step}
 \frac{c_{j+2}}{c_j}=\frac{(N-z)u}{(z+1)v}
 \qquad(0\le j\le 2n-2).
\end{equation}
This ratio exceeds $1$ precisely when $z+1<nu$.
For $j=0,1$ we have $z+1\le1<nu$, so $c_{j+2}>c_j$.
For $j=2n-1,2n$ we have $z\ge n-1>nu$, so $c_j<c_{j-2}$.
Thus a maximizing index has both neighbors $j-2$ and $j+2$.
Comparing with each neighbor gives $nu-1\le z\le nu$, hence
\begin{equation}\label{eq:c-mode-product}
 z(N-z)\ge(nu-1)(nv-1)=\frac n4(\sigma^2-4)+1.
\end{equation}
Both factors on the left are positive.

\smallskip
\noindent\textit{Size of the maximum.}
We use Stirling's formula in the form
\begin{equation}\label{eq:stirling-real}
 \Gamma(y+1)=\sqrt{2\pi y}\,(y/e)^y e^{r(y)},\qquad
 0<r(y)<\frac1{12y}\qquad(y>0).
\end{equation}
For fixed $0<z<N$, the function $u^z(1-u)^{N-z}$ attains its
maximum at $u=z/N$, as one sees by differentiating its logarithm.
Using this upper bound in \eqref{eq:c-binomial} cancels the powers
of $N$, $z$ and $N-z$ in \eqref{eq:stirling-real}. It follows that
\[
 c_j\le\frac{e^{1/(12N)}}{2\sqrt{2\pi}}
                 \sqrt{\frac{N}{z(N-z)}} .
\]
Since $\log(1+1/N)\ge1/(N+1)\ge1/(6N)$ for $N>3$, we have
$e^{1/(12N)}\sqrt N\le\sqrt{N+1}=\sqrt n$.
Substitution of \eqref{eq:c-mode-product} proves
\eqref{eq:coefficient-peak}.
\end{proof}

For completeness, the remainder bound in \eqref{eq:stirling-real}
also follows directly for nonintegral $y$. Set $h=1/(2y+1)$.
The gamma recurrence and the power series for
$\log((1+h)/(1-h))$ give
\[
 r(y)-r(y+1)=\left(y+\tfrac12\right)\log(1+1/y)-1
 =\sum_{k=1}^\infty\frac{h^{2k}}{2k+1}
 <\frac{h^2}{3(1-h^2)}=\frac1{12y(y+1)} .
\]
The series is positive. Sum over $y,y+1,\ldots$ and use
$r(y+k)\to0$ by Stirling's asymptotic formula. The upper bounds
telescope to $1/(12y)$.

\subsection{Bounds for densities and moments}\label{subsec:density-moments}

We record two consequences of \eqref{eq:coefficient-peak} with
the constants that will be used in Section~\ref{sec:large}.
For $-1<t<1$,
\begin{align}
 \max_j c_j&\le\frac1{2\sqrt{2\pi/5}\,\sigma}
      &&\text{if }\ \sigma^2\ge20,\label{eq:c-peak-wide}\\
 \max_j c_j&\le\frac5{12\sqrt n}
      &&\text{if }\ n\ge100,\ nt^2\le3.\label{eq:c-peak-center}
\end{align}
Indeed, in the first case $\sigma^2-4\ge(4/5)\sigma^2$.
In the second case
$\sigma^2-4=n-nt^2-4\ge n-7\ge(93/100)n$ and
$2\pi(93/100)>(12/5)^2$.

\medskip
\noindent\textit{The two densities.}
Put $D_*:=\max_j c_j/S$, the largest probability in
\eqref{eq:Y-law}. By conditioning on $Y_t$ as in \eqref{eq:mixture},
we obtain densities
\begin{equation}\label{eq:UW-densities}
 h_U(y)=\sum_j\frac{c_j}{S}\,\frac12\mathbf1_{\{|y-x_j|<1\}},
 \qquad
 h_W(y)=\sum_j\frac{c_j}{S}\,w(y-x_j)
\end{equation}
of $Y_t+U$ and $Y_t+W$, respectively. We claim that
\begin{equation}\label{eq:UW-density-bounds}
 h_U(y)\le\min\left\{\frac12,D_*\right\},
 \qquad h_W(y)\le\frac98 D_*
 \qquad (y\in\R).
\end{equation}

The first bound $h_U\le1/2$ follows because the weights $c_j/S$
sum to one. For the other bounds, recall that the points $x_j$ are
spaced one unit apart. At most two terms of either sum can be
nonzero at a given $y$, as illustrated for $h_U$ in
Figure~\ref{fig:intervals}. This gives $h_U\le 2D_*/2=D_*$.
If just one term contributes to $h_W$, it is at most $3D_*/4$.
If there are two, their centers are $x_j$ and $x_{j+1}=x_j+1$.
Writing $r=y-x_j\in[0,1]$, we have
\[
 h_W(y)\le D_*\bigl(w(r)+w(r-1)\bigr)
 =D_*\left(\frac98-\frac32\left(r-\frac12\right)^2\right).
\]
The maximum of the sum of the two translated densities occurs at
the midpoint, as shown in Figure~\ref{fig:W-translates}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.75cm,y=2.20cm,
  every node/.style={font=\small,inner sep=2pt},
  axis/.style={black!75,line width=.5pt},
  guide/.style={black!45,densely dashed,line width=.4pt},
  dens/.style={curveink,line width=1.05pt},
  aux/.style={ruleink,line width=.9pt}]
  \node at (0,1.35) {Densities of $U$ and $W$};
  \draw[axis] (-1.09,0)--(1.09,0) node[right] {$z$};
  \draw[axis] (0,0)--(0,1.03);
  \draw[guide] (-1,0)--(-1,.50) (1,0)--(1,.50);
  \draw[aux] (-1,.5)--(1,.5);
  \draw[dens] (-1,0) .. controls (-.33333333,1) and (.33333333,1) .. (1,0);
  \node[curveink,above] at (.33,.71) {$w(z)$};
  \node[ruleink,above] at (-.89,.5) {$1/2$};
  \node[left] at (0,.86) {$3/4$};
  \foreach \k in {-1,0,1} \node[below] at (\k,0) {$\k$};
  \begin{scope}[xshift=4.75cm,x=5.1cm]
   \node at (.5,1.35) {Two translates of $w$};
   \draw[axis] (-.05,0)--(1.05,0) node[right] {$r$};
   \draw[axis] (0,0)--(0,1.17);
   \draw[guide] (0,1.125)--(.5,1.125)--(.5,0) (1,0)--(1,.75);
   \draw[aux] (0,.75) .. controls (.33333333,.75) and (.66666667,.5) .. (1,0);
   \draw[aux] (0,0) .. controls (.33333333,.5) and (.66666667,.75) .. (1,.75);
   \draw[dens] (0,.75) .. controls (.33333333,1.25) and (.66666667,1.25) .. (1,.75);
   \node[left] at (0,.75) {$3/4$};
   \node[left] at (0,1.125) {$9/8$};
   \node[curveink,fill=white,inner sep=.8pt] at (.5,.90) {$w(r)+w(r-1)$};
   \node[ruleink] at (.19,.51) {$w(r)$};
   \node[ruleink] at (.83,.51) {$w(r-1)$};
   \node[below] at (0,0) {$0$};
   \node[below] at (.5,0) {$1/2$};
   \node[below] at (1,0) {$1$};
  \end{scope}
\end{tikzpicture}
\caption{On the left, the density $w$ in \eqref{eq:W-density}
puts more mass near zero than the uniform density. On the right,
the two lower curves are translates of $w$ one unit apart. The upper
curve is their sum, whose maximum is $2w(1/2)=9/8$.}
\label{fig:W-translates}
\end{figure}

For $a=1$, \eqref{eq:B-prime-W} gives $B'(x)=2w(x)/3$.
Thus $\E B'(Y_t)=2h_W(0)/3$ by the evenness of $w$. In particular,
\begin{equation}\label{eq:B-prime-at-one}
 \E B'(Y_t)\le\frac34 D_*\qquad(a=1).
\end{equation}

\noindent\textit{From a density bound to moment bounds.}
An upper bound on a density limits the amount of probability in a
short interval. For positive powers this gives a lower bound for
the absolute moment. For negative powers the direction of the
inequality is reversed. We need both conclusions, since the exponents
in \eqref{eq:L-W-U} and \eqref{eq:B-prime-W} are $a$ and $a-2$.

\begin{lemma}\label{lem:density-moments}
Let $Z$ be a real-valued random variable with a density bounded
almost everywhere by a constant $D>0$. Then
\begin{align}
 \E|Z|^a&\ge\frac{(2D)^{-a}}{a+1} &&(a>0),\label{eq:density-positive}\\
 \E|Z|^{a-2}&\le\frac{(2D)^{2-a}}{a-1}
      &&(1<a\le2).\label{eq:density-negative}
\end{align}
If $\E Z^2<\infty$, then
\begin{equation}\label{eq:density-var}
 \Var(|Z|)\ge\frac{1}{48D^2}.
\end{equation}
\end{lemma}

\begin{proof}
Let $T$ be uniformly distributed on $[0,1/(2D)]$. For all $r\ge0$,
\[
 \PP\{|Z|\le r\}\le\min\{1,2Dr\}=\PP\{T\le r\}.
\]
Thus $|Z|$ is stochastically larger than $T$. For $b>0$ the function
$r\mapsto r^b$ is increasing on $(0,\infty)$, so
$\E|Z|^b\ge\E T^b$. For $-1<b<0$ it is decreasing, so
$\E|Z|^b\le\E T^b$. The latter comparison follows also by first
truncating $r^b$ from above and then using monotone convergence.
For $b>-1$ we have
\[
 \E T^b=2D\int_0^{1/(2D)}r^b\dd r=\frac{(2D)^{-b}}{b+1}.
\]
Taking $b=a$ and $b=a-2$ in the respective ranges proves
\eqref{eq:density-positive} and \eqref{eq:density-negative}, with
equality in \eqref{eq:density-negative} at $a=2$.

If $Z$ has density $h$, then $|Z|$ has density $h(r)+h(-r)$ for
$r>0$ and zero for $r<0$. Consequently $|Z|-\E|Z|$ has a density
bounded by $2D$. Applying \eqref{eq:density-positive} to this
variable with exponent two gives
\[
 \Var(|Z|)=\E\bigl(|Z|-\E|Z|\bigr)^2
 \ge \frac{(4D)^{-2}}{3}=\frac1{48D^2}. \qedhere
\]
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:HJ-estimates}]
We proved \eqref{eq:J-all} in Subsection~\ref{subsec:B-representations}.
For $Z=Y_t+U$, \eqref{eq:UW-density-bounds} allows us to take
$D=\min\{1/2,D_*\}$. Since $S\ge1$, \eqref{eq:coefficient-peak}
gives $D_*\le1/\sqrt{2\pi(\sigma^2-4)}$ when $\sigma^2>4$.
Using \eqref{eq:density-positive}, we obtain for all $\sigma>0$
\begin{equation}\label{eq:H-density}
 \frac HS=\E|Y_t+U|^a
 \ge \frac1{a+1}\left(\max\left\{1,\frac\pi2(\sigma^2-4)\right\}\right)^{a/2}.
\end{equation}
For $\sigma^2\le5$ we have $(1+\sigma^2)/6\le1$. For $\sigma^2\ge5$
we have $(1+\sigma^2)/6\le\sigma^2-4$. This proves \eqref{eq:H-all}.
If $\sigma^2\ge20$, then $\sigma^2-4\ge(4/5)\sigma^2$ as in the
proof of \eqref{eq:c-peak-wide}. Thus \eqref{eq:H-density} gives
\eqref{eq:H-wide}. Substitution into \eqref{eq:J-all} proves
\eqref{eq:J-wide}.
\end{proof}

For $1\le a\le3$, the function $a(a+1)^{1/a}$ is increasing, since
its logarithmic derivative is
$\bigl(a+a/(a+1)-\log(1+a)\bigr)/a^2>0$. Thus \eqref{eq:J-wide}
implies
\begin{equation}\label{eq:J-numerical}
 \frac{|J|}{H}\le\frac{\sqrt[3]{4}}{\sqrt{2\pi/5}\,\sigma}
 <\frac{1.43}{\sigma}
 \qquad(3\le p\le5,\ \sigma^2\ge20).
\end{equation}
The last inequality follows from $\sqrt[3]{4}<1.59$, $\pi>3.1$
and $1.59^2<1.24\cdot1.43^2$.

\subsection{A differential inequality for \texorpdfstring{$J$}{J}}
\label{subsec:sJ}

For small $t>0$ we need to compare $J(t)$ with $tH(t)$. To obtain
a bound containing the factor $t$, we will integrate a differential
inequality starting at a zero of $J$. Recall that $J(0)=0$ by
\eqref{eq:reflection-HJR}. Where $J(t)\le0$, the term $-J(t)$ in
\eqref{eq:derivative} already has the desired sign.

\begin{proposition}\label{prop:sJ}
Let $d\ge3$, $p\ge3$ and $a=p-2$. At every $0\le t<1$ for which
$J(t)\ge0$, we have
\begin{equation}\label{eq:sJ-bound}
 \boxed{\displaystyle
 \frac{\mathrm d}{\mathrm dt}\bigl(sJ(t)\bigr)
   \le S\left[\left(\sigma^2 S+\frac14\right)\E B'(Y_t)
                       -\frac a3 L_W\right],}
\end{equation}
where $L_W=\E|Y_t+W|^a$ as in \eqref{eq:L-W-U}.
\end{proposition}

\begin{proof}
Differentiating $J(t)=\sum_j c_j B(x_j)$ gives two sums, since
both the coefficients and the midpoints depend on $t$.
Using \eqref{eq:c-prime-centered} and $x_j'=nS$, we get
\begin{align*}
 sJ'&=\sum_j(\xi-x_j)c_j B(x_j)+nsS\sum_jc_j B'(x_j)\\
    &=\xi J+S\bigl(\sigma^2 S\,\E B'(Y_t)-\E[Y_tB(Y_t)]\bigr).
\end{align*}
This explains the choice of $sJ$. Differentiating the factor $s$
contributes $-2tJ$, changing the coefficient of $J$ from $\xi$
to $\xi-2t=\eta-t$. Thus
\begin{equation}\label{eq:sJ-exact}
 (sJ)'=(\eta-t)J+
    S\bigl(\sigma^2 S\,\E B'(Y_t)-\E[Y_t B(Y_t)]\bigr).
\end{equation}
By \eqref{eq:eta-bound}, $\eta-t\le-t/2$. Hence the first term on
the right of \eqref{eq:sJ-exact} is nonpositive when $J\ge0$.

To estimate the last term, we claim that for every $x\in\R$,
\begin{equation}\label{eq:xB-bound}
 xB(x)\ge\frac a3\,\E|x+W|^a-\frac14 B'(x).
\end{equation}
Suppose first that $a>1$. Write $x=(x+z)-z$ in the integral
for $xB(x)$ from \eqref{eq:B-W}. Since $yf'(y)=a f(y)$, we get
\begin{align*}
 xB(x)
 &=\frac a3\,\E|x+W|^a
    -\frac14\int_{-1}^1 z(1-z^2)f'(x+z)\dd z\\
 &=\frac a3\,\E|x+W|^a
    -\frac1{16}\int_{-1}^1(1-z^2)^2 f''(x+z)\dd z .
\end{align*}
In the last step we integrated by parts, using
$((1-z^2)^2)'=-4z(1-z^2)$. The boundary term vanishes.
Since $f''\ge0$ almost everywhere and $(1-z^2)^2\le1-z^2$
on $[-1,1]$, the quantity subtracted is at most $B'(x)/4$
by \eqref{eq:B-prime-W}. This proves \eqref{eq:xB-bound} for $a>1$.
For fixed $x$, let $a\downarrow1$ in \eqref{eq:xB-bound}.
By \eqref{eq:B-definition} and \eqref{eq:B-prime} all terms are
continuous in $a$ at $1$, since $|y|^a$ converges uniformly to
$|y|$ on $[x-1,x+1]$.

Taking expectations in \eqref{eq:xB-bound} at $x=Y_t$ and using
independence of $Y_t$ and $W$ gives
$\E[Y_t B(Y_t)]\ge aL_W/3-\E B'(Y_t)/4$.
Substituting into \eqref{eq:sJ-exact} proves \eqref{eq:sJ-bound}.
\end{proof}

The negative term $-aL_W/3$ in \eqref{eq:sJ-bound} will be
important for $p$ close to $5$. In Section~\ref{sec:large}
we use \eqref{eq:sJ-bound} for $n\ge100$ and $nt^2\le3$, and
\eqref{eq:J-numerical} for $n\ge100$, $nt^2\ge3$ and $t\le8/9$.
Section~\ref{sec:ray} treats $8/9\le t<1$ by combining
$tH-J$ with $R$ before estimating the sum. In Section~\ref{sec:verification}
we verify the bound on the closed region \eqref{eq:finite-range}
for $3\le d\le201$.


\section{The first derivative in dimensions \texorpdfstring{$d\ge202$}{d at least 202}}
\label{sec:large}

\begin{theorem}\label{thm:large}
Let $d\ge202$, $3\le p\le5$ and $0\le t\le8/9$. Then
\begin{equation}\label{eq:large}
 \boxed{\displaystyle
 \mathcal D(t)=-\frac{\Mom'(t)}{np(p-1)}
                  \ge\frac1{20}\,tH(t).}
\end{equation}
\end{theorem}

Thus \eqref{eq:relative-goal} holds with $\kappa_2=1/20$ in this
range. As explained after \eqref{eq:relative-goal}, this proves the
estimate \eqref{eq:derivative-bound} of Theorem~\ref{thm:monotonicity}
for the same $d$, $p$ and $t$.

We continue to use the parameter $t=\cos(2\alpha)$, so that $t=0$
corresponds to the Lorentz cone. Recall that
\[
 n=\frac{d-2}{2}\ge100,\qquad a=p-2\in[1,3],\qquad
 s=1-t^2,\qquad \sigma=\sqrt{ns}.
\]
The argument applies equally to integer and half-integer values of
$n$. All terminating decimals in the proof denote exact rational
numbers. By Theorem~\ref{thm:moment-derivative},
\begin{equation}\label{eq:large-decomposition}
 \mathcal D(t)=tH(t)-J(t)+R(t).
\end{equation}
Here $H=S\,\E|Y_t+U|^a>0$, $J=S\,\E[U|Y_t+U|^a]$ and $R$ is the
sum of the two endpoint corrections in \eqref{eq:R-definition}.
For $t>0$ we want to compare $J(t)$ and $R(t)$ with $tH(t)$.
By \eqref{eq:J-numerical},
\begin{equation}\label{eq:large-J-direct}
 \frac{|J(t)|}{tH(t)}<\frac{1.43}{t\sigma}
 \qquad(t>0,\ \sigma^2\ge20).
\end{equation}
If $t\sigma$ is sufficiently large, we can thus bound $tH-J$ from
below by a positive multiple of $tH$ and estimate $R$ separately. For fixed
$n$, however, the right-hand side of \eqref{eq:large-J-direct} tends
to infinity as $t\downarrow0$, even though $J(0)=0$. We will then
use Proposition~\ref{prop:sJ} to obtain a bound for $J(t)$ containing
the factor $t$.

The identity $(t\sigma)^2=nt^2(1-t^2)$ suggests separating the two
ranges according to the size of $nt^2$. We first explain why the
choice of $3$ as the dividing point works.

\subsection{The case \texorpdfstring{$nt^2\ge3$}{nt squared at least 3}}
\label{subsec:intermediate}

Suppose that $3/n\le t^2\le(8/9)^2$. We claim that
\begin{equation}\label{eq:large-scales}
 \sigma^2\ge20,\qquad t\sigma\ge1.70 .
\end{equation}
Indeed, $\sigma^2\ge100(1-64/81)=1700/81>20$. The minimum of the
concave function $x\mapsto nx(1-x)$ on $[3/n,64/81]$ is attained
at an endpoint. Its value at $3/n$ is $3(1-3/n)\ge2.91>1.70^2$.
At $64/81$ its value is at least $100\cdot64\cdot17/81^2>1.70^2$.
This proves \eqref{eq:large-scales}.

By \eqref{eq:large-J-direct}, $|J|$ is at most $1.43H/\sigma$,
whereas $tH$ is at least $1.70H/\sigma$. We estimate the possible
loss due to $R$ in the same units.

\begin{lemma}\label{lem:large-R-direct}
Under the assumptions of Theorem~\ref{thm:large}, if $nt^2\ge3$, then
\begin{equation}\label{eq:large-R-direct}
 R(t)\ge-\frac{0.18}{\sigma}\,H(t).
\end{equation}
\end{lemma}

\begin{proof}
Recall from \eqref{eq:G-definition} and \eqref{eq:R-definition} that
\[
 R=\rho_0\bigl(g(X_0)-G\bigr)+\rho_d\bigl(g(X_d)-G\bigr),
 \qquad G=\sum_{k=0}^d q_k g(X_k).
\]
Here $X_k=k-\mu(t)$ and $g(x)=x|x|^a/(a+1)$. Since $g$ is
increasing, $G$ lies between $g(X_0)$ and $g(X_d)$.
Both $\rho_0$ and $\rho_d$ are positive by \eqref{eq:rho-bounds}.
Thus only the term at $0$ can decrease $\mathcal D$. In particular,
\begin{equation}\label{eq:large-R-sign}
 -R\le \rho_0\bigl(G-g(X_0)\bigr)
       \le\rho_0\left(|G|+\frac{\mu^{a+1}}{a+1}\right).
\end{equation}

\noindent\textit{A bound for $G$ in terms of $H$.}
For $x=x_j$ put $z=|x|+1$. Then $1\le z\le d$, since $x-1=X_j$
and $x+1=X_{j+2}$ both belong to $[-\mu,d-\mu]$. In the integral
defining $2A(x)$, retain just the unit interval adjacent to the
endpoint of largest absolute value. Since $z-y\ge z(1-y)$ for
$0\le y\le1$, we obtain
\[
 2A(x)=\int_{x-1}^{x+1}|w|^a\dd w
 \ge\int_0^1(z-y)^a\dd y\ge\frac{z^a}{a+1}.
\]
It follows that $|g(x\pm1)|\le z^{a+1}/(a+1)\le2dA(x)$.
By \eqref{eq:q-combination}, \eqref{eq:rho-ends} and
\eqref{eq:rho-bounds}, $q_k\le vc_k+uc_{k-2}$ for every $0\le k\le d$.
Consequently,
\begin{equation}\label{eq:large-G}
 |G|\le\sum_{j=0}^{d-2}c_j
 \bigl(v|g(x_j-1)|+u|g(x_j+1)|\bigr)
 \le2d\sum_{j=0}^{d-2}c_j A(x_j)=2dH .
\end{equation}

\medskip
\noindent\textit{The contribution at $0$.}
Recall that $m=1+n(1-t)$. We have $\mu\le m$ by \eqref{eq:eta-bound},
$\rho_0\le b_0/m$ by \eqref{eq:rho-sharp} and
$H\ge\sigma^a/(a+1)$ by \eqref{eq:H-wide} since $S\ge1$ and $2\pi/5>1$.
Using these bounds in \eqref{eq:large-R-sign} together with
\eqref{eq:large-G}, we get
\begin{align}
 -\frac{\sigma R}{H}
 &\le \sigma\rho_0
       \left(\frac{\mu^{a+1}}{(a+1)H}+\frac{|G|}{H}\right)
 \le \sigma b_0\left[\left(\frac m\sigma\right)^a+\frac{2d}{m}\right]
 \notag\\
 &\le v^{n+1}\left[\left(\frac m\sigma\right)^3+\frac{2d}{m}\right].
 \label{eq:large-R-envelope}
\end{align}
In the last step we used $\sigma b_0=C_n v^{n+1}/\sqrt n\le v^{n+1}$
by \eqref{eq:b-ends} and \eqref{eq:cap-constant-bound}. We could
replace $a$ by $3$ because $a\le3$ and
$m^2-\sigma^2=1+n(n+1)(1-t)^2>0$.

\medskip
\noindent\textit{Maximization over $t$ and $n$.}
Both terms in the last line of \eqref{eq:large-R-envelope} increase
with $t$. This is immediate for $2d v^{n+1}/m$. The logarithmic
derivative of $v^{n+1}(m/\sigma)^3$ is
\[
 \frac{n+1}{1+t}-\frac{3n}{m}+\frac{3t}{s}>0,
\]
since $1+t\le2$ and $m\ge1+n/9>12$. At $t=8/9$ we have
$v=17/18$ and, since $n\ge100$,
\[
 \frac m\sigma=\frac{9+n}{\sqrt{17n}}
    \le\frac{1.09}{\sqrt{17}}\sqrt n<0.27\sqrt n,\qquad
 \frac{2d}{m}=\frac{36(n+1)}{9+n}\le36 .
\]
Substituting into \eqref{eq:large-R-envelope} gives
\[
 -\frac{\sigma R}{H}\le
 \left(\frac{17}{18}\right)^{n+1}\bigl(0.27^3 n^{3/2}+36\bigr)<0.18 .
\]
Indeed, $(17/18)^{n+1}n^{3/2}$ decreases for real $n\ge100$, since
$\log(17/18)+3/(2n)\le-1/18+0.015<0$. At $n=100$ use
$(17/18)^{10}<0.565$, $(17/18)\cdot0.565^{10}<0.0032$ and $0.27^3<0.02$
to bound the expression by $0.0032(20+36)<0.18$.
\end{proof}

By \eqref{eq:large-decomposition}, \eqref{eq:large-J-direct},
\eqref{eq:large-scales} and \eqref{eq:large-R-direct},
\[
 \mathcal D(t)\ge tH-\frac{1.43+0.18}{\sigma}H
 \ge tH\left(1-\frac{1.61}{1.70}\right)>\frac1{20}\,tH .
\]
This proves Theorem~\ref{thm:large} when $nt^2\ge3$.

\subsection{Reduction of the case \texorpdfstring{$nt^2\le3$}{nt squared at most 3}
to estimates for \texorpdfstring{$H$, $J$ and $R$}{H, J and R}}
\label{subsec:large-reduction}

For the rest of this section suppose that $n\ge100$, $3\le p\le5$,
$t\ge0$ and $nt^2\le3$. We are now close to the Lorentz angle.
In particular,
\begin{equation}\label{eq:large-near-parameters}
 0\le t\le\sqrt{3/n}<0.18,\qquad s\ge0.97,\qquad v<0.59 .
\end{equation}

Since $J(0)=0$, a bound for $(sJ)'$ can give us a bound for $J(t)$
proportional to $t$. To compare the result with $tH(t)$, we need
estimates for $(sJ)'$ and $H$ in the same units. We use $n^{a/2}$
because $H/S=\E|Y_t+U|^a$ and the second moment of $Y_t$ is close
to $n$ in this range, as we will see in
Subsection~\ref{subsec:large-high}. During integration $n^{a/2}$
is constant, whereas $H$ varies with $t$.

\begin{proposition}\label{prop:large-near}
Let $n\ge100$, $1\le a\le3$, $t\ge0$ and $nt^2\le3$. Then
\begin{equation}\label{eq:large-R-near}
 |R(t)|\le0.001t .
\end{equation}
The following bounds hold, with the last column applying only at
points where $J(t)\ge0$.
\begin{equation}\label{eq:large-table}
 \renewcommand{\arraystretch}{1.45}
 \begin{array}{c|c|c}
  \text{Range of }a & H(t)/n^{a/2} & (sJ)'(t)/n^{a/2}\\ \hline
  1\le a\le2 & \ge 0.48 & \le 0.43\\
  2\le a\le3 & \ge 0.96 & \le 0.86
 \end{array}
\end{equation}
\end{proposition}

The division at $a=2$ comes from the power $a-2$ in
\eqref{eq:B-prime-W}. For $1<a<2$ this power is negative, so we
need to control the probability that $Y_t+W$ is close to zero.
For $2\le a\le3$ the power is between zero and one, and we will
use bounds for the first two absolute moments of $Y_t+W$. At $a=1$
we have the separate formula in \eqref{eq:B-prime-W}.

We first deduce Theorem~\ref{thm:large} from the proposition.
We then prove \eqref{eq:large-R-near} in
Subsection~\ref{subsec:large-endpoints} and the two rows of
\eqref{eq:large-table} in Subsections~\ref{subsec:large-low}
and~\ref{subsec:large-high}, respectively.

\begin{proof}[Proof of Theorem~\ref{thm:large} for $nt^2\le3$ assuming Proposition~\ref{prop:large-near}]
At $t=0$ we have equality in \eqref{eq:large} by
\eqref{eq:reflection-HJR}. Fix $t>0$. Let $(h,b)$ be $(0.48,0.43)$
or $(0.96,0.86)$ according to the applicable row of
\eqref{eq:large-table}. At $a=2$ either row suffices.

Suppose first that $J(t)>0$. Since $J$ is continuous and $J(0)=0$,
the set of zeros of $J$ in $[0,t]$ is nonempty and compact. Denote
its largest element by $\tau$. Then $\tau<t$ and $J(y)>0$ for
$\tau<y\le t$. Also $ny^2\le nt^2\le3$ throughout $[\tau,t]$.
We may therefore integrate the last column of \eqref{eq:large-table}
on this interval to get
\[
 s(t)J(t)=\int_\tau^t(sJ)'(y)\dd y
 \le b(t-\tau)n^{a/2}\le bt n^{a/2}.
\]
This upper bound also holds if $J(t)\le0$. Since $s(t)\ge0.97$
and $H(t)\ge h n^{a/2}$, we have
\[
 J(t)\le\frac{b}{0.97h}\,tH(t),\qquad
 \frac bh=\frac{0.43}{0.48}=\frac{0.86}{0.96}.
\]
Finally, $H(t)\ge0.48n^{a/2}\ge0.48$. Substituting these bounds
and \eqref{eq:large-R-near} into \eqref{eq:large-decomposition} gives
\[
 \mathcal D(t)\ge
 \left(1-\frac{0.43}{0.97\cdot0.48}-\frac{0.001}{0.48}\right)tH(t)
 >\frac1{20}\,tH(t). \qedhere
\]
\end{proof}

\subsection{The endpoint corrections near the Lorentz cone}
\label{subsec:large-endpoints}

We prove \eqref{eq:large-R-near}. Recall that $R(0)=0$ by
\eqref{eq:reflection-HJR}. An upper bound for $|R(t)|$ depending
only on $n$, however small, would be insufficient to compare
$|R(t)|$ with $tH(t)$ for arbitrarily small $t>0$. We obtain the
factor $t$ by estimating $R'$ and integrating from zero.

\medskip
\noindent\textit{The sizes of the two corrections and their derivatives.}
The formulas \eqref{eq:b-ends} for $b_0$ and $b_d$ give
\begin{equation}\label{eq:large-b}
 b_0+b_d=\frac{C_n}{\sqrt n}\,
         \frac{v^{n+1}+u^{n+1}}{\sigma}
 \le \frac{v^n}{\sigma}\le 0.6^n.
\end{equation}
Indeed, $C_n\le\sqrt n$ by \eqref{eq:cap-constant-bound},
$u\le v$, $u+v=1$, and \eqref{eq:large-near-parameters} gives
$v<0.59$ and $\sigma^2=ns\ge97$.
By \eqref{eq:rho-bounds}, \eqref{eq:S-corrections} and
\eqref{eq:rho-prime}, it follows that
\begin{align}
 0<\rho_0+\rho_d&\le0.6^n,\qquad
  1\le S\le1+0.6^n\le1.001, \label{eq:large-S}\\
 |\rho_0'|+|\rho_d'|&=\frac{b_0+b_d}{s}\le2\cdot0.6^n .
 \label{eq:large-rho-prime}
\end{align}

\medskip
\noindent\textit{Differentiation of $R$.}
Using $g'=f$ and $X_i'=nS$ from \eqref{eq:mu-prime}, we obtain
from \eqref{eq:R-definition}
\begin{equation}\label{eq:large-R-prime}
 R'=\sum_{i\in\{0,d\}}\left[
     \rho_i'\bigl(g(X_i)-G\bigr)
     +\rho_i\bigl(nS f(X_i)-G'\bigr)\right].
\end{equation}
We estimate the two differences in this formula. All the $X_k$
and all the intervals $[x_j-1,x_j+1]$ lie in
$[-\mu,d-\mu]\subseteq[-d,d]$. On this interval
$0\le f(x)\le d^3$ and $|g(x)|\le d^4$, since $1\le a\le3$.
As $G$ is an average of the $g(X_k)$, we have
$|g(X_i)-G|\le2d^4$. To bound $G'$ we use \eqref{eq:G-prime},
\[
 G'=n\left(S\sum_{k=0}^d q_k f(X_k)-H\right).
\]
Both $S\sum_{k=0}^d q_k f(X_k)$ and $H=S\,\E f(Y_t+U)$ lie in
$[0,Sd^3]$. Thus $|G'|\le nSd^3$ and
$|nS f(X_i)-G'|\le2nSd^3$.

Substituting into \eqref{eq:large-R-prime} and using
\eqref{eq:large-S} and \eqref{eq:large-rho-prime} yields
\begin{align*}
 |R'|&\le 2d^4\bigl(|\rho_0'|+|\rho_d'|\bigr)
            +2nSd^3(\rho_0+\rho_d)\\
 &\le (4d^4+2nSd^3)\,0.6^n .
\end{align*}
Using $d=2n+2\le3n$ and $S\le2$, we obtain
\begin{equation}\label{eq:large-exp}
 |R'|\le(4\cdot3^4+4\cdot3^3)n^4\,0.6^n
       =432n^4\,0.6^n<0.001 .
\end{equation}
For the last inequality, $n^4\,0.6^n$ decreases for real $n\ge100$, since its
logarithmic derivative is $4/n+\log(0.6)\le0.04-0.4<0$.
At $n=100$ use $0.6^{10}<0.01$ to get $0.6^{100}<10^{-20}$.
Finally,
\[
 |R(t)|=\left|\int_0^t R'(y)\dd y\right|\le0.001t ,
\]
which proves \eqref{eq:large-R-near}.

\subsection{Proof of Proposition~\ref{prop:large-near} for
\texorpdfstring{$3\le p\le4$}{3 to 4}}
\label{subsec:large-low}

Here $1\le a=p-2\le2$. We prove the first row of
\eqref{eq:large-table}. Recall from
\eqref{eq:L-W-U} that
\[
 L_U=\E|Y_t+U|^a=\frac HS,\qquad L_W=\E|Y_t+W|^a\le L_U.
\]
At points where $J(t)\ge0$, Proposition~\ref{prop:sJ} gives
\begin{equation}\label{eq:large-sJ}
 \frac{(sJ)'}{n^{a/2}}
 \le S\left[
 \left(sS+\frac1{4n}\right)\frac{n\,\E B'(Y_t)}{n^{a/2}}
 -\frac a3\,\frac{L_W}{n^{a/2}}\right].
\end{equation}
We need lower bounds for $L_U$ and $L_W$ and an upper bound for
$\E B'(Y_t)$. When $1<a\le2$, the exponent $a-2$ in
\eqref{eq:B-prime-W} is nonpositive. This is why a bound on the
density of $Y_t+W$ will give both estimates involving $W$.

\medskip
\noindent\textit{Lower bounds for the moments of order $a$.}
Since $D_*=\max_j c_j/S$ and $S\ge1$, \eqref{eq:c-peak-center}
and \eqref{eq:UW-density-bounds} yield
\begin{equation}\label{eq:large-densities}
 h_U(y)\le\frac5{12\sqrt n},\qquad
 h_W(y)\le\frac98\,\frac5{12\sqrt n}=\frac{15}{32\sqrt n}
 \qquad(y\in\R).
\end{equation}
Applying \eqref{eq:density-positive} to $Y_t+U$ and $Y_t+W$ gives
\begin{equation}\label{eq:large-low-moments}
 \frac{L_U}{n^{a/2}}\ge\frac{(6/5)^a}{a+1}\ge0.48,\qquad
 \frac{L_W}{n^{a/2}}\ge\frac{(16/15)^a}{a+1}\ge\frac38.
\end{equation}
Indeed, for $c=6/5$ or $c=16/15$, the logarithmic derivative of
$c^a/(a+1)$ is $\log c-1/(a+1)\le1/5-1/3<0$ on $[1,2]$.
The values at $a=2$ are $0.48$ and $256/675>3/8$, respectively.
Since $H=SL_U\ge L_U$, this proves the required bound for $H$.

\medskip
\noindent\textit{An upper bound for $\E B'(Y_t)$.}
For $1<a\le2$, use \eqref{eq:B-prime-W}, \eqref{eq:density-negative}
and the bound for $h_W$ in \eqref{eq:large-densities} to obtain
\begin{align*}
 \E B'(Y_t)
 &=\frac{a(a-1)}3\,\E|Y_t+W|^{a-2}\\
 &\le\frac{a(a-1)}3\cdot\frac1{a-1}
         \left(\frac{15}{16\sqrt n}\right)^{2-a}
 \le\frac a3\,n^{(a-2)/2}.
\end{align*}
At $a=1$ the factor $1/(a-1)$ in \eqref{eq:density-negative}
is undefined. In this case \eqref{eq:B-prime-at-one} gives
\[
 \E B'(Y_t)\le\frac34D_*\le\frac34\cdot\frac{5}{12\sqrt n}
                =\frac{5}{16\sqrt n}<\frac1{3\sqrt n}.
\]
Hence throughout $1\le a\le2$,
\begin{equation}\label{eq:large-low-B}
 \frac{n\,\E B'(Y_t)}{n^{a/2}}\le\frac a3 .
\end{equation}

By \eqref{eq:large-S} and $n\ge100$,
\begin{equation}\label{eq:large-s-factor}
 sS+\frac1{4n}\le s+0.001+0.0025\le s+0.004\le1.004 .
\end{equation}
Substituting \eqref{eq:large-low-moments}, \eqref{eq:large-low-B}
and \eqref{eq:large-s-factor} into \eqref{eq:large-sJ} gives, for $J(t)\ge0$,
\[
 \frac{(sJ)'}{n^{a/2}}
 \le S\,\frac a3\left(1.004-\frac38\right)
 \le1.001\cdot\frac23\left(1.004-\frac38\right)<0.43 .
\]
This completes the proof of the first row of \eqref{eq:large-table}.

\subsection{Proof of Proposition~\ref{prop:large-near} for
\texorpdfstring{$4\le p\le5$}{4 to 5}}
\label{subsec:large-high}

Here $2\le a\le3$. We will again use \eqref{eq:large-sJ},
\eqref{eq:large-densities} and \eqref{eq:large-s-factor}. These
three estimates hold throughout $1\le a\le3$, since their proofs
used only Proposition~\ref{prop:sJ} and bounds independent of $a$.
Put
\begin{equation}\label{eq:large-Z}
 r=a-2\in[0,1],\qquad Z=\frac{|Y_t+W|}{\sqrt n}.
\end{equation}
We will use two moments of the same random variable $Z$. Indeed,
by \eqref{eq:B-prime-W} and \eqref{eq:L-W-U},
\[
 \frac{n\,\E B'(Y_t)}{n^{a/2}}=\frac{a(1+r)}3\,\E Z^r,\qquad
 \frac{L_W}{n^{a/2}}=\E Z^{2+r}\le\frac{H}{Sn^{a/2}} .
\]
Hence at every point where $J(t)\ge0$, \eqref{eq:large-sJ} becomes
\begin{equation}\label{eq:large-sJ-Z}
 \frac{3(sJ)'}{aSn^{a/2}}
 \le \left(sS+\frac1{4n}\right)(1+r)\E Z^r-\E Z^{2+r}.
\end{equation}
We need an upper bound for the moment of order $r$ and a lower
bound for the moment of order $2+r$. We will derive both from
\begin{equation}\label{eq:large-Z-moments}
 \boxed{\displaystyle
 \E Z\le0.94,\qquad \E Z^2\ge s-0.01\ge0.96.}
\end{equation}

\medskip
\noindent\textit{The second moments of $Y_t+W$ and $Y_t+U$.}
By \eqref{eq:Y-second},
\[
 \E Y_t^2=(n-1)s+\xi^2+
       \frac{(m-2\xi)b_0+(d-m+2\xi)b_d}{S}.
\]
The two coefficients $m-2\xi$ and $d-m+2\xi$ in the numerator
are positive and sum to $d$. Indeed, $0\le2\xi\le3t<0.54$ by
\eqref{eq:xi} and \eqref{eq:large-near-parameters}, while
$1\le m\le n+1$. Thus the fraction lies between zero and
$d\,0.6^n<0.01$ by \eqref{eq:large-b}, $S\ge1$ and the numerical
bound in \eqref{eq:large-exp}. Moreover,
$\xi^2\le9t^2/4\le27/(4n)\le0.0675$. Consequently,
\begin{equation}\label{eq:large-Y}
 (n-1)s\le\E Y_t^2\le n-1+0.0675+0.01 .
\end{equation}
Both $W$ and $U$ have mean zero and each is independent of $Y_t$.
It follows that
\begin{align*}
 \E Z^2
 &=\frac{\E Y_t^2+\E W^2}{n}
 \ge \frac{(n-1)s}{n}\ge s-0.01\ge0.96,\\
 \E[(Y_t+U)^2]
 &=\E Y_t^2+\frac13\le n-1+0.0675+0.01+\frac13<n .
\end{align*}

\medskip
\noindent\textit{An upper bound for the first absolute moment.}
By \eqref{eq:W-U-order} applied to $\varphi(x)=|x|$,
$\E Z\le\E|Y_t+U|/\sqrt n$. The second moment estimate alone gives
the upper bound $1$ by the Cauchy--Schwarz inequality. To obtain a
bound strictly below $1$ by a fixed amount, we use the fact that
$|Y_t+U|$ has variance at least $3n/25$. Indeed, \eqref{eq:density-var}
and \eqref{eq:large-densities} give
\[
 \Var(|Y_t+U|)\ge\frac1{48}\left(\frac{12\sqrt n}{5}\right)^2
                  =\frac{3n}{25}.
\]
Subtracting this variance from the second moment yields
\[
 (\E Z)^2\le\frac{(\E|Y_t+U|)^2}{n}
 =\frac{\E[(Y_t+U)^2]-\Var(|Y_t+U|)}{n}
 \le1-\frac3{25}<0.94^2 .
\]
This proves \eqref{eq:large-Z-moments}.

\noindent\textit{Two tangent-line inequalities.}
For every $0\le r\le1$ and every $z\ge0$, we have
\begin{equation}\label{eq:large-tangents}
 \boxed{\displaystyle
 z^r\le1-r+rz,\qquad
 z^{2+r}\ge(1+r)z^2-rz.}
\end{equation}
We take $z^0=1$ also at zero. The first inequality follows because
$z\mapsto z^r$ is concave and hence lies below its tangent at $1$.
For the second, the convex function $z\mapsto z^{1+r}$ lies above
its tangent at $1$, so $z^{1+r}\ge1+(1+r)(z-1)$. Multiplication
by $z$ gives the desired bound. Figure~\ref{fig:large-tangents}
illustrates the two comparisons.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.27cm,y=1.54cm,
  every node/.style={font=\small,inner sep=2pt},
  ax/.style={black!75,line width=.5pt},
  gd/.style={black!50,densely dashed,line width=.45pt},
  fn/.style={curveink,line width=1.05pt},
  tg/.style={ruleink,line width=.9pt}]
  \draw[ax] (0,1.85)--(0,0)--(2.40,0) node[right] {$z$};
  \draw[gd] (0,1)--(1,1)--(1,0);
  \draw[tg] (0,.5)--(2.25,1.625);
  \draw[fn] (0,0) .. controls (0,.5) and (.75,1) .. (2.25,1.5);
  \fill (1,1) circle (1.35pt);
  \node[curveink,below] at (1.92,1.32) {$z^{1/2}$};
  \node[ruleink,above] at (1.68,1.47) {$(1+z)/2$};
  \node[left] at (0,1) {$1$};
  \node[below] at (0,0) {$0$};
  \node[below] at (1,0) {$1$};
  \begin{scope}[xshift=7.1cm,y=.82cm]
   \draw[ax] (0,3.47)--(0,0)--(2.40,0) node[right] {$z$};
   \draw[gd] (0,1)--(1,1)--(1,0);
   \draw[tg] (.33333333,0)--(2.25,2.875);
   \draw[fn] (0,0) .. controls (0,0) and (.75,0) .. (2.25,3.375);
   \fill (1,1) circle (1.35pt);
   \node[curveink,above left] at (1.98,2.83) {$z^{3/2}$};
   \node[ruleink,below right] at (1.37,1.42) {$(3z-1)/2$};
   \node[left] at (0,1) {$1$};
   \node[below] at (0,0) {$0$};
   \node[below] at (1,0) {$1$};
  \end{scope}
\end{tikzpicture}
\caption{The two tangents at $z=1$ for $r=1/2$. The left panel
gives the upper bound in \eqref{eq:large-tangents}. On the right,
multiplying both the function and its tangent by $z$ gives the
lower bound for $z^{5/2}$.}
\label{fig:large-tangents}
\end{figure}

Taking expectations in \eqref{eq:large-tangents} at $z=Z$ and
using \eqref{eq:large-Z-moments} gives
\begin{align}
 \E Z^r&\le1-r+r\E Z\le1-0.06r,\label{eq:large-r}\\
 \E Z^{2+r}&\ge(1+r)\E Z^2-r\E Z
       \ge(1+r)(s-0.01)-0.94r.\label{eq:large-2r}
\end{align}
In particular, $s-0.01\ge0.96$ implies
$\E Z^{2+r}\ge0.96+0.02r\ge0.96$. By \eqref{eq:L-W-U},
\[
 H=SL_U\ge L_W=n^{a/2}\E Z^{2+r}\ge0.96n^{a/2}.
\]

\noindent\textit{The bound for $(sJ)'$.}
For $J(t)\ge0$, we now substitute \eqref{eq:large-r} and
\eqref{eq:large-2r} into \eqref{eq:large-sJ-Z}. In
\eqref{eq:large-s-factor} we use the bound $s+0.004$.
Keeping $s$ in both terms makes the contributions $(1+r)s$ cancel.
We obtain
\begin{align*}
 \frac{3(sJ)'}{aSn^{a/2}}
 &\le (s+0.004)(1+r)(1-0.06r)-(1+r)(s-0.01)+0.94r\\
 &=(1+r)\bigl(0.014-0.06(s+0.004)r\bigr)+0.94r\\
 &\le(1+r)(0.014-0.058r)+0.94r\\
 &=0.014+0.896r-0.058r^2\le0.852 .
\end{align*}
Here $0.06(s+0.004)\ge0.06\cdot0.974>0.058$. The last polynomial
is increasing on $[0,1]$ since its derivative is $0.896-0.116r>0$.
Using $a\le3$ and \eqref{eq:large-S} gives
\[
 \frac{(sJ)'}{n^{a/2}}\le\frac{aS}{3}\cdot0.852
 \le1.001\cdot0.852<0.86.
\]
This proves the second row of \eqref{eq:large-table} and completes
the proof of Proposition~\ref{prop:large-near}. By the argument in
Subsection~\ref{subsec:large-reduction}, Theorem~\ref{thm:large}
now follows also for $nt^2\le3$.

It remains to consider $8/9\le t<1$ and the region
\eqref{eq:finite-range}. In Section~\ref{sec:ray} we treat
the former range for every $d\ge3$.


\section{The first derivative near a ray in every dimension
\texorpdfstring{$d\ge3$}{d at least 3}}\label{sec:ray}

As $t=\cos(2\alpha)$ increases to $1$, the half-opening angle $\alpha$
decreases to zero and the circular cone $K_\alpha$ approaches a ray.
For every $d\ge3$ and $2<p\le5$, we will prove that the absolute
central moment $\Mom(t)$ decreases strictly as $t$ increases from
$27/32$ to $1$. This includes every $2<p<3$. For each fixed $p$
in this interval, \eqref{eq:odd-curvature} and \eqref{eq:at-zero}
show that $t\mapsto\Mom(t)$ has a strict local minimum at $t=0$
in all sufficiently large odd dimensions.

\begin{theorem}\label{thm:ray}
Let $d\ge3$, $2<p\le5$ and $27/32\le t<1$. Then
\begin{equation}\label{eq:ray}
 \boxed{\displaystyle
 \mathcal D(t)=-\frac{\Mom'(t)}{np(p-1)}
    >\left(t-\frac{27}{32}\right)H(t).}
\end{equation}
In particular,
\begin{equation}\label{eq:ray-cut}
 \mathcal D(t)>\frac1{20}\,tH(t)
 \qquad\left(\frac89\le t<1\right).
\end{equation}
\end{theorem}

Indeed, for $8/9\le t<1$ we have
\[
 t-\frac{27}{32}=t\left(1-\frac{27}{32t}\right)
 \ge t\left(1-\frac{27/32}{8/9}\right)
 =\frac{13}{256}\,t>\frac1{20}\,t .
\]
Thus \eqref{eq:ray} implies \eqref{eq:ray-cut}. In particular, we
obtain \eqref{eq:relative-goal} with $\kappa_2=1/20$ and hence
\eqref{eq:derivative-bound} for $d\ge3$, $3\le p\le5$ and $8/9\le t<1$.

\medskip
\noindent\textit{The size of the correction at index $0$.}
Recall the notation
\[
 n=\frac{d-2}{2},\qquad u=\frac{1-t}{2},\qquad v=\frac{1+t}{2},
 \qquad s=1-t^2=4uv,\qquad a=p-2 .
\]
By \eqref{eq:derivative} and \eqref{eq:R-definition},
\begin{equation}\label{eq:ray-decomposition}
 \mathcal D=tH-J+R,\qquad
 R=\rho_0\bigl(g(X_0)-G\bigr)+\rho_d\bigl(g(X_d)-G\bigr).
\end{equation}
In Section~\ref{sec:large} we bounded the possible loss due to $R$
separately. To see the difficulty with this approach near a ray, fix
$d$ and $p$. We claim that
\begin{equation}\label{eq:ray-R-limit}
 \lim_{t\uparrow1}\frac{R(t)}{H(t)}=-\frac{2}{1+3^{p-1}} .
\end{equation}

Indeed, at $t=1$ the probabilities at $0$ and $1$ are both $1/2$.
Hence $\mu(t)\to1/2$ and, by \eqref{eq:G-definition},
$G(t)\to\bigl(g(-1/2)+g(1/2)\bigr)/2=0$, since
$g(x)=x|x|^a/(a+1)$ is odd. By \eqref{eq:c-definition}, $c_0\to\infty$
while $c_1,\ldots,c_{d-2}$ remain bounded. Since $\rho_0=vc_0-q_0$
and $\rho_d=uc_{d-2}-q_d$, it follows that $\rho_0/c_0\to1$ and
$\rho_d\to0$. Using $X_0=-\mu$ and $x_0=1-\mu$ in
\eqref{eq:ray-decomposition} and \eqref{eq:H-definition} gives
\[
 \frac R{c_0}\longrightarrow -\frac{(1/2)^{a+1}}{a+1},
 \qquad
 \frac H{c_0}\longrightarrow A(1/2)
  =\frac{(1/2)^{a+1}+(3/2)^{a+1}}{2(a+1)} .
\]
Taking the ratio proves \eqref{eq:ray-R-limit}.

Thus $R$ can have the same order of magnitude as $tH$. We will
express $tH-J$ and $R$ as sums of integrals over the same unit
intervals. On each interval we will combine their contributions
before estimating the sum. This approach also explains the larger
range of exponents in Theorem~\ref{thm:ray}. The comparison on each
interval works for every $0<a\le3$, including $0<a<1$ where
$x\mapsto |x|^a$ fails to be convex.

\subsection{A representation of the first derivative as a sum of
integrals over unit intervals}\label{subsec:ray-units}

Recall that $X_k=k-\mu(t)$, $x_j=X_{j+1}$ and $q_k=\PP\{V_t=k\}$.
Write
\begin{equation}\label{eq:ray-tails}
 T_i:=\PP\{V_t\ge i\}=\sum_{\ell=i}^d q_\ell\qquad(1\le i\le d).
\end{equation}
The integrals defining $H$ and $J$ are over intervals of length two,
with endpoints $X_j$ and $X_{j+2}$. The interval $[X_k,X_{k+1}]$
occurs in at most two of them, as shown in Figure~\ref{fig:ray-split}.
Its weight in $H$ is
\begin{equation}\label{eq:ray-weight}
 w_k:=\frac{c_{k-1}+c_k}{2}\qquad(0\le k\le d-1).
\end{equation}
Here $c_{-1}=c_{d-1}=0$ as in \eqref{eq:c-definition}. Each $w_k$
is positive, including $w_0=c_0/2$ and $w_{d-1}=c_{d-2}/2$.

\begin{proposition}\label{prop:ray-units}
Let $d\ge3$, $p>2$, $a=p-2$ and $-1<t<1$. For $0\le k\le d-1$ put
\begin{equation}\label{eq:ray-theta}
 \theta_k:=t+
 \frac{c_k-2\rho_0T_{k+1}+2\rho_d(1-T_{k+1})}{c_{k-1}+c_k}.
\end{equation}
Then
\begin{align}
 H(t)&=\sum_{k=0}^{d-1}w_k\int_0^1 |X_k+y|^a\dd y,
 \label{eq:ray-H}\\
 \mathcal D(t)&=\sum_{k=0}^{d-1}w_k
       \int_0^1 |X_k+y|^a(\theta_k-y)\dd y .
 \label{eq:ray-D}
\end{align}
\end{proposition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.12cm,y=1cm,
 every node/.style={font=\small,inner sep=2pt},
 guide/.style={black!45,densely dashed,line width=.42pt}]
 \fill[curveink!9] (1,-.06) rectangle (2,1.97);
 \foreach \k/\idx in {0/{k-1},1/{k},2/{k+1},3/{k+2}}{
    \draw[guide] (\k,.05)--(\k,2.01);
    \node[above] at (\k,2.01) {$X_{\idx}$};
 }
 \draw[black!75,line width=.55pt] (0,0)--(3,0);
 \foreach \k in {0,1,2,3} \fill (\k,0) circle(1.35pt);
 \draw[curveink,line width=1.1pt] (0,1.37)--(2,1.37);
 \foreach \k in {0,1,2} \fill[curveink] (\k,1.37) circle(1.55pt);
 \draw[ruleink,line width=1.1pt] (1,.62)--(3,.62);
 \foreach \k in {1,2,3} \fill[ruleink] (\k,.62) circle(1.55pt);
 \node[curveink,left] at (-.08,1.37) {$j=k-1$};
 \node[ruleink,left] at (-.08,.62) {$j=k$};
 \node[curveink,above] at (1.5,1.37) {$z=y$};
 \node[ruleink,above] at (1.5,.62) {$z=y-1$};
 \node[curveink,right] at (3.08,1.37) {$c_{k-1}/2$};
 \node[ruleink,right] at (3.08,.62) {$c_k/2$};
 \node[below] at (1.5,-.05) {$X_k+y,\quad 0\le y\le1$};
\end{tikzpicture}
\caption{The two intervals contributing to $[X_k,X_{k+1}]$ for
$1\le k\le d-2$. In each row $z$ is measured from the midpoint
$x_j$. The same point in the shaded interval has different
coordinates $z$ in the two rows.}
\label{fig:ray-split}
\end{figure}

\begin{proof}
\textit{The contributions of $H$ and $J$.}
By \eqref{eq:A-definition}--\eqref{eq:J-definition},
\[
 tH-J=\sum_{j=0}^{d-2}\frac{c_j}{2}
        \int_{-1}^1(t-z)f(x_j+z)\dd z,\qquad f(x)=|x|^a.
\]
To obtain $H$ alone, replace $t-z$ by $1$. Split each integral at
$z=0$. On $[X_k,X_{k+1}]$, write the argument of $f$ as $X_k+y$.
If $k\ge1$, the term with $j=k-1$ has $x_j=X_k$, so $z=y$.
If $k\le d-2$, the term with $j=k$ has $x_j=X_{k+1}$, so $z=y-1$.
With $c_{-1}=c_{d-1}=0$, the coefficient of $f(X_k+y)$ in $tH-J$ is
\begin{equation}\label{eq:ray-HJ-weight}
 \frac{c_{k-1}}2(t-y)+\frac{c_k}2(t+1-y)
       =w_k(t-y)+\frac{c_k}2 .
\end{equation}
The same calculation for $H$ gives $w_k$, proving \eqref{eq:ray-H}.

\noindent\textit{The contribution of $R$.}
Since $g'=f$, the integrals in \eqref{eq:ray-H} are the increments
of $g$ between consecutive points. Write
\begin{equation}\label{eq:ray-increment}
 I_k:=\int_0^1 |X_k+y|^a\dd y=g(X_{k+1})-g(X_k)>0.
\end{equation}
For each $\ell$, the difference $g(X_\ell)-g(X_0)$ contains $I_k$
exactly when $\ell\ge k+1$. Averaging with the probabilities $q_\ell$
gives
\begin{align}
 G-g(X_0)
 &=\sum_{\ell=0}^d q_\ell\sum_{k=0}^{\ell-1}I_k
   =\sum_{k=0}^{d-1}T_{k+1}I_k,\label{eq:ray-G-left}\\
 g(X_d)-G
 &=\sum_{\ell=0}^d q_\ell\sum_{k=\ell}^{d-1}I_k
   =\sum_{k=0}^{d-1}(1-T_{k+1})I_k .\label{eq:ray-G-right}
\end{align}
In the second line $I_k$ occurs exactly when $\ell\le k$. Empty
sums are zero. Substituting into \eqref{eq:ray-decomposition} gives
\[
 R=\sum_{k=0}^{d-1}
       \bigl(-\rho_0 T_{k+1}+\rho_d(1-T_{k+1})\bigr)I_k .
\]
Thus on the $k$th interval the total coefficient of $f(X_k+y)$ in
$\mathcal D$ is, by \eqref{eq:ray-HJ-weight},
\[
 w_k(t-y)+\frac{c_k}2-\rho_0T_{k+1}+\rho_d(1-T_{k+1})
   =w_k(\theta_k-y).
\]
This proves \eqref{eq:ray-D}.
\end{proof}

\noindent\textit{Reduction to a separate inequality on each interval.}
The factor $\theta_k-y$ in \eqref{eq:ray-D} may change sign as $y$
runs from $0$ to $1$. Its integral against $|X_k+y|^a$ depends on
the mean of $y$ with this weight. For $a>0$ and $x\in\R$ define
\begin{equation}\label{eq:ray-beta}
 \beta_a(x):=
 \frac{\displaystyle\int_0^1 y|x+y|^a\dd y}
      {\displaystyle\int_0^1 |x+y|^a\dd y}.
\end{equation}
The denominator is positive, since $|x+y|^a$ vanishes at most at
one point of $[0,1]$. Thus the $k$th summand in \eqref{eq:ray-D}
is $w_k I_k\bigl(\theta_k-\beta_a(X_k)\bigr)$. By \eqref{eq:ray-H},
\begin{equation}\label{eq:ray-average}
 \boxed{\displaystyle
 \frac{\mathcal D(t)}{H(t)}
     =\sum_{k=0}^{d-1}\frac{w_k I_k}{H(t)}
                       \bigl(\theta_k-\beta_a(X_k)\bigr).}
\end{equation}
The weights $w_k I_k/H(t)$ are positive and sum to one. Thus to
prove \eqref{eq:ray} it suffices to show that
\begin{equation}\label{eq:ray-target}
 \theta_k-\beta_a(X_k)>t-\frac{27}{32}
                    \qquad(0\le k\le d-1).
\end{equation}

For $k\le d-2$ we will prove $\theta_k\ge t$ by comparing
$T_{k+1}$ with $c_k$. On the last interval $c_{d-1}=0$, and we
will need to allow for a possible loss in the lower bound for
$\theta_{d-1}$. We will compensate for this loss by using
$X_{d-1}>9/10$ to obtain a better upper bound for $\beta_a(X_{d-1})$
when $t\ge27/32$.

\subsection{Two inequalities for the endpoint probabilities}
\label{subsec:ray-endpoints}

To obtain $\theta_k\ge t$ in \eqref{eq:ray-theta}, it suffices to
bound $2\rho_0T_{k+1}$ by $c_k$. We first consider $k=0$, where
$T_1=1-q_0$. We will also need an upper bound for
$T_d=q_d$ when we treat the last interval.

\begin{lemma}\label{lem:ray-endpoints}
For every $d\ge3$ and $-1<t<1$,
\begin{align}
 2\rho_0(1-q_0)&\le vc_0,\label{eq:ray-left}\\
 q_d&\le\frac{2n}{2n+1}\,uc_{d-2}.\label{eq:ray-right}
\end{align}
\end{lemma}

\begin{proof}
Both estimates will follow by comparing derivatives. By
\eqref{eq:q-difference} and \eqref{eq:rho-prime}, we have
$q_0'=nc_0/2$, $q_d'=-nc_{d-2}/2$, $s\rho_0'=vc_0$ and
$s\rho_d'=-uc_{d-2}$. Recalling that $s=4uv$, we obtain
\begin{equation}\label{eq:ray-end-derivatives}
 q_0'=2nu\,\rho_0',\qquad q_d'=2nv\,\rho_d'.
\end{equation}

\noindent\textit{The probability at zero.}
Since $vc_0=q_0+\rho_0$ and $q_0(t)<q_0(1)=1/2$,
\eqref{eq:ray-left} is equivalent to
\begin{equation}\label{eq:ray-quotient}
 \rho_0\le\frac{q_0}{1-2q_0}.
\end{equation}
The advantage of this form is that
\[
 \left(\frac{q_0}{1-2q_0}\right)'
 =\frac{q_0'}{(1-2q_0)^2}
 =\frac{2nu}{(1-2q_0)^2}\,\rho_0'.
\]
Since $\rho_0'>0$, the derivative on the right of
\eqref{eq:ray-quotient} is at least the derivative on the left
provided $1-2q_0\le\sqrt{2nu}$.

To check this, first observe that
\begin{equation}\label{eq:ray-C}
 C_n\le\sqrt{n/2}\qquad(n=(d-2)/2,\ d\ge3).
\end{equation}
For $d=3$ we have $C_{1/2}=1/2$ by \eqref{eq:cap-constant}.
For $d\ge4$ we have $n\ge1$, so \eqref{eq:cap-constant-bound}
gives $C_n^2\le(n+1/2)/\pi\le3n/(2\pi)<n/2$.
By \eqref{eq:q-caps}, $q_0$ is the integral of $C_n\sin^{2n}z$
from $0$ to $\pi/2-\alpha$, where $\alpha=\tfrac12\arccos t$.
The integral up to $\pi/2$ equals $1/2$. Substituting $y=\cos z$
and using $\sin\alpha=\sqrt u$ yields
\begin{align*}
 1-2q_0&=2C_n\int_{\pi/2-\alpha}^{\pi/2}\sin^{2n}z\dd z\\
 &=2C_n\int_0^{\sqrt u}(1-y^2)^{n-1/2}\dd y
 \le 2C_n\sqrt u\le\sqrt{2nu}.
\end{align*}
Here $n-1/2\ge0$. Both sides of \eqref{eq:ray-quotient} tend to
zero as $t\downarrow-1$ by \eqref{eq:q-caps}, \eqref{eq:b-ends}
and \eqref{eq:rho-bounds}. The derivative comparison therefore
proves \eqref{eq:ray-quotient} and hence \eqref{eq:ray-left}.

\medskip
\noindent\textit{The probability at $d$.}
By \eqref{eq:ray-end-derivatives} and $\rho_d'<0$,
\[
 -q_d'=2nv(-\rho_d')\le2n(-\rho_d').
\]
Both $q_d$ and $\rho_d$ tend to zero as $t\uparrow1$ by
\eqref{eq:q-reflection} and \eqref{eq:S-corrections}.
Integrating from $t$ to $1$ gives
\[
 q_d(t)=\int_t^1(-q_d'(y))\dd y
 \le 2n\int_t^1(-\rho_d'(y))\dd y
 =2n\rho_d(t)=2n(uc_{d-2}-q_d).
\]
Rearranging gives \eqref{eq:ray-right}.
\end{proof}

\subsection{A comparison between tail probabilities and the
coefficients \texorpdfstring{$c_k$}{c(k)}}\label{subsec:ray-tails}

The next result allows us to use the estimate for $T_1$ in
\eqref{eq:ray-left} to control all the tails $T_{k+1}$ with
$k\le d-2$.

\begin{proposition}\label{prop:ray-tails}
For every $d\ge3$, $-1<t<1$ and $0\le k\le d-2$,
\begin{equation}\label{eq:ray-tail-ratio}
 \frac{T_{k+1}}{c_k}\le\frac{T_1}{c_0}.
\end{equation}
Consequently,
\begin{equation}\label{eq:ray-interior}
 2\rho_0T_{k+1}\le vc_k,\qquad
 \theta_k\ge t+u\frac{c_k}{c_{k-1}+c_k}\ge t .
\end{equation}
\end{proposition}

\begin{proof}
For $k=0$ we have equality in \eqref{eq:ray-tail-ratio}.
Fix $1\le k\le d-2$. We will compare the probabilities in the two
tails one by one, starting at the same distance $j$ from $k$ and $0$,
respectively. We claim that
\begin{equation}\label{eq:ray-term}
 \frac{q_{k+j}}{c_k}\le\frac{q_j}{c_0}
                  \qquad(1\le j\le d-k).
\end{equation}

\noindent\textit{The terms with $j\ge2$.}
The sequence $c_0,\ldots,c_{d-2}$ is log-concave. Indeed, the
logarithm of the right-hand side of \eqref{eq:c-definition}, viewed
as a function of a real index in $[0,d-2]$, is an affine function
minus two convex functions, by convexity of $\log\Gamma$.
Thus the ratios $c_{i+1}/c_i$ are nonincreasing in $i$. For
$1\le\ell\le d-2-k$ it follows that
\begin{equation}\label{eq:ray-c-ratio}
 \frac{c_{k+\ell}}{c_k}
 =\prod_{i=0}^{\ell-1}\frac{c_{k+i+1}}{c_{k+i}}
 \le\prod_{i=0}^{\ell-1}\frac{c_{i+1}}{c_i}
 =\frac{c_\ell}{c_0}.
\end{equation}
For $\ell=0$ both ratios in \eqref{eq:ray-c-ratio} equal one.
For $k+\ell>d-2$ the inequality holds because $c_{k+\ell}=0$.
Apply it with $\ell=j$ and $\ell=j-2$. By \eqref{eq:q-combination} and \eqref{eq:rho-ends},
\[
 \frac{q_{k+j}}{c_k}
 \le v\frac{c_{k+j}}{c_k}+u\frac{c_{k+j-2}}{c_k}
 \le\frac{vc_j+uc_{j-2}}{c_0}=\frac{q_j}{c_0}.
\]
The first inequality includes $k+j=d$, since $\rho_d>0$.
The last equality uses $j\le d-k\le d-1$.

\smallskip
\noindent\textit{The first term, $j=1$.}
Here $j-2=-1$, so we compare the probabilities directly. Dividing
\eqref{eq:q-interior} by \eqref{eq:c-definition} gives
\begin{equation}\label{eq:ray-first-term}
 \frac{q_{k+1}}{c_k}
 =n\sqrt{uv}\,\psi\left(\frac{k+1}{2}\right)
              \psi\left(\frac{d-k-1}{2}\right),\qquad
 \psi(x)=\frac{\Gamma(x)}{\Gamma(x+1/2)} .
\end{equation}
To see that $\log\psi$ is convex, write the beta integral as
\[
 \psi(x)=\int_0^1 y^{x-1}\dd\nu(y),\qquad
 \dd\nu(y)=\frac{\dd y}{\sqrt{\pi(1-y)}} .
\]
For $x,z>0$ and $0<\lambda<1$, H\"older's inequality gives
\[
 \psi((1-\lambda)x+\lambda z)
 =\int_0^1(y^{x-1})^{1-\lambda}(y^{z-1})^\lambda\dd\nu(y)
 \le\psi(x)^{1-\lambda}\psi(z)^\lambda .
\]
Thus the logarithm of the right-hand
side of \eqref{eq:ray-first-term} is convex in $k$ on $[0,d-2]$.
Its endpoint values coincide by symmetry under $k\mapsto d-2-k$.
Its value at every interior point is therefore at most its value
at zero, proving \eqref{eq:ray-term} for $j=1$.

Summing \eqref{eq:ray-term} gives \eqref{eq:ray-tail-ratio}, since
$\sum_{j=1}^{d-k}q_j\le T_1$. Now
$2\rho_0T_{k+1}\le (c_k/c_0)2\rho_0 T_1\le vc_k$ by
\eqref{eq:ray-left}. In \eqref{eq:ray-theta} use
$c_k-vc_k=uc_k$ and $2\rho_d(1-T_{k+1})\ge0$ to obtain the
bound for $\theta_k$ in \eqref{eq:ray-interior}.
\end{proof}

\subsection{An upper bound for a weighted mean on the unit interval}
\label{subsec:ray-beta}

We now turn to the second term on the left of \eqref{eq:ray-target}.
The following estimate is independent of the dimension. The variable
$x$ may be any real number.

\begin{lemma}\label{lem:ray-beta}
For every $0<a\le3$ and every $x\in\R$,
\begin{equation}\label{eq:ray-beta-all}
 \boxed{\displaystyle
 \beta_a(x)=
 \frac{\displaystyle\int_0^1 y|x+y|^a\dd y}
      {\displaystyle\int_0^1 |x+y|^a\dd y}
 <\frac{27}{32}.}
\end{equation}
Moreover,
\begin{equation}\label{eq:ray-beta-last}
 \beta_a(x)<\frac23\qquad\text{for }x\ge\frac9{10}.
\end{equation}
\end{lemma}

The position of the zero of $x+y$ relative to $[0,1]$ determines
which part of the interval receives the greatest weight. The case
requiring the most care is $-1/2<x<0$, when this zero lies in the
left half of the interval. Figure~\ref{fig:ray-beta} illustrates how
close $\beta_3(x)$ comes to $27/32$ in this case.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.12cm,y=5cm,
 every node/.style={font=\small,inner sep=2pt},
 ax/.style={black!75,line width=.45pt},
 gd/.style={black!45,densely dashed,line width=.4pt},
 bound/.style={black!80,dash pattern=on 4pt off 2pt,line width=.62pt},
 first/.style={black!68,line width=.78pt},
 second/.style={ruleink,line width=.9pt},
 third/.style={curveink,line width=1.08pt}]
 \fill[curveink!6] (-.5,.1) rectangle (0,.902);
 \draw[ax] (-1.20,.91)--(-1.20,.1)--(1.30,.1) node[right] {$x$};
 \draw[gd] (-1.2,.5)--(1.04,.5) (-.5,.1)--(-.5,.905) (0,.1)--(0,.902);
 \draw[bound] (-1.2,.84375)--(1.05,.84375);
 \node[left] at (-1.2,.84375) {$27/32$};
 \node[left] at (-1.2,.5) {$1/2$};
 \foreach \pos/\lab in {-1/{-1},-.5/{-1/2},0/0,.5/{1/2},1/1}{
   \draw[ax] (\pos,.1)--(\pos,.082);
   \node[below] at (\pos,.082) {$\lab$};
 }
 \foreach \pow/\sty in {1/first,2/second,3/third}{
  \draw[\sty] plot[domain=-1.2:1,samples=133,variable=\xx]
  (\xx,{(\pow+1)/(\pow+2)*
   ((abs(1+\xx))^(\pow+2)-(abs(\xx))^(\pow+2))/
   ((1+\xx)*(abs(1+\xx))^\pow-\xx*(abs(\xx))^\pow)-\xx});
 }
 \draw[first] (1,.555556)--(1.103,.49) node[right] {$\beta_1$};
 \draw[second] (1,.607143)--(1.103,.607143) node[right] {$\beta_2$};
 \draw[third] (1,.653333)--(1.103,.724) node[right] {$\beta_3$};
 \fill (-.5,.5) circle(1.2pt);
 \begin{scope}[xshift=6.14cm,yshift=.50cm,x=1.03cm,y=1.15cm]
   \draw[ax] (0,3.54)--(0,0)--(4.12,0) node[right] {$x$};
   \draw[gd] (0,1)--(4,1) (0,2)--(4,2) (2,0)--(2,2);
   \draw[bound] (0,2.75)--(4,2.75);
   \node[left] at (0,2.75) {$27/32$};
   \node[left] at (0,2) {$0.840$};
   \node[left] at (0,1) {$0.835$};
   \node[left] at (0,0) {$0.830$};
   \foreach \pos/\lab in {0/{-0.30},2/{-0.25},4/{-0.20}}{
     \draw[ax] (\pos,0)--(\pos,-.079);
     \node[below] at (\pos,-.079) {$\lab$};
   }
   \draw[third] plot[smooth] coordinates {
     (0,.778405) (.25,1.100666) (.5,1.367921) (.75,1.584662)
     (1,1.755107) (1.25,1.883194) (1.5,1.972599) (1.75,2.026738)
     (2,2.048780) (2.25,2.041657) (2.5,2.008077) (2.75,1.950534)
     (3,1.871325) (3.25,1.772558) (3.5,1.656166) (3.75,1.523918)
     (4,1.377432)};
   \node[curveink,above] at (3.43,2.025) {$\beta_3$};
   \node at (2,3.32) {Detail near $x=-1/4$};
 \end{scope}
\end{tikzpicture}
\caption{The weighted mean \eqref{eq:ray-beta} for $a=1,2,3$. The shaded
strip on the left is $-1/2<x<0$. The right panel shows $\beta_3$
on a smaller interval with an enlarged vertical scale. The upper
dashed line in each panel is the bound in \eqref{eq:ray-beta-all}.}
\label{fig:ray-beta}
\end{figure}

\begin{proof}
\textit{The case $x\le-1/2$.}
For $0\le y\le1/2$ we have
\[
 |x+y|^2-|x+1-y|^2=(2y-1)(2x+1)\ge0 .
\]
Thus $y$ receives at least as much weight as $1-y$. Pairing these
two points gives
\[
 \int_0^1 (y-1/2)|x+y|^a\dd y
 =\int_0^{1/2}(y-1/2)
     \bigl(|x+y|^a-|x+1-y|^a\bigr)\dd y\le0 .
\]
Dividing by the denominator in \eqref{eq:ray-beta} gives
$\beta_a(x)\le1/2$.

\medskip
\noindent\textit{A comparison of two weighted means.}
We will use the following observation for $x\ge0$. Let $w$ be a
positive integrable weight on $(0,1)$ with mean
$b=\int_0^1 yw(y)\dd y/\int_0^1 w(y)\dd y$. If $L$ is positive
and nondecreasing and $Lw$ is integrable, then
\[
 \int_0^1(y-b)L(y)w(y)\dd y
 =\int_0^1(y-b)\bigl(L(y)-L(b)\bigr)w(y)\dd y\ge0 .
\]
Thus changing the weight from $w$ to $Lw$ increases the mean or
leaves it unchanged. If $L$ is nonincreasing, the inequality is
reversed.

\noindent\textit{The case $x\ge0$.}
For fixed $x$, increasing the exponent from $a$ to $3$ multiplies the
weight on $(0,1)$ by $(x+y)^{3-a}$, a nondecreasing function of $y$.
Thus $\beta_a(x)\le\beta_3(x)$. For $0\le x_1<x_2$, changing $x_1$
to $x_2$ at exponent $3$ multiplies the weight by
\[
 \left(\frac{x_2+y}{x_1+y}\right)^3
 =\left(1+\frac{x_2-x_1}{x_1+y}\right)^3 ,
\]
which is decreasing in $y$. This proves that $\beta_3$ is
nonincreasing on $[0,\infty)$. Integrating the two polynomials
$y(x+y)^3$ and $(x+y)^3$ gives
\begin{equation}\label{eq:ray-beta-positive}
 \beta_3(x)=
 \frac{10x^3+20x^2+15x+4}{20x^3+30x^2+20x+5}\qquad(x\ge0).
\end{equation}
Consequently $\beta_a(x)\le\beta_3(0)=4/5<27/32$ for $x\ge0$,
and for $x\ge9/10$ we have
\[
 \beta_a(x)\le\beta_3(9/10)=\frac{4099}{6188}<\frac23.
\]
This proves \eqref{eq:ray-beta-last}.

\medskip
\noindent\textit{The case $-1/2<x<0$.}
Write $x=-h$ with $0<h<1/2$. To compute the mean relative to the
point $h$, write $y=h+(y-h)$ in the numerator of \eqref{eq:ray-beta}.
Splitting at $y=h$ gives
\begin{align*}
 \int_0^1|y-h|^a\dd y
  &=\frac{(1-h)^{a+1}+h^{a+1}}{a+1},\\
 \int_0^1(y-h)|y-h|^a\dd y
  &=\frac{(1-h)^{a+2}-h^{a+2}}{a+2}.
\end{align*}
Put $r=h/(1-h)\in(0,1)$. Dividing the second integral by the first
and adding $h$ yields
\begin{equation}\label{eq:ray-beta-negative}
 \beta_a(-h)=h+\frac{a+1}{a+2}(1-h)
                        \frac{1-r^{a+2}}{1+r^{a+1}} .
\end{equation}
The factors $(a+1)/(a+2)$ and $1-r^{a+2}$ increase with $a$,
and the positive denominator $1+r^{a+1}$ decreases. Hence again
$\beta_a(-h)\le\beta_3(-h)$. Since $h=r/(1+r)$, we get
\begin{align*}
 \beta_3(-h)
 &=h+\frac45(1-h)\frac{1-r^5}{1+r^4}
  =\frac45+\frac h5-\frac45\frac{r^4}{1+r^4}.
\end{align*}
Subtracting this expression from $27/32$ gives
\begin{equation}\label{eq:ray-gap}
 \frac{27}{32}-\beta_3(-h)
 =\frac{7-25r+(135+103r)r^4}{160(1+r)(1+r^4)} .
\end{equation}
To see that the numerator is positive, it suffices to bound the
linear term $25r$ by the sum of the constant term and the term of
degree four. By the arithmetic--geometric mean inequality,
\[
 7+135r^4=\frac73+\frac73+\frac73+135r^4
 \ge4(5\cdot7^3)^{1/4}r>25r ,
\]
since $4^4\cdot5\cdot7^3=439040>390625=25^4$ and $r>0$.
This proves \eqref{eq:ray-beta-all} in the remaining case.
\end{proof}

\subsection{The last interval and the proof of Theorem~\ref{thm:ray}}
\label{subsec:ray-last}

\begin{proof}[Proof of Theorem~\ref{thm:ray}]
Let $d\ge3$, $2<p\le5$ and $27/32\le t<1$. Then $0<a\le3$.
For $0\le k\le d-2$, \eqref{eq:ray-interior} and
\eqref{eq:ray-beta-all} give
\[
 \theta_k-\beta_a(X_k)\ge t-\beta_a(X_k)>t-\frac{27}{32}.
\]
It remains to prove \eqref{eq:ray-target} for $k=d-1$.

\medskip
\noindent\textit{The location of the last interval.}
By \eqref{eq:eta-bound}, $\mu\le1+n(1-t)$. As $d=2n+2$ and
$n\ge1/2$, the left endpoint satisfies
\[
 X_{d-1}=d-1-\mu\ge n(1+t)
 \ge\frac12\left(1+\frac{27}{32}\right)=\frac{59}{64}>\frac9{10}.
\]
Thus we can use the stronger estimate \eqref{eq:ray-beta-last},
which gives $\beta_a(X_{d-1})<2/3$.

\medskip
\noindent\textit{The coefficient on the last interval.}
Here $c_{d-1}=0$ and $T_d=q_d$. By \eqref{eq:ray-theta},
\[
 t-\theta_{d-1}
 =\frac{2\rho_0q_d-2\rho_d(1-q_d)}{c_{d-2}}
 \le\frac{2\rho_0q_d}{c_{d-2}}.
\]
We apply \eqref{eq:ray-right} to $q_d$ and use
$\rho_0\le b_0=C_n v^{n+1}/(n\sqrt s)$ from \eqref{eq:rho-bounds}
and \eqref{eq:b-ends}. Since $s=4uv$, we obtain
\begin{align*}
 t-\theta_{d-1}
 &\le \frac{4nu}{2n+1}\,\rho_0
 \le \frac{4nu}{2n+1}\,\frac{C_n v^{n+1}}{n\sqrt{4uv}}
 =\frac{C_n v^{n+1/2}}{n+1/2}\sqrt u\\
 &\le \frac{\sqrt{n/2}}{n+1/2}\sqrt u
 \le \frac{\sqrt u}{2}<\frac16 .
\end{align*}
Here we used \eqref{eq:ray-C}, $v\le1$, $n+1/2\ge\sqrt{2n}$ and
$u=(1-t)/2\le5/64<1/9$. It follows that
\[
 \theta_{d-1}-\beta_a(X_{d-1})
 >t-\frac16-\frac23=t-\frac56>t-\frac{27}{32}.
\]
We have proved \eqref{eq:ray-target} on every interval. Taking the
weighted average in \eqref{eq:ray-average} now proves \eqref{eq:ray}.
\end{proof}

For $2<p<3$ we can combine the behavior near a ray with the behavior
near the Lorentz cone established in Section~\ref{sec:curvature}.

\begin{corollary}\label{cor:ray-maximizers}
Fix $2<p<3$. In every sufficiently large odd dimension $d$, every
angle $\alpha\in[0,\pi/2]$ maximizing $M_p(K_\alpha)$ satisfies
\begin{equation}\label{eq:ray-maximizers}
 \boxed{\displaystyle 0<|\cos(2\alpha)|<\frac{27}{32}.}
\end{equation}
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:curvature-remainder} and $E_a>0$, we have
$\Mom''(0)>0$ for all sufficiently large odd $d$, since $p/2<3/2$.
Thus $t=0$ is a strict local minimum by \eqref{eq:evenness}.
By \eqref{eq:ray}, $\Mom'(t)<0$ for $27/32\le t<1$.
Strict decrease and continuity exclude $27/32<t\le1$ from the
maximizers. The derivative at $27/32$ is strictly negative, so a
small move to the left increases the moment there. By evenness we
can also exclude $-1\le t\le-27/32$. Now use $t=\cos(2\alpha)$.
\end{proof}

By \eqref{eq:reduce} and \eqref{eq:evenness}, at least one pair of
distinct complementary angles attains the maximum in
Corollary~\ref{cor:ray-maximizers}. The argument does not establish
uniqueness of the pair.

For $3\le p\le5$, Theorems~\ref{thm:large} and~\ref{thm:ray}
leave only the region \eqref{eq:finite-range} to be treated in
Section~\ref{sec:verification}.


\section{The first derivative in dimensions
\texorpdfstring{$3\le d\le201$}{3 to 201}}\label{sec:verification}

\begin{theorem}\label{thm:finite}
Let $3\le d\le201$, $3\le p\le5$ and $0\le t\le8/9$. Then
\begin{equation}\label{eq:finite}
 \boxed{\displaystyle
 \mathcal D(t)=-\frac{\Mom'(t)}{np(p-1)}
                 \ge\frac1{20}\,tH(t).}
\end{equation}
\end{theorem}

The estimate in \eqref{eq:finite} extends \eqref{eq:large} to the
remaining dimensions $d\ge3$. Together with \eqref{eq:ray-cut} and
Proposition~\ref{prop:plane-monotonicity} these estimates will
complete the proof of Theorem~\ref{thm:monotonicity}. Recall that
\[
 n=\frac{d-2}{2},\qquad a=p-2,\qquad t=\cos(2\alpha).
\]
We give a computer-assisted proof. For each of the $199$ dimensions
we subdivide the rectangle $[0,8/9]\times[1,3]$ in the $(t,a)$-plane
into smaller closed rectangles. How can we prove an inequality at
\emph{every point} of such a rectangle by finitely many comparisons
of integers?

We treat the two variables in different ways. For $t$ in a given
interval $I$ we use monotonicity to obtain a lower bound that depends
only on $a$. We then express this bound, up to a positive factor,
as a difference of two convex functions of $a$. This allows us to
verify positivity on an interval of exponents using only values at
its two endpoints and its midpoint.

\subsection{Two sufficient conditions for the derivative bound}
\label{subsec:finite-tests}

Fix $d$ and a closed interval $I\subseteq[0,8/9]$ of positive length.
In the next two conditions we keep $a$ fixed. We suppress the dependence
of $\mathcal D,H,J,R$ on $d$ and $a$.

\medskip
\noindent\textit{Intervals with positive left endpoint.}
By \eqref{eq:derivative}, subtracting $tH(t)/20$ from $\mathcal D(t)$
gives the expression on the left of the inequality
\begin{equation}\label{eq:finite-away}
 E(t):=\frac{19}{20}tH(t)-J(t)+R(t)>0
 \qquad(t\in I).
\end{equation}
This is the inequality we verify if $0\notin I$.

\medskip
\noindent\textit{Intervals with left endpoint zero.}
By \eqref{eq:reflection-HJR}, $E(0)=\mathcal D(0)=0$. Hence no
strictly positive lower bound in \eqref{eq:finite-away} is possible
on $I=[0,b]$. Instead we verify
\begin{equation}\label{eq:finite-near}
 E_0(x,y):=\mathcal D'(x)-\frac1{20}H(y)>0
 \qquad(x,y\in I).
\end{equation}
The two arguments $x$ and $y$ vary \emph{independently}, with the
same exponent $a$. Indeed, given $t\in(0,b]$, keep $y=t$ fixed
and integrate in $x$ to obtain
\begin{equation}\label{eq:finite-integrate}
 \mathcal D(t)=\int_0^t\mathcal D'(x)\dd x
 >\frac1{20}\int_0^t H(t)\dd x=\frac1{20}\,tH(t).
\end{equation}
Checking only $x=y$ would give an integral of $H(x)$ in place of
$tH(t)$. The use of two arguments also allows us to avoid any
estimate of $H'$.

To see why \eqref{eq:finite-near} is a natural condition to try near
zero, observe that
\[
 \lim_{t\downarrow0}\frac{E(t)}t
   =\mathcal D'(0)-\frac1{20}H(0)=E_0(0,0).
\]
Here we used continuity of $H$ and differentiability of $\mathcal D$.
If this limit is positive for a fixed $a$, continuity of $E_0$
gives \eqref{eq:finite-near} for a sufficiently small $b>0$. The
verification below supplies an interval that works for all $a\in[1,3]$
in each dimension.

We derive the formula used to evaluate $\mathcal D'$ in
\eqref{eq:finite-near}. Recall from \eqref{eq:f-g-F} that
\[
 f(z)=|z|^a,\qquad g(z)=\frac{z|z|^a}{a+1},\qquad
 F(z)=\frac{z^2|z|^a}{(a+1)(a+2)}.
\]

\begin{lemma}\label{lem:finite-derivative}
For $d\ge3$, $p>2$ and $-1<t<1$ we have
\begin{equation}\label{eq:finite-derivative}
 \boxed{\displaystyle
 \mathcal D'=2nSH-nS^2\sum_{k=0}^d q_k f(X_k)
              -S'G-\frac1n\sum_{k=0}^d q_k''F(X_k).}
\end{equation}
Here all quantities depending on $t$ are evaluated at the same $t$.
\end{lemma}

\begin{proof}
Put $W(t)=\Mom(t)/(p(p-1))=\sum_{k=0}^d q_k F(X_k)$.
By \eqref{eq:mu-prime}, $X_k'=nS$ and $X_k''=nS'$.
Since $F'=g$ and $g'=f$, differentiation twice gives
\[
 W''=\sum_{k=0}^d q_k''F(X_k)+2nS\sum_{k=0}^d q_k'g(X_k)
      +n^2 S^2\sum_{k=0}^d q_k f(X_k)+nS'G.
\]
To evaluate the second sum, use \eqref{eq:sum-by-pairs} and
$x_j=X_{j+1}$. By \eqref{eq:A-definition},
\[
 \sum_{k=0}^d q_k'g(X_k)
 =\frac n2\sum_{j=0}^{d-2}c_j\bigl(g(x_j-1)-g(x_j+1)\bigr)
 =-n\sum_{j=0}^{d-2}c_j A(x_j)=-nH.
\]
Now $\mathcal D'=-W''/n$ proves \eqref{eq:finite-derivative}.
\end{proof}

For later use we list all summands in \eqref{eq:finite-away} and
\eqref{eq:finite-near}. Put $\rho_k=0$ for $1\le k\le d-1$ and
retain \eqref{eq:rho-ends} for $k=0,d$. Expand $G,H,J,R$ by
\eqref{eq:G-definition} and \eqref{eq:H-definition}--\eqref{eq:R-definition}.
Each row below means that the coefficient is multiplied by the
function value and summed over $0\le j\le d-2$ or $0\le k\le d$.
The second column specifies where to evaluate all quantities in the row.
\begingroup
\renewcommand{\arraystretch}{1.15}
\begin{equation}\label{eq:finite-rows}
\begin{array}{cccc}
\toprule
\text{Expression}&\text{Argument}&\text{Coefficient}&\text{Function value}\\
\midrule
 E&t&19t c_j/20&A(x_j)\\
  &t&-c_j&B(x_j)\\
  &t&\rho_k-(\rho_0+\rho_d)q_k&g(X_k)\\
\midrule
 E_0&x&2nS c_j&A(x_j)\\
  &x&-n S^2 q_k&f(X_k)\\
  &x&-S'q_k&g(X_k)\\
  &x&-q_k''/n&F(X_k)\\
  &y&-c_j/20&A(x_j)\\
\bottomrule
\end{array}
\end{equation}
\endgroup
For instance, the two rows for $E_0$ involving $A$ give the sum
\[
 \sum_{j=0}^{d-2}\left(
   2n S(x)c_j(x)A(X_{j+1}(x))
   -\frac{c_j(y)}{20}A(X_{j+1}(y))\right).
\]
Although the arguments $x$ and $y$ run through the same interval,
the two values of $A$ need not coincide.

\subsection{A sufficient condition for comparing two convex functions}
\label{subsec:finite-convex}

Suppose that, for every $a$ in an interval $[\ell,h]$, we have
bounded the expression under consideration from below by $P(a)-N(a)$,
where $P$ and $N$ are convex. Even if both endpoint differences are
positive, the difference can be negative in the interior. For example,
on $[1,3]$ take $P(a)=(a-2)^2$ and $N(a)=1/2$. How much can we infer from one additional value, namely that of $P$ at the
midpoint?

\begin{lemma}\label{lem:finite-convex}
Let $P,N:[\ell,h]\to\R$ be convex, where $\ell<h$, and let
$m=(\ell+h)/2$. For every $a\in[\ell,h]$,
\begin{equation}\label{eq:finite-convex}
 \boxed{\displaystyle
 P(a)-N(a)\ge 2P(m)-
 \max\bigl\{P(\ell)+N(h),\,P(h)+N(\ell)\bigr\}.}
\end{equation}
\end{lemma}

\begin{proof}
Reflect $a$ about $m$ by putting $b=\ell+h-a$. Write
\[
 P(a)-N(a)=\bigl(P(a)+P(b)\bigr)-\bigl(N(a)+P(b)\bigr).
\]
Since $(a+b)/2=m$, convexity gives $P(a)+P(b)\ge 2P(m)$.
The sum $N(a)+P(b)$ is a convex function of $a$, as $b$ is affine in $a$.
It is therefore at most the larger of its two endpoint values.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=4.25cm,y=1.09cm,>=stealth,font=\small]
 \fill[curveink!10] (1,5.5) rectangle (3,6);
 \draw[->] (.94,3.54)--(3.13,3.54) node[right] {$a$};
 \foreach \x/\lab in {1/\ell,2/m,3/h}
   \draw[gray] (\x,3.54)--(\x,3.44) node[below,black] {$\lab$};
 \draw[gray,dotted] (2,3.55)--(2,4.0) (2,5.15)--(2,6);
 \draw[curveink,dashed] (1,6)--(3,6);
 \draw[ruleink,dashed] (1,5.5)--(3,5.5);
 \draw[curveink,line width=1.1pt] (1,8) .. controls
 (1.666667,5.333333) and (2.333333,5.333333) .. (3,8);
 \draw[ruleink,line width=1.1pt] (1,4.5) .. controls
 (1.666667,3.5) and (2.333333,3.833333) .. (3,5.5);
 \fill[curveink] (2,6) circle(1.7pt);
 \fill[ruleink] (3,5.5) circle(1.7pt);
 \node[curveink,above] at (2,6.52) {$P(a)+P(b)$};
 \node[ruleink] at (1.88,4.82) {$N(a)+P(b)$};
 \node[left,curveink] at (1,6) {$2P(m)$};
 \node[right,ruleink] at (3,5.5) {$N(h)+P(\ell)$};
\end{tikzpicture}
\caption{The reflection in Lemma~\ref{lem:finite-convex} for
$P(a)=3+(a-2)^2$, $N(a)=a/2$ and $[\ell,h]=[1,3]$.
Adding $P(b)$ to both functions preserves their vertical difference.
The upper curve has minimum $6$ and the lower curve has maximum $11/2$.
The shaded strip gives the lower bound $1/2$ for $P(a)-N(a)$.}
\label{fig:finite-convex}
\end{figure}

Equivalently, the right-hand side of \eqref{eq:finite-convex} is
\[
 \min\{P(\ell)-N(\ell),\,P(h)-N(h)\}
 -\bigl(P(\ell)+P(h)-2P(m)\bigr).
\]
Thus one subtracts from the smaller endpoint difference twice the
vertical distance at the midpoint between the chord of $P$ and its graph.
If this estimate is inconclusive, we can apply the lemma separately
on the two halves of $[\ell,h]$.

Only the value of $P$ at the midpoint is needed in
\eqref{eq:finite-convex}. The program also evaluates $N$ there
to check the sign of the difference at the midpoint and to have
the endpoint values ready for both halves if a subdivision is needed.

\subsection{A lower bound valid on an entire interval of values of
\texorpdfstring{$t$}{t}}\label{subsec:finite-freeze}

We now construct a lower bound for each row of \eqref{eq:finite-rows}.
Write a summand as $c\varphi_a(z)$, where $c$ denotes its coefficient
and $z$ its centered argument. Suppose that we know rational bounds
\begin{equation}\label{eq:finite-box}
 c_-\le c\le c_+,\qquad z_-\le z\le z_+
\end{equation}
valid on $I$. Subsection~\ref{subsec:finite-bounds} explains how to
obtain them. Neither $c$ nor $z$ depends on $a$. We want to select
rational coefficients and arguments \emph{once for all} $1\le a\le3$.

\medskip
\noindent\textit{The even functions $f,F,A$.}
All three are nonnegative and nondecreasing on $[0,\infty)$.
For $f$ and $F$ this follows directly from \eqref{eq:f-g-F}.
For $A$, this follows because $f$ is convex for $a\ge1$ and its
average $A$ in \eqref{eq:A-definition} is convex and even. Indeed,
every $z\in[0,w]$ is a convex combination of $-w$ and $w$, so
$A(z)\le A(w)$. Set
\[
 L=\max\{0,z_-,-z_+\},\qquad U=\max\{|z_-|,|z_+|\}.
\]
Then $L\le |z|\le U$. We first replace $c$ by $c_-$, which gives
a lower bound because $\varphi_a\ge0$. The sign of $c_-$ now
determines which argument to use. We obtain
\begin{equation}\label{eq:finite-even}
 c\varphi_a(z)\ge
 \begin{cases}
 c_-\varphi_a(L),&c_-\ge0,\\
 c_-\varphi_a(U),&c_-<0 .
 \end{cases}
\end{equation}

\medskip
\noindent\textit{The odd functions $g,B$.}
Both are nondecreasing on $\R$. Indeed, $g'=f\ge0$ and, by
\eqref{eq:B-prime},
\[
 B'(z)=\frac{f(z+1)+f(z-1)}2-A(z)\ge0,
\]
because a convex function lies below its chord on $[z-1,z+1]$.
Writing $w^+=\max\{w,0\}$ and using oddness, we have
\[
 c\varphi_a(z)=c^+\varphi_a(z)+(-c)^+\varphi_a(-z).
\]
Since $z\ge z_-$ and $-z\ge-z_+$, monotonicity gives
\begin{equation}\label{eq:finite-odd}
 c\varphi_a(z)\ge c^+\varphi_a(z_-)+(-c)^+\varphi_a(-z_+).
\end{equation}
The two nonnegative coefficients satisfy
\[
 c^+\in[(c_-)^+,(c_+)^+],\qquad
 (-c)^+\in[(-c_+)^+,(-c_-)^+].
\]
In each term we use the lower
endpoint of the coefficient interval if the argument is nonnegative
and the upper endpoint otherwise. This works since $\varphi_a(0)=0$.

\medskip
\noindent\textit{Examples.}
Suppose $1/2\le c\le3/4$ and $-3/4\le z\le-1/2$.
The smallest possible $|z|$ is $1/2$, so $c A(z)\ge A(1/2)/2$.
For $-c B(z)$, the minus sign makes us use the \emph{largest}
possible $z$. Thus $-c B(z)\ge-c B(-1/2)=c B(1/2)\ge B(1/2)/2$.

For an example in which both signs can change, let $-2\le c\le3$
and $-1/4\le z\le1/2$. Then \eqref{eq:finite-odd} gives
\[
 c g(z)\ge c^+g(-1/4)+(-c)^+g(-1/2)
          \ge -3g(1/4)-2g(1/2).
\]
We can use separate bounds on the two terms even though $c^+$ and
$(-c)^+$ cannot both be positive. The resulting lower bound need
not be the best possible one.

\subsection{Reduction to a difference of two convex functions of the exponent}
\label{subsec:finite-powers}

Apply \eqref{eq:finite-even} and \eqref{eq:finite-odd} separately to
the summands of the relevant rows of \eqref{eq:finite-rows} and add
the resulting lower bounds. Denote the sum by $L_I(a)$. Thus, for
every $a\in[1,3]$,
\begin{equation}\label{eq:finite-L}
 \begin{aligned}
 E(t)&\ge L_I(a) &&(t\in I,\ 0\notin I),\\
 E_0(x,y)&\ge L_I(a) &&(x,y\in I,\ 0\in I).
 \end{aligned}
\end{equation}
In the second line the two rows containing $A$ were bounded separately.
In particular, the bound for $-H(y)/20$ is valid for every $y\in I$,
regardless of the value of $x$.

All coefficients and arguments in $L_I$ are now fixed rational numbers.
At this stage we replace $A$ and $B$ by
\begin{align}
 2A(z)&=g(z+1)-g(z-1),\label{eq:finite-A}\\
 2B(z)&=g(z+1)+g(z-1)-F(z+1)+F(z-1).\label{eq:finite-B}
\end{align}
The first identity follows from $g'=f$. For the second, integrate
$\int_{-1}^1 w g'(z+w)\dd w$ by parts and use $F'=g$.
For example, adding the bounds for $cA(z)$ and $-cB(z)$ in
Subsection~\ref{subsec:finite-freeze} gives
\[
 \frac{A(1/2)+B(1/2)}2
 =\frac12 g(3/2)-\frac14 F(3/2)+\frac14 F(1/2).
\]
Here the two terms containing $g(-1/2)$ cancel.

By \eqref{eq:f-g-F}, each remaining argument $z\ne0$ contributes
a power $r^a$ with $r=|z|$. Terms with argument zero vanish.
Collecting equal powers with equal denominators gives
\begin{equation}\label{eq:finite-three}
 L_I(a)=\sum_{r\in\mathcal R_I}r^a
 \left(b_{r,0}+\frac{b_{r,1}}{a+1}+\frac{b_{r,2}}{(a+1)(a+2)}\right)
\end{equation}
with $\mathcal R_I$ a finite set of positive rationals and
$b_{r,i}\in\mathbb Q$. We collect terms before separating signs
so that cancellations such as the one above take effect. More explicitly,
a term $b f(z)$ adds $b$ to $b_{r,0}$, a term $b g(z)$ adds $bz$ to
$b_{r,1}$ and a term $b F(z)$ adds $bz^2$ to $b_{r,2}$. Thus the
example above contributes
\[
 b_{3/2,1}=\frac34,\qquad b_{3/2,2}=-\frac9{16},\qquad
 b_{1/2,2}=\frac1{16}
\]
when considered on its own.

Choose a positive number $R_*$, fixed for $I$. Replace $r$ in the
power in \eqref{eq:finite-three} by $r/R_*$. Using $(b_{r,i})^+$
as coefficients defines $P_I(a)$, and using $(-b_{r,i})^+$ defines
$N_I(a)$. Thus
\begin{equation}\label{eq:finite-PN}
 R_*^{-a}L_I(a)=P_I(a)-N_I(a).
\end{equation}
For $w>0$ the three functions
\[
 w^a,\qquad \frac{w^a}{a+1},\qquad \frac{w^a}{(a+1)(a+2)}
\]
are convex in $a$. Indeed, the second derivatives of their logarithms
are $0$, $(a+1)^{-2}$ and $(a+1)^{-2}+(a+2)^{-2}$, respectively.
The exponential function is increasing and convex. Hence $P_I,N_I$ are convex and Lemma~\ref{lem:finite-convex}
applies. The scale $R_*$ affects the number of subdivisions needed,
but every positive choice preserves the sign in \eqref{eq:finite-PN}.

\subsection{Rational bounds for the quantities depending on
\texorpdfstring{$t$}{t}}\label{subsec:finite-bounds}

We give the details needed to reproduce \eqref{eq:finite-box}.
Put $M=d-2=2n$. On $0\le t\le8/9$ we have
\[
 u=(1-t)/2\in[1/18,1/2],\qquad v=1-u,\qquad
 s=4uv=1-t^2\ge17/81.
\]
We enclose a quantity by giving an interval with rational endpoints
that contains all its values on $I$.

\medskip
\noindent\textit{The probabilities at $1,\ldots,d-1$ and the coefficients $c_j$.}
For $0\le j\le M$, put
\[
 w_j(u)=u^{j/2}(1-u)^{(M-j)/2}.
\]
By \eqref{eq:q-interior} and \eqref{eq:c-definition} we can write
\begin{equation}\label{eq:finite-monomials}
 q_{j+1}=\lambda_j w_j(u),\qquad
 \sqrt{uv}\,c_j=\gamma_j w_j(u).
\end{equation}
The constants are independent of $t$. To compute them, use
$\Gamma(z+1)=z\Gamma(z)$ in the two formulas just cited. This gives
\begin{align}
 \lambda_0&=\tfrac12,\quad \lambda_1=M\gamma_0,
 &\lambda_j&=\frac{M-j+2}{j}\lambda_{j-2},\label{eq:finite-lambda}\\
 \gamma_0&=\frac{C_n}{M},\quad \gamma_1=\tfrac12,
 &\gamma_j&=\frac{M-j+1}{j-1}\gamma_{j-2},\label{eq:finite-gamma}
\end{align}
where the recursions apply for $2\le j\le M$. In dimension three
only the initial values are needed. Using \eqref{eq:cap-constant}
and $\Gamma(k+1/2)=(2k)!\sqrt\pi/(4^k k!)$ for integers $k\ge0$ gives
\begin{equation}\label{eq:finite-gamma0}
 \gamma_0=
 \begin{cases}
 \displaystyle\frac{\binom{2k}{k}}{2\cdot4^k},& M=2k+1,\\[8pt]
 \displaystyle\frac{4^k}{2k\pi\binom{2k}{k}},& M=2k .
 \end{cases}
\end{equation}

The range of $u$ on $I$ is itself an interval. Since
\[
 \frac{w_j'(u)}{w_j(u)}=\frac{j-Mu}{2u(1-u)},
\]
the minimum of $w_j$ occurs at an endpoint. To bound the maximum
we also consider $u=j/M$ if it belongs to the interval. The global
maximum on $[0,1]$ is $w_j(j/M)$, which equals
\begin{equation}\label{eq:finite-peak}
 \sqrt{\frac{j^j(M-j)^{M-j}}{M^M}},
\end{equation}
with $0^0=1$. At an endpoint, products of powers of $\sqrt u$
and $\sqrt v$ suffice. After bounding $w_j$ we use
\eqref{eq:finite-monomials}, multiplying by $2/\sqrt{s}$ to recover
$c_j$ from $\sqrt{uv}\,c_j$. All constants and powers needed so far
can thus be bounded by rational arithmetic and square roots once
we have a rational interval containing $\pi$.

\medskip
\noindent\textit{Why the interior maximum matters.}
For $d=5$, $j=1$ and $I=[0,1/2]$ we have $M=3$ and
$1/4\le u\le1/2$. Here $w_1(u)=\sqrt u(1-u)$ and
\[
 w_1(1/4)=\frac38,\qquad w_1(1/2)=\frac1{2\sqrt2},\qquad
 w_1(1/3)=\frac2{3\sqrt3}>\frac38.
\]
Using just the endpoint values would underestimate the maximum of
$w_1$ and hence that of $q_2$.

\noindent\textit{The probabilities at $0$ and $d$.}
We first compute bounds at a single endpoint of $I$. Substituting
$y=\sin z$ in \eqref{eq:q-caps} and expanding $(1-y^2)^{-1/2}$ gives
\begin{align}
 q_d&=C_n\int_0^{\sqrt u}\frac{y^{2n}}{\sqrt{1-y^2}}\dd y
 = C_n u^{n+1/2}\sum_{j=0}^\infty \frac{T_j}{M+2j+1},
 \qquad T_j=\binom{2j}{j}\frac{u^j}{4^j}.
 \label{eq:finite-cap}
\end{align}
The series in the integrand converges uniformly for
$0\le y\le1/\sqrt2$. Starting with $T_0=1$, we use
$T_{j+1}=T_j u(2j+1)/(2j+2)$ and retain the terms $0\le j\le111$.
Since $\binom{2j}{j}\le4^j$ and $u\le1/2$, the error in the
\emph{sum} in \eqref{eq:finite-cap} satisfies
\[
 0\le\sum_{j=112}^{\infty}\frac{T_j}{M+2j+1}
 \le\sum_{j=112}^{\infty}2^{-j}=2^{-111}.
\]
We add the interval $[0,2^{-111}]$ to the partial sum before
multiplication by $C_n u^{n+1/2}=M\gamma_0 w_M(u)\sqrt u$.
Finally, $q_0=1-\sum_{k=1}^d q_k$. The reason for computing $q_0$
this way is that using \eqref{eq:q-caps} with $-t$ would replace $u$
by $v$, which can be as large as $17/18$. The bound for the remainder
would then be much less effective.

\medskip
\noindent\textit{The statistical dimension and the centered arguments.}
At each endpoint we compute $\mu=\sum_{k=1}^d kq_k$. By
\eqref{eq:q-caps-diff} and \eqref{eq:mu-prime}, $q_0$ increases
with $t$, whereas $q_d$ and $\mu$ decrease. Thus, for $I=[t_0,t_1]$,
\[
 q_0(t_0)\le q_0(t)\le q_0(t_1),\qquad
 q_d(t_1)\le q_d(t)\le q_d(t_0),\qquad
 k-\mu(t_0)\le X_k(t)\le k-\mu(t_1).
\]
For example, if the computed interval for $\mu(t_i)$ is
$[L_i,U_i]$, $i=0,1$, we use
\[
 X_k(t)\in[k-U_0,k-L_1]\qquad(t\in I).
\]
This also bounds $x_j=X_{j+1}$. Computing $\mu$ just at the two
endpoints avoids summing separate upper bounds for the $kq_k$
which may be attained at different points of $I$.

\medskip
\noindent\textit{The remaining coefficients.}
Use $S=\sum_{j=0}^M c_j$ and
$\rho_0=vc_0-q_0$, $\rho_d=uc_M-q_d$ from \eqref{eq:rho-ends}.
For $q_0,\rho_0,\rho_d$ any negative lower bound can be replaced
by zero, by nonnegativity of the probabilities and \eqref{eq:rho-bounds}.
For the rows involving derivatives, \eqref{eq:c-prime} and
\eqref{eq:q-difference} give
\begin{equation}\label{eq:finite-coeff}
 c_j'=\frac{n-j-(n-1)t}{s}\,c_j,\qquad
 S'=\sum_{j=0}^M c_j',\qquad
 -\frac{q_k''}{n}=\frac{c_{k-2}'-c_k'}2 ,
\end{equation}
where $c_j'=0$ outside $0\le j\le M$.
This completes the list of inputs to \eqref{eq:finite-rows}.

\medskip
\noindent\textit{Choice of scale in \eqref{eq:finite-PN}.}
A power $(r/R_*)^a$ varies little with $a$ if $r/R_*$ is close to
one. We use a single scale for all the powers, chosen near
$2\sqrt{ns}$. More precisely, if $[L_s,U_s]$ is the computed interval
for $ns$, we take
\[
 R_*=\max\left\{1,\left\lfloor
 \sqrt{\lfloor 2L_s\rfloor+\lfloor 2U_s\rfloor}
 \right\rfloor\right\}.
\]

\subsection{Integer arithmetic and subdivision of the parameter rectangle}
\label{subsec:finite-implementation}

\noindent\textit{Outward rounding.}
The boundaries of the rectangles are exact rational numbers. For
the enclosures of Subsection~\ref{subsec:finite-bounds} we use a
fixed denominator $Q=2^{192}$. A pair of integers $(l,h)$ denotes
$[l/Q,h/Q]$. To enclose a rational number $w$, use
$(\lfloor Qw\rfloor,\lceil Qw\rceil)$. Addition and negation are
exact. For multiplication of $(l,h)$ by $(l',h')$, let $b$ and
$B$ be the smallest and largest of $ll',lh',hl',hh'$. The product
is enclosed by $(\lfloor b/Q\rfloor,\lceil B/Q\rceil)$.
For a reciprocal and a square root we use, respectively,
\[
 \left(\left\lfloor\frac{Q^2}h\right\rfloor,
       \left\lceil\frac{Q^2}l\right\rceil\right)\quad(l>0),
 \qquad
 \left(\left\lfloor\sqrt{Ql}\right\rfloor,
       \left\lfloor\sqrt{Qh}\right\rfloor+1\right)\quad(l\ge0).
\]
The extra unit at the upper end is harmless even for a perfect square.
All these operations use integer arithmetic. In particular, to enclose
the maximum in \eqref{eq:finite-peak}, multiply its radicand by $Q^2$,
round down and take the integer square root. Adding one gives a valid
upper endpoint in units of $1/Q$. If the computed interval for $u$
contains $j/M$, we use this bound even if inclusion is due only to
outward rounding.

\medskip
\noindent\textit{The constant $\pi$.}
For \eqref{eq:finite-gamma0} the program checks
$B_0<10^{35}\pi<B_0+1$, where
\[
 B_0=314159265358979323846264338327950288.
\]
It uses Machin's identity $\pi=16\arctan(1/5)-4\arctan(1/239)$.
For each arctangent the sums of the first $32$ and $33$ terms of
$\sum_{k\ge0}(-1)^k z^{2k+1}/(2k+1)$ give rational lower and upper
bounds by the alternating series estimate. In the lower bound for
$\pi$ one uses the lower bound for the first arctangent and the
upper bound for the second. Interchanging the bounds gives the
upper bound for $\pi$. To check the identity itself, let
$\theta=\arctan(1/5)$. Then $\tan(2\theta)=5/12$ and
$\tan(4\theta)=120/119$. Thus $\tan(4\theta-\pi/4)=1/239$,
and $0<4\theta<4/5<\pi/2$ determines the branch.

\medskip
\noindent\textit{Powers at the midpoints.}
For each $r$ in \eqref{eq:finite-three}, set $w=r/R_*$. At the
initial exponents $a=1,3$ we enclose $w^a$ by the pair
$(\lfloor Qw^a\rfloor,\lfloor Qw^a\rfloor+1)$.
Thereafter the only new exponents are midpoints of intervals
$[\ell,h]$ whose endpoints have already been treated. The identity
\begin{equation}\label{eq:finite-sqrt}
 w^{(\ell+h)/2}=\sqrt{w^\ell w^h}
\end{equation}
allows the same calculation at every step. Given pairs $(l_1,h_1)$ and $(l_2,h_2)$ for the two
powers on the right, use
$(\lfloor\sqrt{l_1 l_2}\rfloor,\lfloor\sqrt{h_1 h_2}\rfloor+1)$
for the power on the left. In particular we need no numerical
evaluation of logarithms or exponential functions.

\medskip
\noindent\textit{Evaluation of $P_I$ and $N_I$.}
The coefficients $b_{r,i}$ in \eqref{eq:finite-three} are integer
multiples of $1/(2Q^3)$. Indeed, \eqref{eq:finite-A} and
\eqref{eq:finite-B} introduce a factor $1/2$, and each coefficient
with denominator $Q$ is multiplied by at most two factors $z$ with
denominator $Q$. At $a=i/j$, $j>0$, multiply the three entries
$1,1/(a+1),1/((a+1)(a+2))$ by $D=(i+j)(i+2j)$ to obtain
\[
 D,\qquad j(i+2j),\qquad j^2 .
\]
Thus all bounds for $P_I(a),N_I(a)$ have common denominator
$2Q^4D$, including the factor $Q$ for the power. We compare
bounds at different exponents by cross multiplication. Since the
coefficients defining $P_I$ and $N_I$ are all nonnegative, replacing
each power by its lower endpoint gives a lower bound for the sum,
and using the upper endpoints gives an upper bound.

\noindent\textit{Which rectangles are accepted?}
Write $\underline P$, $\overline P$, $\overline N$ for the computed
lower and upper bounds on $P_I$ and upper bound on $N_I$.
With $m=(\ell+h)/2$, accept $I\times[\ell,h]$ only if
\begin{equation}\label{eq:finite-accept}
 \boxed{\displaystyle
 2\underline P(m)>
 \max\{\overline P(\ell)+\overline N(h),\,
           \overline P(h)+\overline N(\ell)\}.}
\end{equation}
By \eqref{eq:finite-convex}, \eqref{eq:finite-PN} and
\eqref{eq:finite-L}, this proves the required strict inequality
\eqref{eq:finite-away} or \eqref{eq:finite-near} for every exponent
in $[\ell,h]$, including both endpoints.

\medskip
\noindent\textit{Order of the subdivisions.}
For each dimension we begin with $I=[0,8/9]$. The depth of an
initial interval is zero. Each bisection increases the depth in
the corresponding variable by one.
\begin{enumerate}
\item Construct $P_I,N_I$ once for $I$. Start with $[\ell,h]=[1,3]$.
\item At the endpoints and midpoint check
$\underline P(a)>\overline N(a)$. If any check is inconclusive,
go to step~4. Otherwise test \eqref{eq:finite-accept}.
\item If \eqref{eq:finite-accept} holds, keep the rectangle.
If the test is inconclusive at depth less than $15$ in $a$, repeat
steps~2 and~3 on both halves of $[\ell,h]$. At depth $15$ an
inconclusive test leads to step~4. Once the kept rectangles cover
$I\times[1,3]$, the verification on $I$ is complete.
\item Discard the partial subdivision for $I$. Bisect $I$ and
restart at step~1 on each half with the full interval $[1,3]$.
If $I$ already has depth $32$ in $t$, stop and report failure.
\end{enumerate}
An inconclusive bound at a single exponent in step~2 suggests
improving the estimates in $t$. Subdividing in $a$ alone leaves
the functions $P_I,N_I$ unchanged.

\medskip
\noindent\textit{A numerical example from the verification.}
For $d=15$ and $I=[2/3,25/36]$ we have $R_*=3$. Rounding the
computed bounds further outwards to four decimal places gives
\[
\begin{array}{c|ccccc}
 a&1&3/2&2&5/2&3\\ \hline
 \underline P(a)&1.0861&0.9211&0.8611&0.8697&0.9360\\
 \overline P(a)&1.0862&0.9212&0.8612&0.8698&0.9361\\
 \overline N(a)&0.8883&0.7687&0.7340&0.7568&0.8307
\end{array}
\]
On $[1,3]$ the comparison is inconclusive since $2\cdot0.8611$
is smaller than $1.0862+0.8307$. On $[1,2]$ and $[2,3]$ the
respective comparisons in \eqref{eq:finite-accept} are
\[
 1.8422>\max\{1.8202,1.7495\},\qquad
 1.7394>\max\{1.6919,1.6701\}.
\]
Thus two rectangles suffice for this $I$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=stealth]
\begin{scope}[shift={(0cm,0)},x=6cm,y=3.65cm]
\fill[ruleink!23] (0,0) rectangle (0.00390625,1);
\fill[curveink!40] (0.75,0) rectangle (0.78125,1);
\draw[line width=.32pt,linkink]
 (0,0)--(0,1)
 (0,0.125)--(0.00390625,0.125)
 (0,0.25)--(0.00390625,0.25)
 (0,0.375)--(0.00390625,0.375)
 (0,0.5)--(0.00390625,0.5)
 (0,0.625)--(0.00390625,0.625)
 (0,0.75)--(0.00390625,0.75)
 (0,0.875)--(0.00390625,0.875)
 (0.00390625,0)--(0.00390625,1)
 (0.00390625,0.03125)--(0.0048828125,0.03125)
 (0.00390625,0.0625)--(0.0048828125,0.0625)
 (0.00390625,0.09375)--(0.0048828125,0.09375)
 (0.00390625,0.125)--(0.0048828125,0.125)
 (0.00390625,0.15625)--(0.0048828125,0.15625)
 (0.00390625,0.1875)--(0.0048828125,0.1875)
 (0.00390625,0.21875)--(0.0048828125,0.21875)
 (0.00390625,0.25)--(0.0048828125,0.25)
 (0.00390625,0.28125)--(0.0048828125,0.28125)
 (0.00390625,0.3125)--(0.0048828125,0.3125)
 (0.00390625,0.34375)--(0.0048828125,0.34375)
 (0.00390625,0.375)--(0.0048828125,0.375)
 (0.00390625,0.40625)--(0.0048828125,0.40625)
 (0.00390625,0.4375)--(0.0048828125,0.4375)
 (0.00390625,0.46875)--(0.0048828125,0.46875)
 (0.00390625,0.5)--(0.0048828125,0.5)
 (0.00390625,0.53125)--(0.0048828125,0.53125)
 (0.00390625,0.5625)--(0.0048828125,0.5625)
 (0.00390625,0.59375)--(0.0048828125,0.59375)
 (0.00390625,0.625)--(0.0048828125,0.625)
 (0.00390625,0.65625)--(0.0048828125,0.65625)
 (0.00390625,0.6875)--(0.0048828125,0.6875)
 (0.00390625,0.75)--(0.0048828125,0.75)
 (0.00390625,0.78125)--(0.0048828125,0.78125)
 (0.00390625,0.8125)--(0.0048828125,0.8125)
 (0.00390625,0.84375)--(0.0048828125,0.84375)
 (0.00390625,0.875)--(0.0048828125,0.875)
 (0.00390625,0.90625)--(0.0048828125,0.90625)
 (0.00390625,0.9375)--(0.0048828125,0.9375)
 (0.00390625,0.96875)--(0.0048828125,0.96875)
 (0.0048828125,0)--(0.0048828125,1)
 (0.0048828125,0.03125)--(0.005859375,0.03125)
 (0.0048828125,0.0625)--(0.005859375,0.0625)
 (0.0048828125,0.09375)--(0.005859375,0.09375)
 (0.0048828125,0.125)--(0.005859375,0.125)
 (0.0048828125,0.15625)--(0.005859375,0.15625)
 (0.0048828125,0.1875)--(0.005859375,0.1875)
 (0.0048828125,0.21875)--(0.005859375,0.21875)
 (0.0048828125,0.25)--(0.005859375,0.25)
 (0.0048828125,0.28125)--(0.005859375,0.28125)
 (0.0048828125,0.3125)--(0.005859375,0.3125)
 (0.0048828125,0.375)--(0.005859375,0.375)
 (0.0048828125,0.4375)--(0.005859375,0.4375)
 (0.0048828125,0.5)--(0.005859375,0.5)
 (0.0048828125,0.5625)--(0.005859375,0.5625)
 (0.0048828125,0.625)--(0.005859375,0.625)
 (0.0048828125,0.6875)--(0.005859375,0.6875)
 (0.0048828125,0.75)--(0.005859375,0.75)
 (0.0048828125,0.8125)--(0.005859375,0.8125)
 (0.0048828125,0.875)--(0.005859375,0.875)
 (0.0048828125,0.9375)--(0.005859375,0.9375)
 (0.005859375,0)--(0.005859375,1)
 (0.005859375,0.03125)--(0.0078125,0.03125)
 (0.005859375,0.0625)--(0.0078125,0.0625)
 (0.005859375,0.09375)--(0.0078125,0.09375)
 (0.005859375,0.125)--(0.0078125,0.125)
 (0.005859375,0.15625)--(0.0078125,0.15625)
 (0.005859375,0.1875)--(0.0078125,0.1875)
 (0.005859375,0.21875)--(0.0078125,0.21875)
 (0.005859375,0.25)--(0.0078125,0.25)
 (0.005859375,0.28125)--(0.0078125,0.28125)
 (0.005859375,0.3125)--(0.0078125,0.3125)
 (0.005859375,0.34375)--(0.0078125,0.34375)
 (0.005859375,0.375)--(0.0078125,0.375)
 (0.005859375,0.4375)--(0.0078125,0.4375)
 (0.005859375,0.5)--(0.0078125,0.5)
 (0.005859375,0.5625)--(0.0078125,0.5625)
 (0.005859375,0.625)--(0.0078125,0.625)
 (0.005859375,0.6875)--(0.0078125,0.6875)
 (0.005859375,0.71875)--(0.0078125,0.71875)
 (0.005859375,0.75)--(0.0078125,0.75)
 (0.005859375,0.78125)--(0.0078125,0.78125)
 (0.005859375,0.8125)--(0.0078125,0.8125)
 (0.005859375,0.84375)--(0.0078125,0.84375)
 (0.005859375,0.875)--(0.0078125,0.875)
 (0.005859375,0.90625)--(0.0078125,0.90625)
 (0.005859375,0.9375)--(0.0078125,0.9375)
 (0.005859375,0.96875)--(0.0078125,0.96875)
 (0.005859375,0.984375)--(0.0078125,0.984375)
 (0.0078125,0)--(0.0078125,1)
 (0.0078125,0.03125)--(0.009765625,0.03125)
 (0.0078125,0.0625)--(0.009765625,0.0625)
 (0.0078125,0.125)--(0.009765625,0.125)
 (0.0078125,0.1875)--(0.009765625,0.1875)
 (0.0078125,0.25)--(0.009765625,0.25)
 (0.0078125,0.3125)--(0.009765625,0.3125)
 (0.0078125,0.375)--(0.009765625,0.375)
 (0.0078125,0.4375)--(0.009765625,0.4375)
 (0.0078125,0.5)--(0.009765625,0.5)
 (0.0078125,0.5625)--(0.009765625,0.5625)
 (0.0078125,0.625)--(0.009765625,0.625)
 (0.0078125,0.6875)--(0.009765625,0.6875)
 (0.0078125,0.75)--(0.009765625,0.75)
 (0.0078125,0.8125)--(0.009765625,0.8125)
 (0.0078125,0.875)--(0.009765625,0.875)
 (0.0078125,0.9375)--(0.009765625,0.9375)
 (0.009765625,0)--(0.009765625,1)
 (0.009765625,0.0625)--(0.01171875,0.0625)
 (0.009765625,0.125)--(0.01171875,0.125)
 (0.009765625,0.1875)--(0.01171875,0.1875)
 (0.009765625,0.25)--(0.01171875,0.25)
 (0.009765625,0.3125)--(0.01171875,0.3125)
 (0.009765625,0.375)--(0.01171875,0.375)
 (0.009765625,0.4375)--(0.01171875,0.4375)
 (0.009765625,0.5)--(0.01171875,0.5)
 (0.009765625,0.5625)--(0.01171875,0.5625)
 (0.009765625,0.625)--(0.01171875,0.625)
 (0.009765625,0.6875)--(0.01171875,0.6875)
 (0.009765625,0.75)--(0.01171875,0.75)
 (0.009765625,0.8125)--(0.01171875,0.8125)
 (0.009765625,0.875)--(0.01171875,0.875)
 (0.009765625,0.9375)--(0.01171875,0.9375)
 (0.01171875,0)--(0.01171875,1)
 (0.01171875,0.0625)--(0.015625,0.0625)
 (0.01171875,0.125)--(0.015625,0.125)
 (0.01171875,0.1875)--(0.015625,0.1875)
 (0.01171875,0.25)--(0.015625,0.25)
 (0.01171875,0.3125)--(0.015625,0.3125)
 (0.01171875,0.375)--(0.015625,0.375)
 (0.01171875,0.4375)--(0.015625,0.4375)
 (0.01171875,0.5)--(0.015625,0.5)
 (0.01171875,0.5625)--(0.015625,0.5625)
 (0.01171875,0.625)--(0.015625,0.625)
 (0.01171875,0.6875)--(0.015625,0.6875)
 (0.01171875,0.75)--(0.015625,0.75)
 (0.01171875,0.8125)--(0.015625,0.8125)
 (0.01171875,0.875)--(0.015625,0.875)
 (0.01171875,0.90625)--(0.015625,0.90625)
 (0.01171875,0.9375)--(0.015625,0.9375)
 (0.01171875,0.96875)--(0.015625,0.96875)
 (0.015625,0)--(0.015625,1)
 (0.015625,0.0625)--(0.01953125,0.0625)
 (0.015625,0.125)--(0.01953125,0.125)
 (0.015625,0.1875)--(0.01953125,0.1875)
 (0.015625,0.25)--(0.01953125,0.25)
 (0.015625,0.3125)--(0.01953125,0.3125)
 (0.015625,0.375)--(0.01953125,0.375)
 (0.015625,0.4375)--(0.01953125,0.4375)
 (0.015625,0.5)--(0.01953125,0.5)
 (0.015625,0.5625)--(0.01953125,0.5625)
 (0.015625,0.625)--(0.01953125,0.625)
 (0.015625,0.6875)--(0.01953125,0.6875)
 (0.015625,0.75)--(0.01953125,0.75)
 (0.015625,0.8125)--(0.01953125,0.8125)
 (0.015625,0.875)--(0.01953125,0.875)
 (0.015625,0.9375)--(0.01953125,0.9375)
 (0.01953125,0)--(0.01953125,1)
 (0.01953125,0.0625)--(0.0234375,0.0625)
 (0.01953125,0.125)--(0.0234375,0.125)
 (0.01953125,0.1875)--(0.0234375,0.1875)
 (0.01953125,0.25)--(0.0234375,0.25)
 (0.01953125,0.3125)--(0.0234375,0.3125)
 (0.01953125,0.375)--(0.0234375,0.375)
 (0.01953125,0.5)--(0.0234375,0.5)
 (0.01953125,0.625)--(0.0234375,0.625)
 (0.01953125,0.75)--(0.0234375,0.75)
 (0.01953125,0.875)--(0.0234375,0.875)
 (0.0234375,0)--(0.0234375,1)
 (0.0234375,0.0625)--(0.03125,0.0625)
 (0.0234375,0.125)--(0.03125,0.125)
 (0.0234375,0.1875)--(0.03125,0.1875)
 (0.0234375,0.25)--(0.03125,0.25)
 (0.0234375,0.3125)--(0.03125,0.3125)
 (0.0234375,0.375)--(0.03125,0.375)
 (0.0234375,0.4375)--(0.03125,0.4375)
 (0.0234375,0.5)--(0.03125,0.5)
 (0.0234375,0.5625)--(0.03125,0.5625)
 (0.0234375,0.625)--(0.03125,0.625)
 (0.0234375,0.6875)--(0.03125,0.6875)
 (0.0234375,0.75)--(0.03125,0.75)
 (0.0234375,0.8125)--(0.03125,0.8125)
 (0.0234375,0.875)--(0.03125,0.875)
 (0.0234375,0.9375)--(0.03125,0.9375)
 (0.0234375,0.96875)--(0.03125,0.96875)
 (0.03125,0)--(0.03125,1)
 (0.03125,0.0625)--(0.0390625,0.0625)
 (0.03125,0.125)--(0.0390625,0.125)
 (0.03125,0.25)--(0.0390625,0.25)
 (0.03125,0.375)--(0.0390625,0.375)
 (0.03125,0.5)--(0.0390625,0.5)
 (0.03125,0.625)--(0.0390625,0.625)
 (0.03125,0.75)--(0.0390625,0.75)
 (0.03125,0.875)--(0.0390625,0.875)
 (0.0390625,0)--(0.0390625,1)
 (0.0390625,0.125)--(0.046875,0.125)
 (0.0390625,0.25)--(0.046875,0.25)
 (0.0390625,0.375)--(0.046875,0.375)
 (0.0390625,0.5)--(0.046875,0.5)
 (0.0390625,0.625)--(0.046875,0.625)
 (0.0390625,0.75)--(0.046875,0.75)
 (0.0390625,0.875)--(0.046875,0.875)
 (0.046875,0)--(0.046875,1)
 (0.046875,0.125)--(0.0546875,0.125)
 (0.046875,0.25)--(0.0546875,0.25)
 (0.046875,0.375)--(0.0546875,0.375)
 (0.046875,0.5)--(0.0546875,0.5)
 (0.046875,0.625)--(0.0546875,0.625)
 (0.046875,0.75)--(0.0546875,0.75)
 (0.046875,0.875)--(0.0546875,0.875)
 (0.0546875,0)--(0.0546875,1)
 (0.0546875,0.125)--(0.0625,0.125)
 (0.0546875,0.25)--(0.0625,0.25)
 (0.0546875,0.375)--(0.0625,0.375)
 (0.0546875,0.5)--(0.0625,0.5)
 (0.0546875,0.625)--(0.0625,0.625)
 (0.0546875,0.75)--(0.0625,0.75)
 (0.0625,0)--(0.0625,1)
 (0.0625,0.125)--(0.078125,0.125)
 (0.0625,0.25)--(0.078125,0.25)
 (0.0625,0.375)--(0.078125,0.375)
 (0.0625,0.5)--(0.078125,0.5)
 (0.0625,0.625)--(0.078125,0.625)
 (0.0625,0.75)--(0.078125,0.75)
 (0.0625,0.875)--(0.078125,0.875)
 (0.078125,0)--(0.078125,1)
 (0.078125,0.125)--(0.09375,0.125)
 (0.078125,0.25)--(0.09375,0.25)
 (0.078125,0.375)--(0.09375,0.375)
 (0.078125,0.5)--(0.09375,0.5)
 (0.078125,0.75)--(0.09375,0.75)
 (0.078125,0.875)--(0.09375,0.875)
 (0.09375,0)--(0.09375,1)
 (0.09375,0.125)--(0.109375,0.125)
 (0.09375,0.25)--(0.109375,0.25)
 (0.09375,0.5)--(0.109375,0.5)
 (0.09375,0.75)--(0.109375,0.75)
 (0.109375,0)--(0.109375,1)
 (0.109375,0.125)--(0.125,0.125)
 (0.109375,0.25)--(0.125,0.25)
 (0.109375,0.5)--(0.125,0.5)
 (0.109375,0.75)--(0.125,0.75)
 (0.125,0)--(0.125,1)
 (0.125,0.125)--(0.15625,0.125)
 (0.125,0.25)--(0.15625,0.25)
 (0.125,0.5)--(0.15625,0.5)
 (0.125,0.75)--(0.15625,0.75)
 (0.125,0.875)--(0.15625,0.875)
 (0.15625,0)--(0.15625,1)
 (0.15625,0.25)--(0.1875,0.25)
 (0.15625,0.5)--(0.1875,0.5)
 (0.15625,0.75)--(0.1875,0.75)
 (0.1875,0)--(0.1875,1)
 (0.1875,0.25)--(0.21875,0.25)
 (0.1875,0.5)--(0.21875,0.5)
 (0.1875,0.75)--(0.21875,0.75)
 (0.21875,0)--(0.21875,1)
 (0.21875,0.25)--(0.25,0.25)
 (0.21875,0.5)--(0.25,0.5)
 (0.21875,0.75)--(0.25,0.75)
 (0.25,0)--(0.25,1)
 (0.25,0.25)--(0.28125,0.25)
 (0.25,0.5)--(0.28125,0.5)
 (0.25,0.75)--(0.28125,0.75)
 (0.28125,0)--(0.28125,1)
 (0.28125,0.25)--(0.3125,0.25)
 (0.28125,0.5)--(0.3125,0.5)
 (0.28125,0.75)--(0.3125,0.75)
 (0.3125,0)--(0.3125,1)
 (0.3125,0.25)--(0.34375,0.25)
 (0.3125,0.5)--(0.34375,0.5)
 (0.3125,0.75)--(0.34375,0.75)
 (0.34375,0)--(0.34375,1)
 (0.34375,0.25)--(0.375,0.25)
 (0.34375,0.5)--(0.375,0.5)
 (0.375,0)--(0.375,1)
 (0.375,0.25)--(0.4375,0.25)
 (0.375,0.5)--(0.4375,0.5)
 (0.375,0.75)--(0.4375,0.75)
 (0.375,0.875)--(0.4375,0.875)
 (0.4375,0)--(0.4375,1)
 (0.4375,0.25)--(0.5,0.25)
 (0.4375,0.5)--(0.5,0.5)
 (0.4375,0.75)--(0.5,0.75)
 (0.4375,0.875)--(0.5,0.875)
 (0.5,0)--(0.5,1)
 (0.5,0.25)--(0.5625,0.25)
 (0.5,0.5)--(0.5625,0.5)
 (0.5,0.75)--(0.5625,0.75)
 (0.5625,0)--(0.5625,1)
 (0.5625,0.25)--(0.625,0.25)
 (0.5625,0.5)--(0.625,0.5)
 (0.5625,0.75)--(0.625,0.75)
 (0.625,0)--(0.625,1)
 (0.625,0.25)--(0.6875,0.25)
 (0.625,0.5)--(0.6875,0.5)
 (0.625,0.75)--(0.6875,0.75)
 (0.625,0.875)--(0.6875,0.875)
 (0.6875,0)--(0.6875,1)
 (0.6875,0.25)--(0.75,0.25)
 (0.6875,0.5)--(0.75,0.5)
 (0.6875,0.75)--(0.75,0.75)
 (0.6875,0.875)--(0.75,0.875)
 (0.75,0)--(0.75,1)
 (0.75,0.5)--(0.78125,0.5)
 (0.78125,0)--(0.78125,1)
 (0.78125,0.5)--(0.8125,0.5)
 (0.8125,0)--(0.8125,1)
 (0.8125,0.5)--(0.84375,0.5)
 (0.84375,0)--(0.84375,1)
 (0.84375,0.5)--(0.875,0.5)
 (0.875,0)--(0.875,1)
 (0.875,0.25)--(0.90625,0.25)
 (0.875,0.5)--(0.90625,0.5)
 (0.90625,0)--(0.90625,1)
 (0.90625,0.5)--(0.9375,0.5)
 (0.90625,0.75)--(0.9375,0.75)
 (0.9375,0)--(0.9375,1)
 (0.9375,0.5)--(0.96875,0.5)
 (0.9375,0.75)--(0.96875,0.75)
 (0.96875,0)--(0.96875,1)
 (0.96875,0.25)--(1,0.25)
 (0.96875,0.5)--(1,0.5)
 (0.96875,0.75)--(1,0.75)
 (0,0) rectangle (1,1);
 \draw[->] (0,0)--(1.07,0) node[right] {$t$};
 \draw[->] (0,0)--(0,1.10) node[above] {$a$};
 \foreach \y/\z in {0/1,.5/2,1/3}
   \draw (0,\y)--(-.015,\y) node[left] {$\z$};
 \draw (0,0)--(0,-.022) node[below] {$0$};
 \draw (0.5,0)--(0.5,-.022) node[below] {$4/9$};
 \draw (1,0)--(1,-.022) node[below] {$8/9$};
\end{scope}
\begin{scope}[shift={(7.65cm,0)},x=5.6cm,y=3.65cm]
\fill[ruleink!23] (0,0) rectangle (0.125,1);
\draw[line width=.32pt,linkink]
 (0,0)--(0,1)
 (0,0.125)--(0.125,0.125)
 (0,0.25)--(0.125,0.25)
 (0,0.375)--(0.125,0.375)
 (0,0.5)--(0.125,0.5)
 (0,0.625)--(0.125,0.625)
 (0,0.75)--(0.125,0.75)
 (0,0.875)--(0.125,0.875)
 (0.125,0)--(0.125,1)
 (0.125,0.03125)--(0.15625,0.03125)
 (0.125,0.0625)--(0.15625,0.0625)
 (0.125,0.09375)--(0.15625,0.09375)
 (0.125,0.125)--(0.15625,0.125)
 (0.125,0.15625)--(0.15625,0.15625)
 (0.125,0.1875)--(0.15625,0.1875)
 (0.125,0.21875)--(0.15625,0.21875)
 (0.125,0.25)--(0.15625,0.25)
 (0.125,0.28125)--(0.15625,0.28125)
 (0.125,0.3125)--(0.15625,0.3125)
 (0.125,0.34375)--(0.15625,0.34375)
 (0.125,0.375)--(0.15625,0.375)
 (0.125,0.40625)--(0.15625,0.40625)
 (0.125,0.4375)--(0.15625,0.4375)
 (0.125,0.46875)--(0.15625,0.46875)
 (0.125,0.5)--(0.15625,0.5)
 (0.125,0.53125)--(0.15625,0.53125)
 (0.125,0.5625)--(0.15625,0.5625)
 (0.125,0.59375)--(0.15625,0.59375)
 (0.125,0.625)--(0.15625,0.625)
 (0.125,0.65625)--(0.15625,0.65625)
 (0.125,0.6875)--(0.15625,0.6875)
 (0.125,0.75)--(0.15625,0.75)
 (0.125,0.78125)--(0.15625,0.78125)
 (0.125,0.8125)--(0.15625,0.8125)
 (0.125,0.84375)--(0.15625,0.84375)
 (0.125,0.875)--(0.15625,0.875)
 (0.125,0.90625)--(0.15625,0.90625)
 (0.125,0.9375)--(0.15625,0.9375)
 (0.125,0.96875)--(0.15625,0.96875)
 (0.15625,0)--(0.15625,1)
 (0.15625,0.03125)--(0.1875,0.03125)
 (0.15625,0.0625)--(0.1875,0.0625)
 (0.15625,0.09375)--(0.1875,0.09375)
 (0.15625,0.125)--(0.1875,0.125)
 (0.15625,0.15625)--(0.1875,0.15625)
 (0.15625,0.1875)--(0.1875,0.1875)
 (0.15625,0.21875)--(0.1875,0.21875)
 (0.15625,0.25)--(0.1875,0.25)
 (0.15625,0.28125)--(0.1875,0.28125)
 (0.15625,0.3125)--(0.1875,0.3125)
 (0.15625,0.375)--(0.1875,0.375)
 (0.15625,0.4375)--(0.1875,0.4375)
 (0.15625,0.5)--(0.1875,0.5)
 (0.15625,0.5625)--(0.1875,0.5625)
 (0.15625,0.625)--(0.1875,0.625)
 (0.15625,0.6875)--(0.1875,0.6875)
 (0.15625,0.75)--(0.1875,0.75)
 (0.15625,0.8125)--(0.1875,0.8125)
 (0.15625,0.875)--(0.1875,0.875)
 (0.15625,0.9375)--(0.1875,0.9375)
 (0.1875,0)--(0.1875,1)
 (0.1875,0.03125)--(0.25,0.03125)
 (0.1875,0.0625)--(0.25,0.0625)
 (0.1875,0.09375)--(0.25,0.09375)
 (0.1875,0.125)--(0.25,0.125)
 (0.1875,0.15625)--(0.25,0.15625)
 (0.1875,0.1875)--(0.25,0.1875)
 (0.1875,0.21875)--(0.25,0.21875)
 (0.1875,0.25)--(0.25,0.25)
 (0.1875,0.28125)--(0.25,0.28125)
 (0.1875,0.3125)--(0.25,0.3125)
 (0.1875,0.34375)--(0.25,0.34375)
 (0.1875,0.375)--(0.25,0.375)
 (0.1875,0.4375)--(0.25,0.4375)
 (0.1875,0.5)--(0.25,0.5)
 (0.1875,0.5625)--(0.25,0.5625)
 (0.1875,0.625)--(0.25,0.625)
 (0.1875,0.6875)--(0.25,0.6875)
 (0.1875,0.71875)--(0.25,0.71875)
 (0.1875,0.75)--(0.25,0.75)
 (0.1875,0.78125)--(0.25,0.78125)
 (0.1875,0.8125)--(0.25,0.8125)
 (0.1875,0.84375)--(0.25,0.84375)
 (0.1875,0.875)--(0.25,0.875)
 (0.1875,0.90625)--(0.25,0.90625)
 (0.1875,0.9375)--(0.25,0.9375)
 (0.1875,0.96875)--(0.25,0.96875)
 (0.1875,0.984375)--(0.25,0.984375)
 (0.25,0)--(0.25,1)
 (0.25,0.03125)--(0.3125,0.03125)
 (0.25,0.0625)--(0.3125,0.0625)
 (0.25,0.125)--(0.3125,0.125)
 (0.25,0.1875)--(0.3125,0.1875)
 (0.25,0.25)--(0.3125,0.25)
 (0.25,0.3125)--(0.3125,0.3125)
 (0.25,0.375)--(0.3125,0.375)
 (0.25,0.4375)--(0.3125,0.4375)
 (0.25,0.5)--(0.3125,0.5)
 (0.25,0.5625)--(0.3125,0.5625)
 (0.25,0.625)--(0.3125,0.625)
 (0.25,0.6875)--(0.3125,0.6875)
 (0.25,0.75)--(0.3125,0.75)
 (0.25,0.8125)--(0.3125,0.8125)
 (0.25,0.875)--(0.3125,0.875)
 (0.25,0.9375)--(0.3125,0.9375)
 (0.3125,0)--(0.3125,1)
 (0.3125,0.0625)--(0.375,0.0625)
 (0.3125,0.125)--(0.375,0.125)
 (0.3125,0.1875)--(0.375,0.1875)
 (0.3125,0.25)--(0.375,0.25)
 (0.3125,0.3125)--(0.375,0.3125)
 (0.3125,0.375)--(0.375,0.375)
 (0.3125,0.4375)--(0.375,0.4375)
 (0.3125,0.5)--(0.375,0.5)
 (0.3125,0.5625)--(0.375,0.5625)
 (0.3125,0.625)--(0.375,0.625)
 (0.3125,0.6875)--(0.375,0.6875)
 (0.3125,0.75)--(0.375,0.75)
 (0.3125,0.8125)--(0.375,0.8125)
 (0.3125,0.875)--(0.375,0.875)
 (0.3125,0.9375)--(0.375,0.9375)
 (0.375,0)--(0.375,1)
 (0.375,0.0625)--(0.5,0.0625)
 (0.375,0.125)--(0.5,0.125)
 (0.375,0.1875)--(0.5,0.1875)
 (0.375,0.25)--(0.5,0.25)
 (0.375,0.3125)--(0.5,0.3125)
 (0.375,0.375)--(0.5,0.375)
 (0.375,0.4375)--(0.5,0.4375)
 (0.375,0.5)--(0.5,0.5)
 (0.375,0.5625)--(0.5,0.5625)
 (0.375,0.625)--(0.5,0.625)
 (0.375,0.6875)--(0.5,0.6875)
 (0.375,0.75)--(0.5,0.75)
 (0.375,0.8125)--(0.5,0.8125)
 (0.375,0.875)--(0.5,0.875)
 (0.375,0.90625)--(0.5,0.90625)
 (0.375,0.9375)--(0.5,0.9375)
 (0.375,0.96875)--(0.5,0.96875)
 (0.5,0)--(0.5,1)
 (0.5,0.0625)--(0.625,0.0625)
 (0.5,0.125)--(0.625,0.125)
 (0.5,0.1875)--(0.625,0.1875)
 (0.5,0.25)--(0.625,0.25)
 (0.5,0.3125)--(0.625,0.3125)
 (0.5,0.375)--(0.625,0.375)
 (0.5,0.4375)--(0.625,0.4375)
 (0.5,0.5)--(0.625,0.5)
 (0.5,0.5625)--(0.625,0.5625)
 (0.5,0.625)--(0.625,0.625)
 (0.5,0.6875)--(0.625,0.6875)
 (0.5,0.75)--(0.625,0.75)
 (0.5,0.8125)--(0.625,0.8125)
 (0.5,0.875)--(0.625,0.875)
 (0.5,0.9375)--(0.625,0.9375)
 (0.625,0)--(0.625,1)
 (0.625,0.0625)--(0.75,0.0625)
 (0.625,0.125)--(0.75,0.125)
 (0.625,0.1875)--(0.75,0.1875)
 (0.625,0.25)--(0.75,0.25)
 (0.625,0.3125)--(0.75,0.3125)
 (0.625,0.375)--(0.75,0.375)
 (0.625,0.5)--(0.75,0.5)
 (0.625,0.625)--(0.75,0.625)
 (0.625,0.75)--(0.75,0.75)
 (0.625,0.875)--(0.75,0.875)
 (0.75,0)--(0.75,1)
 (0.75,0.0625)--(1,0.0625)
 (0.75,0.125)--(1,0.125)
 (0.75,0.1875)--(1,0.1875)
 (0.75,0.25)--(1,0.25)
 (0.75,0.3125)--(1,0.3125)
 (0.75,0.375)--(1,0.375)
 (0.75,0.4375)--(1,0.4375)
 (0.75,0.5)--(1,0.5)
 (0.75,0.5625)--(1,0.5625)
 (0.75,0.625)--(1,0.625)
 (0.75,0.6875)--(1,0.6875)
 (0.75,0.75)--(1,0.75)
 (0.75,0.8125)--(1,0.8125)
 (0.75,0.875)--(1,0.875)
 (0.75,0.9375)--(1,0.9375)
 (0.75,0.96875)--(1,0.96875)
 (0,0) rectangle (1,1);
 \draw[->] (0,0)--(1.07,0) node[right] {$t$};
 \draw[->] (0,0)--(0,1.10) node[above] {$a$};
 \foreach \y/\z in {0/1,.5/2,1/3}
   \draw (0,\y)--(-.015,\y) node[left] {$\z$};
 \draw (0,0)--(0,-.022) node[below] {$0$};
 \draw (0.125,0)--(0.125,-.022) node[below,xshift=4pt] {$1/288$};
 \draw (0.5,0)--(0.5,-.022) node[below] {$1/72$};
 \draw (1,0)--(1,-.022) node[below] {$1/36$};
\end{scope}
\end{tikzpicture}
\caption{The subdivision for $d=15$. The left panel shows the $322$
rectangles, grouped into $40$ intervals of $t$. The blue strip shows the two
rectangles for $[2/3,25/36]$. The right panel enlarges
$0\le t\le1/36$. The first interval $[0,1/288]$ (shaded in red)
uses \eqref{eq:finite-near} and has $8$ intervals of exponents.
The next interval uses \eqref{eq:finite-away} and has $31$.}
\label{fig:finite-cover}
\end{figure}

\subsection{Results of the verification and completion of the proof of
Theorem~\ref{thm:monotonicity}}\label{subsec:finite-results}

\begingroup
\renewcommand{\ttdefault}{pcr}
\begin{proof}[Proof of Theorem~\ref{thm:finite}]
The following three files are available as ancillary files
on the Hexagon page of this paper:
\begin{itemize}
\item \texttt{verify\_moments.py} contains the complete Python
program implementing the verification described in this section.
\item \texttt{verification\_output.txt} contains the output of
the program for each of the dimensions $d=3,\ldots,201$.
\item \texttt{README.txt} contains instructions for reproducing
the computation and interpreting the output.
\end{itemize}
The program requires Python~3.10 or later and uses only its
standard library.
The command
\begin{center}
\texttt{python3 verify\_moments.py -{}-workers 4}
\end{center}
runs four processes on disjoint sets of dimensions. Omitting
\texttt{-{}-workers 4} gives the same output with one process.
 To reproduce the totals for $d=15$ in Figure~\ref{fig:finite-cover},
append \texttt{-{}-first 15 -{}-last 15} to the command.
To obtain the individual rectangles, import \texttt{check\_dimension}
from \texttt{verify\_moments}, set \texttt{boxes = []} and call
\texttt{check\_dimension(15, boxes)}. Each entry of \texttt{boxes} then
gives the four endpoints $(t_0,t_1,\ell,h)$ of a rectangle.
For all $199$ dimensions together the results are as follows.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Dimensions & $3,\ldots,201$\\
Accepted intervals of $t$, summed over the dimensions & $9\,369$\\
Accepted rectangles in $(t,a)$ & $308\,469$\\
Maximum depth in $t$ & $15$\\
Maximum depth in $a$ & $10$\\
Unresolved rectangles & $0$\\
\bottomrule
\end{tabular}
\end{center}
In the program, the function
\texttt{check\_dimension} forms the sums in \eqref{eq:finite-rows}.
The methods \texttt{even} and \texttt{odd} of the class
\texttt{LowerBound} implement \eqref{eq:finite-even} and
\eqref{eq:finite-odd}. Its method \texttt{certify} applies
\eqref{eq:finite-accept}.

Each bisection replaces a closed interval by two closed intervals
whose union is the original interval. For each accepted $I$ the
accepted intervals of exponents cover $[1,3]$. Since the program
finished without an unresolved interval, these $I$ cover $[0,8/9]$
for each $d$. On every rectangle, \eqref{eq:finite-accept} proves
either \eqref{eq:finite-away} or \eqref{eq:finite-near}. In the
latter case apply \eqref{eq:finite-integrate} for $t>0$ and use
$\mathcal D(0)=0$ for $t=0$. This proves \eqref{eq:finite}.
\end{proof}

\endgroup

\begin{proof}[Completion of the proof of Theorem~\ref{thm:monotonicity}]
Fix $3\le p\le5$. For $d\ge3$, the estimate
$\mathcal D(t)\ge tH(t)/20$ now holds throughout $0\le t<1$.
Indeed, the three ranges are covered as follows.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Dimension & Range of $t$ & Estimate\\
\midrule
$d\ge202$ & $0\le t\le8/9$ & Theorem~\ref{thm:large}, \eqref{eq:large}\\
$3\le d\le201$ & $0\le t\le8/9$ & Theorem~\ref{thm:finite}, \eqref{eq:finite}\\
$d\ge3$ & $8/9\le t<1$ & Theorem~\ref{thm:ray}, \eqref{eq:ray-cut}\\
\bottomrule
\end{tabular}
\end{center}
For clarity, recall the passage from \eqref{eq:relative-goal} to
\eqref{eq:derivative-bound}. Since $S\ge1$ and
$1\le a\le3$, \eqref{eq:H-all} gives $H\ge(1+ns)^{a/2}/(4\cdot6^{3/2})$.
Since $np(p-1)\ge d$ and $1+ds\le3(1+ns)$,
\[
 -\Mom'(t)\ge\frac{np(p-1)}{20}\,tH(t)
 \ge\frac{d\,t(1+ds)^{a/2}}{80\cdot18^{3/2}}
 \ge\frac{d\,t(1+ds)^{a/2}}{6400}.
\]
This gives $c=1/6400$ and hence $c_1=c/5=1/32\,000$ in
Corollary~\ref{cor:deficit}.

In particular $\Mom'(t)<0$ for $0<t<1$. By continuity on $[0,1]$
and the mean value theorem, $\Mom$ is strictly decreasing on $[0,1]$.
By \eqref{eq:evenness} it is strictly increasing on $[-1,0]$.
Since $t=\cos(2\alpha)$ decreases from $1$ to $0$ and then from
$0$ to $-1$ as $\alpha$ runs from $0$ to $\pi/4$ and then to $\pi/2$,
we obtain the two strict monotonicity assertions for \eqref{eq:moment-angle}.
For $d=2$ these assertions follow from
Proposition~\ref{prop:plane-monotonicity}.
\end{proof}


\section{Proof of Theorem~\ref{thm:classification} and a quantitative estimate
\texorpdfstring{\\}{ }for arbitrary cones}\label{sec:conclusion}

\subsection{Necessity of the condition
\texorpdfstring{$p\in\{2\}\cup[3,5]$}{on the exponent}}
\label{subsec:necessity}

We prove that \textup{(a)} implies \textup{(b)} in
Theorem~\ref{thm:classification}. Suppose that $p>0$ and
$p\notin\{2\}\cup[3,5]$. Since \textup{(a)} requires
\eqref{eq:lorentz-maximum} in every dimension, it suffices to find
one dimension $d\ge2$ and one angle $\alpha$ for which
\[
 M_p(K_\alpha)>M_p(\Lambda_d).
\]
In each case we can choose $\alpha$ arbitrarily close to $\pi/4$.

\medskip
\noindent\textit{The cases $0<p<2$ and $p>5$.}
Take $d=2$ and $\alpha=\pi/4-\pi h/2$ with $0<h<1/2$. By
\eqref{eq:plane-parameter} and \eqref{eq:plane-expansion},
\[
 M_p(K_\alpha)-M_p(\Lambda_2)
 =\frac12 h^p+\frac{p(p-5)}4h^2+O_p(h^4)
 \qquad(h\downarrow0).
\]
For $0<p<2$, division by $h^p$ gives the positive limit $1/2$.
For $p>5$, division by $h^2$ gives the positive limit $p(p-5)/4$.
In either case every sufficiently small $h>0$ gives a counterexample.

\medskip
\noindent\textit{The case $2<p<3$.}
In dimension two the Lorentz cone maximizes the moment throughout
this interval by \eqref{eq:plane-interpolation} and \eqref{eq:fixed-moment}.
We now fix $p\in(2,3)$ and let $d$ vary. By the positive limit in
\eqref{eq:odd-curvature} of Theorem~\ref{thm:curvature}, there is a
$d_0(p)$ such that $\Mom''(0)>0$ for every odd $d\ge d_0(p)$.
Fix any such $d$. For $\alpha(t)=\tfrac12\arccos t$, equations
\eqref{eq:angular-moment}, \eqref{eq:evenness} and \eqref{eq:at-zero}
give
\[
 \lim_{t\to0}\frac{M_p(K_{\alpha(t)})-M_p(\Lambda_d)}{t^2}
 =\frac12\Mom''(0)>0.
\]
Thus every sufficiently small nonzero $t$ gives a counterexample.
The choice of the odd dimension may depend on $p$. This completes
the proof of necessity.

\subsection{Sufficiency and the equality cases}\label{subsec:sufficiency}

We now prove that \textup{(b)} implies \textup{(a)}. Fix
$p\in\{2\}\cup[3,5]$, $d\ge2$ and a nonempty closed convex cone
$C\subseteq\R^d$. First suppose that $C\ne\{0\}$ and $C\ne\R^d$.

\medskip
\noindent\textit{Comparison at a prescribed statistical dimension.}
By Subsection~\ref{subsec:circular-plane} there is a unique
$\alpha\in[0,\pi/2]$ such that $\delta(K_\alpha)=\delta(C)$.
Write $\delta$ for this common value. Since $p\ge1$, the function
$x\mapsto |x-\delta|^p$ is convex. We can use it in
\eqref{eq:convex-order} to compare the two moments because both
random variables are centered by subtracting the same number.

\medskip
\noindent\textit{Maximization over the angle.}
The function $\alpha\mapsto M_p(K_\alpha)$ is strictly increasing on
$[0,\pi/4]$ and strictly decreasing on $[\pi/4,\pi/2]$. For $p=2$
this is \cite[Theorem~1.6]{Kabluchko}, and for $3\le p\le5$ it is
Theorem~\ref{thm:monotonicity}. Combining the two comparisons gives
\begin{equation}\label{eq:two-comparisons}
 \boxed{\displaystyle
 M_p(C)\le M_p(K_\alpha)\le M_p(K_{\pi/4})=M_p(\Lambda_d).}
\end{equation}
By the equality criterion following \eqref{eq:fixed-moment}, the
first inequality is an equality precisely when $C=QK_\alpha$ for
some $Q\in O(d)$. By strict monotonicity on each of the two intervals,
the second is an equality precisely when $\alpha=\pi/4$.
Thus equality in \eqref{eq:lorentz-maximum} forces $C=Q\Lambda_d$.
Conversely, every such cone gives equality by orthogonal invariance
of the intrinsic volumes.

Finally, if $C=\{0\}$ or $C=\R^d$, then $V_C$ is constant. Comparing
the ray $K_0$ with $K_{\pi/4}$ by strict monotonicity, we obtain
\[
 M_p(C)=0<2^{-p}=M_p(K_0)<M_p(\Lambda_d).
\]
This completes the proof of Theorem~\ref{thm:classification}.\qed

\subsection{A quantitative estimate for arbitrary closed convex cones}
\label{subsec:general-deficit}

How large is the difference $M_p(\Lambda_d)-M_p(C)$?
We estimate the two differences in \eqref{eq:two-comparisons}
separately. The first is at least the difference of the variances.
For the second we use the distance of $\delta(C)$ from $d/2$.

\begin{theorem}\label{thm:general-deficit}
Let $d\ge3$, $3\le p\le5$, and let $C\subseteq\R^d$ be a nonempty
closed convex cone. If $C$ is neither $\{0\}$ nor $\R^d$, let
$\widehat C=K_\alpha$ for the unique $\alpha\in[0,\pi/2]$ satisfying
$\delta(K_\alpha)=\delta(C)$. For $C=\{0\}$ or $C=\R^d$, put
$\widehat C=C$. Then
\begin{equation}\label{eq:general-deficit}
 \boxed{\displaystyle
 M_p(\Lambda_d)-M_p(C)\ge
 \Var(V_{\widehat C})-\Var(V_C)
 +\frac{d^{p/2-2}}{8000}\left(\delta(C)-\frac d2\right)^2.}
\end{equation}
Both the difference of variances and the last term are nonnegative.
Their sum vanishes if and only if $C=Q\Lambda_d$ for some $Q\in O(d)$.
These are also the only cones giving equality in \eqref{eq:general-deficit}.
\end{theorem}

The comparison at fixed statistical dimension holds for every $p\ge3$.
The key is that both random variables take integer values, even when
their common mean is not an integer.

\begin{lemma}\label{lem:fixed-deficit}
Let $d\ge2$ and let $C\subseteq\R^d$ be a nonempty closed convex
cone with $\delta(C)=\delta(K_\alpha)$ for some $\alpha\in[0,\pi/2]$.
For every $p\ge3$,
\begin{equation}\label{eq:fixed-deficit}
 M_p(K_\alpha)-M_p(C)\ge M_2(K_\alpha)-M_2(C).
\end{equation}
If $d\ge3$, equality holds precisely when $C=QK_\alpha$ for some
$Q\in O(d)$.
\end{lemma}

\begin{proof}
Put $\delta=\delta(C)$ and $\varphi(x)=|x-\delta|^p-(x-\delta)^2$.
Then $\E\varphi(V_C)=M_p(C)-M_2(C)$, and the same identity holds for
$K_\alpha$ with the \emph{same} $\varphi$. We cannot apply
\eqref{eq:convex-order} directly to $\varphi$, since
$\varphi''(\delta)=-2$. We will show that the values of $\varphi$
at consecutive integers can be joined by straight line segments to
give a convex function.

Put $f_p(x)=|x|^p$ and $D_p(x)=f_p(x+1)-2f_p(x)+f_p(x-1)$.
Integrating by parts on $[-1,0]$ and $[0,1]$ gives
\begin{equation}\label{eq:power-second-difference}
 D_p(x)=\int_{-1}^1(1-|u|)f_p''(x+u)\dd u
 =p(p-1)\int_{-1}^1(1-|u|)|x+u|^{p-2}\dd u .
\end{equation}
To compare $D_p(x)$ with $D_p(0)$, pair the terms at $u$ and $-u$
in the last integral. Since $p-2\ge1$, the function $y\mapsto |y|^{p-2}$
is convex. Applying convexity at the midpoint of $u+x$ and $u-x$ gives
\[
 |u+x|^{p-2}+|u-x|^{p-2}\ge 2|u|^{p-2}\qquad(0\le u\le1).
\]
If $x\ne0$, the inequality is strict at $u=0$ and hence, by
continuity, on an interval of positive length. Thus $D_p(x)\ge D_p(0)=2$,
with equality only at $x=0$.

The second difference of $x\mapsto(x-\delta)^2$ is exactly $2$.
Consequently,
\begin{equation}\label{eq:integer-convexity}
 \varphi(k+1)-2\varphi(k)+\varphi(k-1)=D_p(k-\delta)-2\ge0
 \qquad(k\in\Z).
\end{equation}
Let $\widetilde\varphi$ agree with $\varphi$ at every integer and
be affine on every $[k,k+1]$. Its successive slopes are
$\varphi(k+1)-\varphi(k)$ and are nondecreasing by
\eqref{eq:integer-convexity}. Thus $\widetilde\varphi$ is convex (see
Figure~\ref{fig:integer-interpolation}). Since $V_C$ and $V_{K_\alpha}$ take integer values, \eqref{eq:convex-order}
now gives
\[
 M_p(C)-M_2(C)=\E\widetilde\varphi(V_C)
 \le\E\widetilde\varphi(V_{K_\alpha})=M_p(K_\alpha)-M_2(K_\alpha).
\]
This proves \eqref{eq:fixed-deficit}. If $d\ge3$, there are at least two integers
in $\{1,\ldots,d-1\}$. Choose one of them, say $k$, with $k\ne\delta$.
Then $D_p(k-\delta)>2$, so \eqref{eq:integer-convexity} is strict at $k$. Hence $\widetilde\varphi$ is
not affine on $\{0,\ldots,d\}$. By \cite[Theorem~1.3]{Kabluchko},
as recalled after \eqref{eq:fixed-moment}, equality holds precisely
when $C$ is an orthogonal image of $K_\alpha$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3cm,y=1.86cm,>=stealth,font=\small]
 \draw[gray!65,thin,->] (-.15,0)--(3.21,0) node[right,black] {$x$};
 \draw[gray!65,thin] (0,-.17)--(0,1.19);
 \foreach \x/\y in {1/-.125,2/-.125,3/1.125}
   \draw[gray!70,thin,dotted] (\x,0)--(\x,\y);
 \foreach \x in {0,1,2,3} \node[below] at (\x,-.16) {$\x$};
 \node[left] at (0,1.125) {$9/8$};
 \node[left] at (0,-.125) {$-1/8$};
 \draw[curveink,line width=1.1pt] (0,1.125)
   .. controls (.5,-.75) and (1,0) .. (1.5,0)
   .. controls (2,0) and (2.5,-.75) .. (3,1.125);
 \draw[ruleink,line width=1pt,dashed] (0,1.125)--(1,-.125)--(2,-.125)--(3,1.125);
 \foreach \x/\y in {0/1.125,1/-.125,2/-.125,3/1.125}
   \fill (\x,\y) circle(1.7pt);
 \node[above,curveink] at (1.5,.04) {$\varphi(3/2)=0$};
 \node[below,ruleink] at (1.5,-.16) {$\widetilde\varphi(3/2)=-1/8$};
\end{tikzpicture}
\caption{For $p=3$ and $\delta=3/2$, the graph of $\varphi$ (solid)
lies above the chord from $1$ to $2$ at the midpoint. The three
segments of $\widetilde\varphi$ (dashed) have successive slopes
$-5/4$, $0$ and $5/4$.}
\label{fig:integer-interpolation}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:general-deficit}]
First suppose that $\widehat C=K_\alpha$. Write
\begin{equation}\label{eq:split-deficit}
 \begin{aligned}
 M_p(\Lambda_d)-M_p(C)
 &=\bigl(M_p(K_\alpha)-M_p(C)\bigr)\\
 &\quad+\bigl(M_p(\Lambda_d)-M_p(K_\alpha)\bigr).
 \end{aligned}
\end{equation}
Lemma~\ref{lem:fixed-deficit} bounds the first difference from below
by $\Var(V_{\widehat C})-\Var(V_C)$, which is nonnegative by
\eqref{eq:fixed-moment} with $p=2$.

For the second difference put $\beta=\min\{\alpha,\pi/2-\alpha\}$
and $t=\cos(2\beta)=|\cos(2\alpha)|$. By \eqref{eq:complement}, the
statistical dimensions at complementary angles sum to $d$. Since
$\alpha\mapsto\delta(K_\alpha)$ is increasing, the smaller of the two
values is $\delta(K_\beta)=\mu(t)$. With $n=(d-2)/2$ this gives
\[
 \left|\delta(C)-\frac d2\right|
 =\frac d2-\mu(t)
 =nt+\bigl(1+n(1-t)-\mu(t)\bigr)
 \le\frac{d-1}{2}\,t ,
\]
where the inequality follows from \eqref{eq:eta-bound}.
By \eqref{eq:deficit} we therefore obtain
\begin{equation}\label{eq:mean-deficit}
 M_p(\Lambda_d)-M_p(K_\alpha)
 \ge\frac{d^{p/2}}{32\,000}t^2
 \ge\frac{d^{p/2}}{8000(d-1)^2}\left(\delta(C)-\frac d2\right)^2 .
\end{equation}
Replacing $(d-1)^2$ by $d^2$ proves \eqref{eq:general-deficit}, with
strict inequality if $\delta(C)\ne d/2$. If $\delta(C)=d/2$, then
$\widehat C=\Lambda_d$. By Lemma~\ref{lem:fixed-deficit} equality
holds precisely when $C=Q\Lambda_d$ for some $Q\in O(d)$. By
\eqref{eq:fixed-moment} with $p=2$, the variance difference vanishes
precisely for these same cones.

If $C=\{0\}$ or $C=\R^d$, both variances vanish and
$|\delta(C)-d/2|=d/2$. The right-hand side of \eqref{eq:general-deficit}
is $d^{p/2}/32\,000$. By \eqref{eq:deficit} at $\alpha=0$,
$M_p(\Lambda_d)\ge d^{p/2}/32\,000+2^{-p}$, proving strict inequality.
\end{proof}

\noindent\textit{Why the restriction $d\ge3$ is necessary.}
Take $d=2$, $p=5$ and $C=K_{\pi/4-\pi h/2}$ with $0<h<1/2$.
Then $\widehat C=C$ and $\delta(C)=1-h$ by \eqref{eq:plane-parameter}.
The right-hand side of \eqref{eq:general-deficit} would be
$\sqrt{2}\,h^2/8000$, whereas the left-hand side is asymptotic
to $15h^4/2$ as $h\downarrow0$ by \eqref{eq:plane-endpoints}.

\medskip
\noindent\textit{When the statistical dimension is $d/2$.}
For every $d\ge2$ and every $p\ge3$, Lemma~\ref{lem:fixed-deficit}
with $\alpha=\pi/4$ gives
\begin{equation}\label{eq:half-deficit}
 \boxed{\displaystyle
 \delta(C)=\frac d2\quad\Longrightarrow\quad
 M_p(\Lambda_d)-M_p(C)\ge\Var(V_{\Lambda_d})-\Var(V_C).}
\end{equation}
This holds even for $p>5$. The planar counterexamples in
Subsection~\ref{subsec:necessity} have statistical dimension $1-h\ne1$.
For $d\ge3$, equality in \eqref{eq:half-deficit} characterizes the
orthogonal images of $\Lambda_d$. For $d=2$ and $\delta(C)=1$,
both $|V_C-1|$ and $|V_{\Lambda_2}-1|$ take values in $\{0,1\}$, so
\eqref{eq:half-deficit} is always an equality.


\section*{Acknowledgements}
This work was supported by the Deutsche Forschungsgemeinschaft
(DFG, German Research Foundation) under Germany's Excellence
Strategy -- EXC 2044/2 -- 390685587, Mathematics M\"unster:
\emph{Dynamics--Geometry--Structure}.
It was also supported by the Research Training Group
\emph{Rigorous Analysis of Complex Random Systems}, funded by
the Deutsche Forschungsgemeinschaft  -- GRK 3027 -- Project number 524444762.

\end{document}